\documentclass[a4paper,reqno,11pt]{amsart}

\usepackage{silence}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{xcolor}
\usepackage{amsthm}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{a4wide}
\usepackage{mathpazo}
\usepackage{mathtools}
\mathtoolsset{showonlyrefs,showmanualtags}
\usepackage{mathrsfs}
\usepackage{esint}
\usepackage{etoolbox}
\AtBeginEnvironment{proof}{\setlength{\parindent}{0pt}}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{placeins,needspace}
\usepackage{booktabs,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\providecommand{\MOgoto}[2]{#2}
\definecolor{moInk}{HTML}{203542}
\definecolor{moTeal}{HTML}{116A70}
\definecolor{moWarm}{HTML}{93471D}
\definecolor{moLight}{HTML}{E9F3F1}
\definecolor{moSand}{HTML}{F7EEE5}
\definecolor{moGrey}{HTML}{63737A}
\tikzset{
 mo base/.style={x=1cm,y=1cm,font=\small,text=moInk,line cap=round,line join=round},
 mo arm/.style={draw=moInk,line width=1.05pt},
 mo emph/.style={draw=moTeal,line width=1.3pt},
 mo second/.style={draw=moWarm,line width=1.2pt},
 mo guide/.style={draw=moGrey,densely dashed,line width=.55pt},
 mo thin/.style={draw=moGrey,line width=.5pt},
 mo point/.style={circle,fill=moInk,inner sep=1.55pt},
 mo note/.style={font=\footnotesize,align=center,text=moInk},
 mo panel/.style={font=\small\bfseries,align=center,text=moInk},
 mo arrow/.style={draw=moGrey,line width=.65pt,-{Stealth[length=2mm]}},
 mo box/.style={draw=moGrey!60,fill=white,rounded corners=2pt,line width=.5pt,inner xsep=3pt,inner ysep=3.5pt,align=center,font=\footnotesize},
 mo main/.style={mo box,draw=moTeal,fill=moLight},
 mo side/.style={mo box,draw=moWarm!85,fill=moSand}
}
\renewcommand{\MOgoto}[2]{\begingroup\hypersetup{linkcolor=moInk}\hyperref[#1]{#2}\endgroup}

\definecolor{citegreen}{HTML}{116A70}
\definecolor{refred}{HTML}{8C421D}
\usepackage[nospace,nocompress,nomove,noadjust]{cite}
\usepackage[colorlinks,citecolor=citegreen,linkcolor=refred,urlcolor=citegreen]{hyperref}

\theoremstyle{plain}
\newtheorem{Teorema}{Theorem}[section]
\newtheorem{corollary}[Teorema]{Corollary}
\newtheorem{proposizione}[Teorema]{Proposition}
\newtheorem{lem}[Teorema]{Lemma}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definizione}[Teorema]{Definition}

\theoremstyle{remark}
\newtheorem{oss}[Teorema]{Remark}
\newtheorem{esempio}[Teorema]{Example}

\numberwithin{equation}{section}
\numberwithin{figure}{section}
\hypersetup{bookmarksdepth=2}

\newcommand{\R}{\mathbb R}
\renewcommand{\SS}{\mathbb{S}}
\newcommand{\HH}{\mathcal H}
\newcommand{\cA}{\mathcal A}
\newcommand{\eps}{\varepsilon}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sm}{\setminus}
\newcommand{\dd}{\mathrm d}
\newcommand{\varempty}{\text{\rmfamily\O}}
\DeclareRobustCommand{\rchi}{{\mathpalette\irchi\relax}}
\newcommand{\irchi}[2]{\raisebox{1.5pt}{$#1\chi$}}

\title{The multiplicity--one conjecture for the curvature flow of trees}
\date{Revised draft, December 14, 2026}
\hypersetup{pdftitle={The multiplicity-one conjecture for the curvature flow of trees},pdfauthor={Marco Barchiesi, Carlo Mantegazza and Matteo Novaga}}

\author{Marco Barchiesi}
\address[Marco Barchiesi]{Dipartimento di Matematica, Informatica e Geoscienze,
Universit\`a degli Studi di Trieste,
Via Weiss 2, 34128 Trieste, Italy}
\email{barchies@gmail.com}

\author{Carlo Mantegazza}
\address[Carlo Mantegazza]{Dipartimento di Matematica e Applicazioni ``Renato Caccioppoli'',
Universit\`a degli Studi di Napoli Federico II,
Via Cintia, Monte S. Angelo, 80126 Napoli, Italy}
\email{carlo.mantegazza@unina.it}

\author{Matteo Novaga}
\address[Matteo Novaga]{Dipartimento di Matematica, Universit\`a di Pisa,
Largo Bruno Pontecorvo 5, 56127 Pisa, Italy}
\email{matteo.novaga@unipi.it}

\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{{\small\itshape Edited by}\par\vspace{3pt}\MakeUppercase{\authors}}{}{}
\makeatother

\makeatletter
\patchcmd{\@setaddresses}{\indent}{\noindent}{}{}
\patchcmd{\@setaddresses}{\indent}{\noindent}{}{}
\patchcmd{\@setaddresses}{\indent}{\noindent}{}{}
\makeatother

\newcommand{\preabstractsize}{\Small}
\newcommand{\preabstractmargin}{3pc}
\makeatletter
\newbox\preabstractbox
\newenvironment{preabstract}[1]{%
\global\setbox\preabstractbox=\vtop\bgroup
\normalfont\preabstractsize
\list{}{\labelwidth\z@
\leftmargin\preabstractmargin \rightmargin\leftmargin
\listparindent\normalparindent \itemindent\z@
\parsep\z@ \@plus\p@
}%
\ifblank{#1}{\item[]}{\item[\hskip\labelsep\scshape#1.]}%
}{%
\endlist\egroup
\ifx\@setabstract\relax\@setabstracta\fi}
\pretocmd{\@setabstracta}{%
\ifvoid\preabstractbox\else
\skip@20\p@ \advance\skip@-\lastskip
\advance\skip@-\baselineskip \vskip\skip@
\box\preabstractbox
\prevdepth\z@
\fi}{}{}
\makeatother


\newcommand{\RegionsFigure}{%
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1.3cm,y=1.3cm,font=\small,
edge/.style={draw=black,line width=0.78pt,line cap=round,line join=round},
boundary/.style={draw=black!55,line width=0.6pt},
triple/.style={circle,fill=black,draw=black,inner sep=1.45pt},
leaf/.style={rectangle,fill=white,draw=black,line width=0.6pt,minimum size=4pt,inner sep=0pt},
paneltitle/.style={font=\small,anchor=west},
lab/.style={font=\footnotesize}]
\fill[black!8] (-0.624,-1.486) -- (-0.624,-0.110) -- (0,0.250) -- (0.624,-0.110) -- (0.624,-1.486) -- plot coordinates {(0.513,-1.507) (0.400,-1.524) (0.287,-1.537) (0.172,-1.545) (0.057,-1.549) (-0.057,-1.549) (-0.172,-1.545) (-0.287,-1.537) (-0.400,-1.524) (-0.513,-1.507)} -- cycle;
\draw[boundary] (0,0) ellipse [x radius=2.2,y radius=1.55];
\draw[edge] (0,0.250) -- (0,1.550);
\draw[edge] (0,0.250) -- (-0.624,-0.110);
\draw[edge] (0,0.250) -- (0.624,-0.110);
\draw[edge] (-0.624,-0.110) -- (-1.981,0.674);
\draw[edge] (-0.624,-0.110) -- (-0.624,-1.486);
\draw[edge] (0.624,-0.110) -- (1.981,0.674);
\draw[edge] (0.624,-0.110) -- (0.624,-1.486);
\node[triple] at (0,0.250) {};
\node[triple] at (-0.624,-0.110) {};
\node[triple] at (0.624,-0.110) {};
\node[leaf] at (1.981,0.674) {};
\node[leaf] at (0,1.550) {};
\node[leaf] at (-1.981,0.674) {};
\node[leaf] at (-0.624,-1.486) {};
\node[leaf] at (0.624,-1.486) {};
\node[lab,anchor=south west] at (2.02,0.70) {$E_1$};
\node[lab,anchor=south] at (0,1.62) {$E_2$};
\node[lab,anchor=south east] at (-2.02,0.70) {$E_3$};
\node[lab,anchor=north east] at (-0.66,-1.55) {$E_4$};
\node[lab,anchor=north west] at (0.66,-1.55) {$E_5$};
\node[lab] at (0.95,0.85) {$R_1$};
\node[lab] at (-0.95,0.85) {$R_2$};
\node[lab] at (-1.45,-0.45) {$R_3$};
\node[lab] at (0,-0.90) {$R_4$};
\node[lab] at (1.45,-0.45) {$R_5$};
\node[lab,anchor=north] at (0,-1.62) {$A_4$};
\end{tikzpicture}
\caption{A tree in a Jordan domain $\Omega$, with the end--points $E_1,\dots,E_5$ in the cyclic
order of $\partial \Omega$, and the five regions of Lemma~\ref{sh:regions}. The shaded
region $R_4$ is bounded by the path $\pi_4$ of the tree from $E_4$ to $E_5$, which
passes through the three $3$--points, and by the arc $A_4$ of $\partial \Omega$ from $E_4$ to
$E_5$.}
\label{fig:regions}
\end{figure}%
}

\newcommand{\ConesFigure}{%
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
ray/.style={draw=black,line width=0.78pt,line cap=round},
mray/.style={draw=black,line width=1.8pt,line cap=round},
vertex/.style={circle,fill=white,draw=black,line width=0.7pt,inner sep=1.4pt},
lab/.style={font=\footnotesize}]
\begin{scope}[shift={(0.0,0)}]
\draw[ray] (0,0) -- (0:0.85);
\draw[ray] (0,0) -- (120:0.85);
\draw[ray] (0,0) -- (240:0.85);
\node[vertex] at (0,0) {};
\node[lab,align=center,anchor=north] at (0,-1.12) {$n=1$\\triod};
\end{scope}
\begin{scope}[shift={(2.5,0)}]
\draw[ray] (0,0) -- (60:0.85);
\draw[ray] (0,0) -- (120:0.85);
\draw[ray] (0,0) -- (240:0.85);
\draw[ray] (0,0) -- (300:0.85);
\node[vertex] at (0,0) {};
\node[lab,align=center,anchor=north] at (0,-1.12) {$n=2$\\standard cross};
\end{scope}
\begin{scope}[shift={(5.0,0)}]
\draw[ray] (0,0) -- (60:0.85);
\draw[ray] (0,0) -- (120:0.85);
\draw[ray] (0,0) -- (180:0.85);
\draw[mray] (0,0) -- (300:0.85);
\node[lab] at (300:1.08) {$2$};
\node[vertex] at (0,0) {};
\node[lab,align=center,anchor=north] at (0,-1.12) {$n=3$\\$\mathcal C_3$};
\end{scope}
\begin{scope}[shift={(7.5,0)}]
\draw[mray] (0,0) -- (60:0.85);
\node[lab] at (60:1.08) {$2$};
\draw[mray] (0,0) -- (180:0.85);
\node[lab] at (180:1.08) {$2$};
\draw[mray] (0,0) -- (300:0.85);
\node[lab] at (300:1.08) {$2$};
\node[vertex] at (0,0) {};
\node[lab,align=center,anchor=north] at (0,-1.12) {$n=4$\\$(0,2,0,2,0,2)$};
\end{scope}
\begin{scope}[shift={(10.0,0)}]
\draw[ray] (0,0) -- (60:0.85);
\draw[mray] (0,0) -- (120:0.85);
\node[lab] at (120:1.08) {$2$};
\draw[ray] (0,0) -- (240:0.85);
\draw[mray] (0,0) -- (300:0.85);
\node[lab] at (300:1.08) {$2$};
\node[vertex] at (0,0) {};
\node[lab,align=center,anchor=north] at (0,-1.12) {$n=4$\\$(0,1,2,0,1,2)$};
\end{scope}
\begin{scope}[shift={(12.5,0)}]
\draw[ray] (0,0) -- (60:0.85);
\draw[mray] (0,0) -- (120:0.85);
\node[lab] at (120:1.08) {$2$};
\draw[ray] (0,0) -- (180:0.85);
\draw[mray] (0,0) -- (300:0.85);
\node[lab] at (300:1.08) {$3$};
\node[vertex] at (0,0) {};
\node[lab,align=center,anchor=north] at (0,-1.12) {$n=5$\\$(0,1,2,1,0,3)$};
\end{scope}
\end{tikzpicture}
\caption{The hexagonal cluster cones of Example~\ref{mA:list} with at most five
$3$--points, up to rotations and reflections, with $e_0$ horizontal and pointing to the
right. The thick halflines are repeated, and their multiplicity is written at their
end. Only the triod and the standard cross have no repeated halfline.
Under~(H$_\Omega$), Section~\ref{v14:conesec} excludes the other cones
as interior tangent--flow slices.}
\label{fig:cones}
\end{figure}%
}

\newcommand{\CorridorFigure}{%
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1.9cm,y=1.9cm,font=\small,
edge/.style={draw=black,line width=0.78pt,line cap=round,line join=round},
boundary/.style={draw=black!55,line width=0.6pt},
triple/.style={circle,fill=black,draw=black,inner sep=1.45pt},
leaf/.style={rectangle,fill=white,draw=black,line width=0.6pt,minimum size=4pt,inner sep=0pt},
paneltitle/.style={font=\small,anchor=west},
lab/.style={font=\footnotesize},
thinline/.style={draw=black,line width=0.5pt},
guide/.style={draw=black!55,line width=0.5pt,dash pattern=on 2.4pt off 1.8pt},
cont/.style={draw=black,line width=0.78pt,dash pattern=on 0.6pt off 1.8pt},
pt/.style={circle,fill=black,inner sep=0.9pt}]
\fill[black!8] (-0.25,0) -- (0,0.433) -- plot[domain=0:2.6,samples=30] (\x,{0.433-0.02*\x*\x}) -- plot[domain=2.6:0,samples=30] (\x,{-0.433+0.025*\x*\x}) -- cycle;
\draw[guide] (2.6,-0.85) -- (2.6,0.85) node[lab,anchor=south] {$H_e(r)$};
\draw[edge] plot[domain=0:3.6,samples=40] (\x,{0.433-0.02*\x*\x});
\draw[edge] plot[domain=0:3.6,samples=40] (\x,{-0.433+0.025*\x*\x});
\draw[cont] (3.6,0.174) -- (3.95,0.123);
\draw[cont] (3.6,-0.109) -- (3.95,-0.046);
\draw[edge] (0,0.433) -- (-0.25,0) -- (0,-0.433);
\draw[edge] (0,0.433) -- ++(120:0.45) coordinate (t1);
\draw[edge] (-0.25,0) -- ++(180:0.45) coordinate (t2);
\draw[edge] (0,-0.433) -- ++(240:0.45) coordinate (t3);
\draw[cont] (t1) -- ++(120:0.25);
\draw[cont] (t2) -- ++(180:0.25);
\draw[cont] (t3) -- ++(240:0.25);
\draw[thinline] (2.6,-0.264) -- (2.6,0.298);
\node[pt] at (2.6,0.298) {};
\node[pt] at (2.6,-0.264) {};
\node[triple] at (0,0.433) {};
\node[triple] at (-0.25,0) {};
\node[triple] at (0,-0.433) {};
\node[lab,anchor=south west] at (0.07,0.47) {$Q_1$};
\node[lab,anchor=north east] at (-0.29,-0.05) {$J_2$};
\node[lab,anchor=north west] at (0.07,-0.47) {$Q_2$};
\node[lab,anchor=south] at (1.6,0.43) {$\gamma_1$};
\node[lab,anchor=north] at (1.6,-0.40) {$\gamma_2$};
\node[lab] at (1.25,0) {$D(r,t)$};
\node[lab,anchor=west] at (2.64,0.02) {$S$};
\node[lab,anchor=south west] at (2.64,0.308) {$(r,u)$};
\node[lab,anchor=north west] at (2.64,-0.274) {$(r,v)$};
\draw[-{Latex[length=1.6mm,width=1.2mm]},line width=0.5pt] (3.1,-0.72) -- (3.6,-0.72) node[lab,anchor=west] {$e$};
\end{tikzpicture}
\caption{The corridor $D(r,t)$ for $m=3$. The initial portions of
$\gamma_1$ and $\gamma_2$, the path $Q_1J_2Q_2$ and the transverse
segment $S$ enclose the shaded region. At each $3$--point the unused
curve points out of the region.}
\label{fig:corridor}
\end{figure}%
}

\begin{document}

\begin{preabstract}{AI Statement}
{\color[RGB]{200,32,80}Marco Barchiesi, Carlo Mantegazza and Matteo Novaga
initiated this project to revise, clarify and simplify results obtained by
ChatGPT 6 Sol (OpenAI) over a series of chats without significant human
assistance. ChatGPT 6.2 Astra and Claude Fable 5.2 (Anthropic) were used to
check and improve the arguments and reorganize the exposition.
GPT-6.3 Astra and GPT-6.2 Sol assisted with the mathematical review and the
present revision. The proof strategy grew out of discussions with Tom Ilmanen,
Alessandra Pluda and Felix Schulze. We welcome contributions to this open project.}
\end{preabstract}

\begin{abstract}
We study smooth curvature flow of embedded planar trees with fixed end--points
and $M\geqslant1$ triple junctions. Up to a finite terminal time,
the trees lie in the closure of a bounded Jordan domain and meet its
boundary exactly at their end--points. Every nonzero interior tangent flow
is a static line, standard triod or standard cross with multiplicity one.
Moving a junction a distance $d$ in time at most $Ad^2$ costs at least $cd$
in curvature energy in a ball of radius $Rd$ about its departure or arrival
point, provided the ball contains no end--point. This estimate allows us to
track ordered sheets and exclude repeated rays and multiple lines.
In a strictly convex domain every tangent flow at a fixed end--point is
a static halfline or two static halflines meeting at $2\pi/3$, with
multiplicity one. If the domain is also smooth, curvature remains bounded,
the labeled trace exists and arbitrary spatial rescalings satisfy strong
multiplicity one. When no boundary curve collapses, we compute the limiting
length derivative of each collapsing interior curve.
\end{abstract}

\maketitle

{\small\tableofcontents}
\clearpage
\raggedbottom

\section{Introduction}\label{v14:intro}

A regular network is a finite embedded graph in the plane whose edges are smooth
curves meeting at triple junctions ($3$--points) at angles of $2\pi/3$. Its curvature flow
moves every curve with normal velocity equal to its curvature, while the $3$--points
move so that the angle condition is preserved. This evolution is the simplest
model of the motion of grain boundaries, and its singularities have been studied
in~\cite{mannovplusch} and in the references therein. Huisken's monotonicity
formula~\cite{huisk3} gives the self--similar shrinking property of tangent
flows. The compactness and classification theory in
\cite[Proposition~8.17]{mannovplusch} describes their time slices as possibly degenerate
networks counted with integer multiplicities. The \emph{multiplicity--one conjecture}
\cite[Open Problem~10.1]{mannovplusch} asks whether these multiplicities are always equal
to one. For networks with at most two $3$--points in strictly convex domains,
even the strong form holds by~\cite[Corollary~14.10]{mannovplusch}
(see also~\cite{mannovplu}).
The example in~\cite{BMNloops} shows that the conjecture fails in general
for networks with loops. In that example the curvature blows up at the singular time, the tangent flow at the singular point
contains two halflines with multiplicity two, and every flow with this tangent flow
has at least two independent cycles and six $3$--points. For the mean
curvature flow of compact embedded surfaces in $\R^3$ the corresponding conjecture
was recently proved by Bamler and Kleiner~\cite{BK}.

We prove the conjecture for trees with any finite number of $3$--points.
We work up to a finite terminal time $T$. When the smooth flow is maximal,
this is its first singular time. Our standing assumption, made precise in
Section~\ref{v14:prelim}, is the following.
\begin{itemize}
\item[(H$_\Omega$)] The set $\Omega\subseteq\R^2$ is a bounded Jordan domain and $\SS_t$,
$0\leqslant t<T$ with $T<+\infty$, is a smooth embedded regular curvature flow of a
network whose graph is a tree with $M\geqslant1$ $3$--points and $M+2$
end--points, fixed in time on $\partial \Omega$, with $\SS_t\subseteq\overline \Omega$ and
$\SS_t\cap\partial \Omega$ consisting of the end--points.
\end{itemize}
If $\Omega$ is smooth and convex, hypothesis~(H$_\Omega$) is automatic when $T<+\infty$: it
holds on the maximal interval of existence $[0,T)$ of every curvature flow, in the
sense of Subsection~\ref{v14:setup}, of an embedded regular tree in $\overline \Omega$
meeting $\partial \Omega$ exactly at its end--points \cite[Proposition~8.12]{mannovplusch}.
Tangent flows are understood in the measure--theoretic sense of
Subsection~\ref{v14:setup}.

\begin{maintheorem}\label{v14:thmA}
Assume~\textup{(H$_\Omega$)} and fix $x_0\in \Omega$. Every nonzero tangent flow at
$(x_0,T)$ is static. Each of its time slices is the length measure, with
multiplicity one, of a line, a standard triod, or the union of two lines meeting at angle $\pi/3$.
\end{maintheorem}

Cones in fixed--center tangent flows are centered at the origin; moving--center
spatial limits may be translated. A standard triod consists of three rays
at angles $2\pi/3$. We call the union of two lines at angle $\pi/3$ a
\emph{standard cross} (cf.~\cite[Definition~8.8]{mannovplusch}).
Here the cross specifies the support of a measure.
Proposition~\ref{v15:sing} identifies the two pairs of arms inherited from
the collapsing curve.

\begin{maincorollary}\label{v14:corB}
Assume~\textup{(H$_\Omega$)} with $\Omega$ strictly convex, and let $P$ be a fixed end--point.
Every tangent flow at $(P,T)$ is static and nonzero. Its time slices are the
length measure, with multiplicity one, of a halfline or of two halflines from
the origin meeting at angle $2\pi/3$.
\end{maincorollary}

Theorem~\ref{v14:thmA} extends the interior conclusion to arbitrary $M$
and to bounded Jordan domains satisfying~(H$_\Omega$). The
case $M=3$ is the first one in which the combinatorial classification admits a candidate
cone with a repeated halfline, namely the cone $\mathcal C_3$ of
Example~\ref{mA:list}, formed by four distinct halflines, one of which has
multiplicity two; its exclusion is a special case of Theorem~\ref{mA:main}.

The multiplicity--one conclusion also determines the behavior of the curvature
of an evolving tree. Indeed, the curvature bound for tree flows proved in
\cite[Corollary~10.25]{mannovplusch} (see also \cite[Theorem~1.1]{mannovplu2}) under the
multiplicity--one hypothesis now applies without any additional conjectural
assumption.

\begin{corollary}[Uniform curvature bound for tree flows]\label{v18:curvature}
Assume~\textup{(H$_\Omega$)} with $\Omega$ smooth and strictly convex. Then
\[
\sup_{0\leqslant t<T}\|k(\cdot,t)\|_{L^\infty(\SS_t)}<+\infty\,.
\]
In particular, the flow cannot develop a singularity with unbounded curvature at
time $T$. This conclusion does not exclude the collapse of a curve at the
boundary.
\end{corollary}

The curvature bound also gives the strong form of the multiplicity--one property
before the first singular time. For a network $G$ we denote by $V_G$ the integral
one--dimensional varifold associated with $G$, in which every curve is counted once.
The \emph{strong multiplicity--one conjecture} SM1 \cite[Open Problem~10.2]{mannovplusch}
asks whether every limit in $C^1_{\rm loc}$ of rescalings of the networks of the
flow, with arbitrary times, centers and scales, is an embedded network with
multiplicity one. For trees, we obtain the same conclusions assuming only
local weak convergence of varifolds.

\begin{corollary}[Strong multiplicity--one conjecture]\label{smone:first}
Assume~\textup{(H$_\Omega$)} with $\Omega$ smooth and strictly convex, let
$t_j\in[0,T)$, $x_j\in\R^2$ and $r_j>0$, and consider the networks
$G_j=r_j^{-1}(\SS_{t_j}-x_j)$. Then every local weak limit $V$ of a subsequence of the
varifolds $V_{G_j}$ is either zero or the varifold of a network, possibly with
unbounded curves, whose curves are embedded arcs of class $C^{1,1}$ meeting only at
common end--points, each curve being counted with multiplicity one. More precisely, if
$r_j\to0$ and $x_j\to x\in \Omega$, then $V$ is zero or the varifold of a line, of a
standard triod, of a standard cross, or of a segment of positive length together
with four halflines, two at each end--point of the segment, forming angles
$2\pi/3$ with it. If $r_j\to0$ and $x_j$ converges to an end--point $P$ of the
tree, then $V$ is zero or the varifold of a line, of a standard triod, of a
halfline, of two halflines with a common end--point forming an angle $2\pi/3$,
or of a segment of positive length together with two halflines issuing from one of
its end--points and forming angles $2\pi/3$ with it.
If $r_j\to0$ and $x_j\to x$ outside $\Omega$ and the set of fixed end--points,
then $V=0$. The listed configurations may be translated and rotated.
\end{corollary}

An interior collapse illustrates the extra information in
Corollary~\ref{smone:first}. Let $\ell_j$ be the length of the collapsing
curve at $t_j\uparrow T$. Bounded curvature bounds the $3$--point speeds, so
$\ell_j=O(T-t_j)$ by the first variation of arclength on that curve.
Indeed the two end--point velocities and the integral of squared
curvature on the curve are uniformly bounded.
At the parabolic scale $r_j=\sqrt{2(T-t_j)}$ we see the cross.
Centering at one $3$--point and taking $r_j=\ell_j$ instead preserves a
unit segment between the two $3$--points (Figure~\ref{mofig:snapshot}).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[mo base]
\begin{scope}[xshift=-4.80cm]
\node[mo panel] at (0,2.25) {$\ell_j/r_j\longrightarrow 0$};
\foreach \a in {60,120,240,300}{\draw[mo arm] (0,0)--(\a:1.55);}
\draw[fill=white,draw=moTeal,line width=.9pt] (0,0) circle (.075);
\node[mo note] at (0,-1.96) {standard cross};
\end{scope}
\begin{scope}
\node[mo panel] at (0,2.25) {$\ell_j/r_j\longrightarrow a\in(0,+\infty)$};
\draw[mo emph] (-.54,0)--(.54,0);
\foreach \a in {120,240}{\draw[mo arm] (-.54,0)--++(\a:1.55);}
\foreach \a in {60,300}{\draw[mo arm] (.54,0)--++(\a:1.55);}
\draw[fill=white,draw=moTeal,line width=.9pt] (-.54,0) circle (.075);
\node[mo point] at (.54,0) {};
\foreach \a/\u/\b in {120/-.54/east,240/-.54/east,60/.54/west,300/.54/west}{
  \path (\u,0) ++(\a:1.04) node[mo note,anchor=\b,inner sep=2pt] {$\a^\circ$};
}
\node[mo note,anchor=south] at (0,.10) {$a$};
\node[mo note] at (0,-1.96) {segment with four halflines};
\end{scope}
\begin{scope}[xshift=4.80cm]
\node[mo panel] at (0,2.25) {$\ell_j/r_j\longrightarrow+\infty$};
\foreach \a in {0,120,240}{\draw[mo arm] (0,0)--(\a:1.55);}
\draw[fill=white,draw=moTeal,line width=.9pt] (0,0) circle (.075);
\node[mo note] at (0,-1.96) {standard triod};
\end{scope}
\end{tikzpicture}
\caption{Spatial limits at a collapsing interior curve of length $\ell_j$
as $t_j\uparrow T$ and $r_j\to0$. The open circle marks the chosen
$3$--point, which is the center of rescaling. The angles in the middle
panel label the outward arms in Corollary~\ref{vnew:speed}.}
\label{mofig:snapshot}
\end{figure}

For a collapsing boundary curve the corresponding segment joins a fixed
end--point to a $3$--point with two remaining arms. The proof is given in
Subsection~\ref{smone:sub}. It rests on a bound on the length of the path of the
tree between two points in terms of their distance, which is uniform up to time
$T$, even at the scale of the collapsing curves (Lemma~\ref{smone:chord}).

When no curve collapses at the boundary, every singular point at the first
singular time is the collapse of one interior curve joining two $3$--points.
This bounded--curvature singularity is called type~0 in~\cite{mannovplu2}. The four
curves adjacent to the collapsing curve, which we call its \emph{arms}, survive the
collapse and form a standard cross (Proposition~\ref{v15:sing}). Distinct curves may collapse
simultaneously at distinct points, at most $\lfloor M/2\rfloor$ of them. By
Proposition~\ref{v15:sing}(a), the collapsing curves use disjoint pairs of
$3$--points. In the absence of boundary collapse, Corollary~\ref{vnew:speed}
expresses the limiting length derivative $v_{\rm in}\leqslant0$ in terms of
the four signed trace curvatures. The derivative may vanish.
For the corresponding boundary analysis
see~\cite[Section~10]{mannovplusch}. The companion paper~\cite{BMN2} treats continuation
through interior collapses, finiteness of the singular times and
long--time behavior.

\emph{The two obstructions to the multiplicity--one conjecture.}
After compactness and separation, a nonzero tangent flow is a multiple
of a line or the cone of a single cluster of $n$ $3$--points. A cluster has
$n+2$ ends. If the path between two successive ends passes through $m$
$3$--points, the angular gap is $(3-m)\pi/3$ (Lemma~\ref{mA:gap}).
The sum of the path counts is $3n$. When $n\geqslant2$ at least two
counts equal one, coming from terminal $3$--points of the cluster. Thus if all directions are distinct, then
$3n\leqslant2(n+2)-2$, so $n\leqslant2$. What remains is to exclude
a repeated ray of a cluster and a line covered more than once.

Theorem~\ref{v3:thm:cost} bounds from below the energy needed to move a
$3$--point on the parabolic time scale. It allows us to keep junctions away
from straight portions of the limit. Between two good slices the zero--number
principle then gives ordered graphical sheets. On a repeated ray, two
consecutive sheets and the path joining them enclose a corridor. The path
has at least three junctions, so the source in the area equation is
nonnegative. Even when it vanishes, a positive Dirichlet mode forces the
rescaled area to grow. For a multiple line the sheets run across the origin.
A second comparison forces their rescaled separation to grow. In both
cases growth contradicts the uniform bounds for the tracked sheets.

\emph{Organization and relation to earlier work.}
Sections~\ref{v14:prelim} and~\ref{v14:class} put all interior limits
at a given point in one rotation orbit (Corollary~\ref{mA:T}).
In Section~\ref{v14:conesec}, Theorem~\ref{v3:thm:cost} and
Lemmas~\ref{mA:slow}--\ref{vnew:graphs} give the common local estimates.
Theorems~\ref{mA:main} and~\ref{mB:noL} exclude repeated rays and multiple
lines, respectively. Section~\ref{v14:proofs} proves the interior and
boundary results and the curvature bound. Section~\ref{v15:restart1}
identifies the incoming trace and proves Corollary~\ref{smone:first}.

The earlier joint manuscript~\cite{BMNprior} announced multiplicity one
and strong multiplicity one for tree flows. Here we develop the
single--flow theory separately, including the local displacement estimate
of Theorem~\ref{v3:thm:cost}, in a form that also applies to the piecewise
smooth evolutions of~\cite{BMN2}. We use the conventions of~\cite{mannovplusch}.

\section{Preliminaries}\label{v14:prelim}

In this section we collect the tools used in the rest of the paper. After fixing
the definitions and the standing hypothesis (Subsection~\ref{v14:setup}), we
prove Huisken's monotonicity formula with fixed end--points and obtain uniform
length ratios, finiteness of the total rescaled dissipation and existence of the
Gaussian density (Subsection~\ref{v14:mon}). Then we study
the set of limits of the rescaled networks (Subsection~\ref{v14:limitset})
and their structure at good times, when the rescaled flow is close to a
shrinker (Subsection~\ref{v14:compact}). Finally we prove two tools for thin
configurations, a strip estimate and the zero--number principle
(Subsection~\ref{v14:strip}), and the facts of planar topology used in the classification and local compactness arguments
(Subsection~\ref{v14:topology}).

\subsection{Networks, the standing hypothesis and rescalings}\label{v14:setup}

We follow the terminology of~\cite{mannovplusch}; regular networks and their curvature
flows with fixed end--points are as in~\cite[Definitions~2.6 and~2.11]{mannovplusch}, with
the regularity assumptions specified below.
A \emph{network} is a finite connected graph embedded in $\R^2$ whose edges, which we call the \emph{curves} of the network,
are regular embedded arcs of the indicated regularity, meeting only at
common end--points. We take them to be $C^2$ unless otherwise specified.
Its vertices of order one are its \emph{end--points}. A network is
\emph{regular} if its arcs are $C^2$ and every other vertex, called a
\emph{$3$--point}, has order
three and the unit tangents $\tau^1,\tau^2,\tau^3$ of the three curves at the
$3$--point, pointing into the curves, satisfy the Herring condition
\begin{equation}\label{eq:herring}
\tau^1+\tau^2+\tau^3=0\,,
\end{equation}
that is, they form angles of $2\pi/3$ with each other. A \emph{tree} is a
network without cycles. A regular tree with $M\geqslant1$ $3$--points has $M+2$ end--points
and $2M+1$ curves: $M+2$ \emph{boundary} curves, each
joining an end--point to a $3$--point, and $M-1$ \emph{interior} curves, joining two
$3$--points. A \emph{curve--end} is a pair $(O,e)$ of a $3$--point $O$ and a curve
$e$ having $O$ as an end--point; there are $3M$ curve--ends.

A \emph{curvature flow} of a regular network on $[0,T)$ is a family
$\SS_t=\bigcup_e\gamma^e([0,1],t)$, where the maps
$\gamma^e\in C^{2,1}([0,1]\times[0,T))\cap C^\infty([0,1]\times(0,T))$ satisfy
$\partial_x\gamma^e\neq0$, and the following properties hold. The graph of $\SS_t$ does
not depend on $t$ (in particular the curves are labeled, and the end--points of the
curves at a $3$--point coincide for all $t$), each $\SS_t$ is a regular network, and
the normal velocity is the curvature vector, that is,
$(\partial_t\gamma^e)^\perp=\underline{k}$,
where $X^\perp$ denotes the component of a vector $X$ normal to the
network. We write $\partial_t\gamma^e=\underline{k}+\lambda\tau$, where $\tau$ is the
unit tangent and $\lambda$ the tangential velocity, and we denote by $k$ the
scalar curvature, so that $|\underline{k}|=|k|$. An end--point is \emph{fixed} if
$\partial_t\gamma^e=0$ there.

\emph{Single smooth flows.} In this paper we use the following hypothesis.
Extended flows, continued through standard interior transitions, are considered
in~\cite{BMN2}.
\begin{enumerate}[label=(H$_\Omega$),leftmargin=3.2em]
\item\label{hyp:HU} The set $\Omega\subseteq\R^2$ is a bounded Jordan domain,
$M\geqslant1$, and $\SS_t$, $0\leqslant t<T$ with $T<+\infty$, is a curvature flow
of a regular network whose graph is a tree with $M$ $3$--points and $M+2$ end--points
$P^1,\dots,P^{M+2}\in\partial \Omega$, fixed in time, such that $\SS_t$ is embedded,
$\SS_t\subseteq\overline \Omega$ and $\SS_t\cap\partial \Omega=\{P^1,\dots,P^{M+2}\}$ for every
$t\in[0,T)$.
\end{enumerate}
We call $T$ the finite terminal time. It is the first singular time when
$[0,T)$ is the maximal interval of smooth existence.
If $\Omega$ is a smooth bounded convex domain and $\SS_0\subseteq\overline \Omega$ is an
embedded regular tree meeting $\partial \Omega$ exactly at its end--points, then every
curvature flow of $\SS_0$ in the above sense, with fixed end--points,
satisfies hypothesis~\ref{hyp:HU} on its maximal interval of existence $[0,T)$
if $T<+\infty$. The maximum principle ensures that the tree stays embedded, lies in
$\overline \Omega$ and meets $\partial \Omega$ only at the
end--points \cite[Proposition~8.12]{mannovplusch}.

Except in the independent local estimates of
Subsections~\ref{v14:static} and~\ref{v2:displacement} and of
Lemmas~\ref{v2:frozen-clear} and~\ref{vnew:graphs}, we make the following
convention until the end of Section~\ref{v14:lines}.
Hypothesis~\ref{hyp:HU} holds. The
point $x_0\in \Omega$ is fixed and $d_0=\dist(x_0,\partial \Omega)>0$. Quantitative
constants may depend on $M$, on the constant $C_L$ of
Proposition~\ref{mD:length} and, where indicated, on $d_0$. By
Proposition~\ref{mD:length}, $C_L$ depends only on $M$ and on the initial network
through the Gaussian entropy $\operatorname{Ent}(\SS_0)$ defined there.
Late--time thresholds may also depend on the individual flow, the base point
and the rate of convergence.

\emph{Density notation.} The quantity $\Theta(\mu)$ is the normalized Gaussian
integral of a rescaled measure, whereas $\widehat\Theta(q,t_0)$ denotes a spacetime
Gaussian density. For a static measure, $\Theta_\mu(q)$ will denote its ordinary
one--dimensional density $\lim_{r\downarrow0}\mu(B_r(q))/(2r)$ when this limit
exists. Thus $\widehat\Theta(q,t_0)$ is the limit Gaussian density
of~\cite[Definition~7.3]{mannovplusch}. We use $t$ for physical time,
$\mathfrak t$ for Huisken--rescaled time and $t'$ for time in the frozen picture
of Definition~\ref{v14:frozen}.

\emph{Rescaling.} We use Huisken's rescaling procedure as in~\cite[Section~7.2]{mannovplusch}. We put
$\mathfrak t=-\frac12\log(T-t)$, with $\mathfrak t\geqslant\mathfrak t_0=-\frac12\log T$, its inverse
$t(\mathfrak t)=T-e^{-2\mathfrak t}$, and the rescaled networks
\begin{equation}\label{eq:rescale}
\widetilde\SS_{\mathfrak t}=\frac{\SS_{t(\mathfrak t)}-x_0}{\sqrt{2(T-t(\mathfrak t))}}
=\frac{e^{\mathfrak t}}{\sqrt2}\big(\SS_{t(\mathfrak t)}-x_0\big)\,,\qquad
\mu_{\mathfrak t}=\HH^1\llcorner\widetilde\SS_{\mathfrak t}\,,
\end{equation}
that is, $\widetilde\SS_{\mathfrak t}$ is the network $\widetilde\SS_{x_0,\mathfrak t}$
of~\cite[formula~(7.4)]{mannovplusch}. The points of the rescaled plane are denoted by $\xi$ or $x$. Each
$\widetilde\SS_{\mathfrak t}$ is an embedded regular tree, its curvature is
$\widetilde k=\sqrt{2(T-t)}\,k$, and its end--points $\widetilde P^r=e^{\mathfrak t}(P^r-x_0)/\sqrt2$ have modulus
at least $d_0e^{\mathfrak t}/\sqrt2$. A point of $\widetilde\SS_{\mathfrak t}$ moves with velocity
$\widetilde{\underline{k}}+\xi$, up to tangential terms, so that the normal velocity of the rescaled flow is
\[
\mathbf V=\widetilde{\underline{k}}+\xi^\perp\,,
\]
where $\xi^\perp$ is the normal component of $\xi$. A \emph{shrinker} is a network with $\mathbf V=0$, that is,
$\underline k+x^\perp=0$, as in~\cite[Definition~8.6]{mannovplusch}.

\emph{Tangent flows.} Let $q\in\overline \Omega$ and take $\lambda_k>0$ with
$\lambda_k\downarrow0$. Suppose that for every $s<0$ the measures
$\HH^1\llcorner\lambda_k^{-1}(\SS_{T+\lambda_k^2s}-q)$ converge weakly as Radon
measures to $\mu_s$. Then $(\mu_s)_{s<0}$ is called a \emph{tangent flow} of
$\SS_t$ at $(q,T)$ along $\lambda_k$.

\emph{Notation.} The set $B_r(x)$ is the open ball of radius $r$ centered at $x$,
$B_r=B_r(0)$, and $U_\eps(X)$ is the open $\eps$--neighborhood of a set $X$. We
identify $\R^2$ with $\mathbb C$ when convenient, we put $\zeta=e^{i\pi/3}$ and
$\mathbf e(\alpha)=(\cos\alpha,\sin\alpha)$, and we denote by $\mathrm R_\alpha$
the rotation by $\alpha$ and by $\mathrm R=\mathrm R_{\pi/2}$ the counterclockwise rotation by $\frac\pi2$, as in~\cite{mannovplusch}. We write
$\widetilde\rho(x)=e^{-|x|^2/2}$ and, for a Radon measure $\nu$ on $\R^2$,
$\Theta(\nu)=(2\pi)^{-1/2}\int\widetilde\rho\,\dd\nu$, the Gaussian density of
$\nu$. A \emph{cone} is a finite union of halflines $\R_+w$ and lines through
the origin, each with a positive integer multiplicity; its \emph{length measure}
$\mu_{\mathcal C}$ is the sum of the length measures of its halflines and lines,
counted with multiplicity. We allow the empty cone, with zero measure. A halfline
has Gaussian density $\frac12$, and a line has Gaussian density $1$.
The ordinary density of an embedded regular network is $\frac12$ at an
end--point, $1$ at an interior point of a curve and $\frac32$ at a $3$--point.

\begin{definizione}\label{v14:frozen}
A \emph{similarity image} of the flow is its image under the maps
$x\mapsto\lambda\mathrm Qx+b$ and $t\mapsto\lambda^2t+t_1$, with $\lambda>0$,
$\mathrm Q\in O(2)$, $b\in\R^2$ and $t_1\in\R$. It is a curvature flow of
networks, it satisfies the analogue of hypothesis~\ref{hyp:HU} for the image of $\Omega$ on the
image time interval, and the length--ratio bound of
Proposition~\ref{mD:length} holds for it with the same constant. Given
$\mathfrak s\geqslant\mathfrak t_0$ and $\theta\in\R$, the \emph{frozen picture} at
$(\mathfrak s,\theta)$ is the similarity image $\SS'_{t'}$ under the maps
\[
p'=e^{\mathfrak s}\mathrm R_{-\theta}(x-x_0)\,,\qquad t'=e^{2\mathfrak s}(t-T)\,,\qquad
t'\in[-e^{2\mathfrak s}T,0)\,.
\]
For $\mathfrak s'\geqslant\mathfrak t_0$ and $t'=-e^{-2(\mathfrak s'-\mathfrak s)}$ we have
$\SS'_{t'}=\sqrt2\,e^{-(\mathfrak s'-\mathfrak s)}\mathrm R_{-\theta}\widetilde\SS_{\mathfrak s'}$.
In particular, $\SS'_{-1}=\sqrt2\,\mathrm R_{-\theta}\widetilde\SS_{\mathfrak s}$.
A segment that is fixed in physical space is also fixed in the frozen picture.
\end{definizione}

The frozen picture describes the flow near $x_0$ at the scale of the rescaled
time $\mathfrak s$, rotated by $-\theta$, but, unlike the rescaled flow, without a
further rescaling at later times. We use it in Section~\ref{v14:conesec}
to follow the motion of $3$--points and count crossings of fixed segments.

\subsection{Monotonicity with fixed end--points}\label{v14:mon}

We begin with the first variation formula for the length of a moving network
(cf.~\cite[Proposition~6.3]{mannovplusch}, where the test functions vanish near the
end--points).
At a $3$--point the boundary terms of the three curves cancel by the Herring
condition, so that only the end--points contribute, and they do not contribute at
all if they are fixed.

\begin{lem}\label{v14:firstvar}
Let $\SS_t$ be a curvature flow of a regular network, let $[t_1,t_2]$ be a compact
subinterval of the interior of its time interval, and let
$\varphi\in C^1(\R^2\times[t_1,t_2])$ have support in $K\times[t_1,t_2]$ for a
compact set $K$. Suppose that every end--point of $\SS_t$ lying in $K$ is fixed.
Then
\begin{equation}\label{qn:local}
\frac{\dd}{\dd t}\int_{\SS_t}\varphi\,\dd s
=\int_{\SS_t}\big(\partial_t\varphi+\langle\nabla\varphi\,\vert\,\underline{k}\rangle-\varphi\,k^2\big)\,\dd s\,.
\end{equation}
Consequently, if $\varphi$ does not depend on $t$,
$E=\int_{t_1}^{t_2}\int_{\SS_t\cap K}k^2\,\dd s\,\dd t$ and
$H=\sup_{t\in[t_1,t_2]}\HH^1(\SS_t\cap K)$, then
\begin{equation}\label{v14:fvest}
\Big|\int_{\SS_{t_2}}\varphi\,\dd s-\int_{\SS_{t_1}}\varphi\,\dd s\Big|
\leqslant\|\varphi\|_{C^0}\,E+\|\nabla\varphi\|_{C^0}\,\big(H(t_2-t_1)\big)^{1/2}E^{1/2}\,,
\end{equation}
and for every $\psi\in C^1_c(\R^2)$ with $0\leqslant\psi\leqslant1$ and support
in $K$,
\begin{equation}\label{v14:fvloc}
\int_{t_1}^{t_2}\!\!\int_{\SS_t}\psi^2k^2\,\dd s\,\dd t
\leqslant2\Big(\int_{\SS_{t_1}}\psi^2\,\dd s-\int_{\SS_{t_2}}\psi^2\,\dd s\Big)
+4\int_{t_1}^{t_2}\!\!\int_{\SS_t}|\nabla\psi|^2\,\dd s\,\dd t\,.
\end{equation}
\end{lem}

\begin{proof}
Let $X=\partial_t\gamma^e$ on each curve, and $\dd s=|\partial_x\gamma^e|\dd x$.
Since $\partial_t|\partial_x\gamma|=\langle\tau\,\vert\,\partial_sX\rangle|\partial_x\gamma|$,
an integration by parts on each curve gives, for any family of networks moving
with velocity $X$,
\begin{equation}\label{v14:fv}
\frac{\dd}{\dd t}\int_{\SS_t}\varphi\,\dd s
=\int_{\SS_t}\big(\partial_t\varphi+\langle\nabla\varphi\,\vert\,X^\perp\rangle
-\varphi\langle\underline{k}\,\vert\,X^\perp\rangle\big)\dd s
-\sum_{(P,e)}\varphi(P)\,\langle\tau_{P,e}\,\vert\,X(P)\rangle\,,
\end{equation}
where the sum runs over all the pairs of a curve $e$ and an end--point $P$ of $e$,
and $\tau_{P,e}$ is the unit tangent of $e$ at $P$ pointing into $e$. At a
$3$--point the three curves have the common velocity $P'(t)$, and their terms add
up to $-\varphi(P)\langle P'\,\vert\,\tau^1+\tau^2+\tau^3\rangle=0$, by
formula~\eqref{eq:herring}. At a fixed end--point $X(P)=0$, and the end--points
outside $K$ do not contribute. With $X^\perp=\underline{k}$ this is
formula~\eqref{qn:local}.

For inequality~\eqref{v14:fvest} we integrate formula~\eqref{qn:local} in time,
and we estimate $\int\!\!\int|\nabla\varphi||\underline{k}|$ by the Cauchy--Schwarz
inequality. For inequality~\eqref{v14:fvloc} we choose $\varphi=\psi^2$ and we use
$2\psi|\nabla\psi||k|\leqslant\frac12\psi^2k^2+2|\nabla\psi|^2$.
\end{proof}

For $q\in\R^2$ and $t_0>0$ we denote by
\[
\rho_{q,t_0}(x,t)=(4\pi(t_0-t))^{-1/2}e^{-|x-q|^2/4(t_0-t)}\,,\qquad t<t_0\,,
\]
the backward heat kernel centered at $(q,t_0)$. With fixed end--points, Huisken's
monotonicity formula acquires a boundary term at each end--point, whose total
contribution over time is bounded. The identity in formula~\eqref{v14:monoid}
is~\cite[Proposition~7.1]{mannovplusch} with $\lambda(P^r,t)=0$ (the unit tangent at
$P^r$ is oriented there in the opposite way), and the boundary terms are bounded
in~\cite[Lemma~7.2]{mannovplusch}; the explicit bound~\eqref{v14:bdry} is uniform with
respect to the base point and it also holds for $t_0>T$.

\begin{lem}\label{v14:mono}
Let $\SS_t$, $0\leqslant t<T$, be a curvature flow of a regular network with fixed
end--points $P^1,\dots,P^L$, and let $q\in\R^2$ and $t_0>0$; the case $t_0>T$ is
allowed. For $0<t<\min\{t_0,T\}$ we have
\begin{equation}\label{v14:monoid}
\begin{gathered}
\frac{\dd}{\dd t}\int_{\SS_t}\rho_{q,t_0}\,\dd s
=-\int_{\SS_t}\Big|\underline{k}+\frac{(x-q)^\perp}{2(t_0-t)}\Big|^2\rho_{q,t_0}\,\dd s
+\sum_{r=1}^Lb_r(t)\,,\\
b_r(t)=-\frac{\langle P^r-q\,\vert\,\tau^r(t)\rangle}{2(t_0-t)}\,\rho_{q,t_0}(P^r,t)\,,
\end{gathered}
\end{equation}
where $\tau^r(t)$ is the unit tangent at $P^r$ pointing into its curve. For
$0\leqslant t_1<t_2<\min\{t_0,T\}$ and every $r$,
\begin{equation}\label{v14:bdry}
\int_{t_1}^{t_2}|b_r(t)|\,\dd t\leqslant\frac12\operatorname{erfc}
\Big(\frac{|P^r-q|}{2\sqrt{t_0-t_1}}\Big)\leqslant\frac12\,,
\end{equation}
where $\operatorname{erfc}(x)=\frac2{\sqrt\pi}\int_x^{+\infty} e^{-u^2}\,\dd u$ is the
complementary error function.
\end{lem}

\begin{proof}
Formula~\eqref{v14:monoid} is~\cite[Proposition~7.1]{mannovplusch} with $\lambda(P^r,t)=0$, since the
end--points are fixed; the computation there is local along the curves and does not use
the convexity of the domain, and it holds for every $t_0>0$ and $t<\min\{t_0,T\}$.

For inequality~\eqref{v14:bdry} we write $\vartheta=t_0-t$ and $a=|P^r-q|$. If $a=0$, then $b_r\equiv0$.
Otherwise
$|b_r(t)|\leqslant\frac a{2\vartheta}(4\pi\vartheta)^{-1/2}e^{-a^2/4\vartheta}$, and
the substitution $u=a/(2\sqrt\vartheta)$ gives
\[
\int_{t_1}^{t_2}|b_r|\,\dd t\leqslant\frac1{\sqrt\pi}\int_{a/(2\sqrt{t_0-t_1})}^{+\infty}
e^{-u^2}\,\dd u=\frac12\operatorname{erfc}\Big(\frac a{2\sqrt{t_0-t_1}}\Big)\,.\qedhere
\]
\end{proof}

For networks without end--points the following bound is proved in
\cite[Lemmas~8.16 and~8.19]{mannovplusch}. With fixed end--points it follows from the
end--point estimate~\eqref{v14:bdry}, which is uniform with respect to the base
point and allows base times $t_0>T$.

\begin{proposizione}\label{mD:length}
Let $\SS_t$, $0\leqslant t<T$, be a curvature flow of a regular network with $L$
fixed end--points. Then
\[
\operatorname{Ent}(\SS_0)=\sup_{q\in\R^2,\ \vartheta>0}\int_{\SS_0}(4\pi\vartheta)^{-1/2}
e^{-|x-q|^2/4\vartheta}\,\dd s<+\infty\,,
\]
and, with $C_0=\operatorname{Ent}(\SS_0)+\frac L2$ and $C_L=\sqrt{4\pi}\,e^{1/4}C_0$,
\[
\HH^1(\SS_t\cap B_r(q))\leqslant C_Lr\qquad\text{for all }t\in[0,T),\ q\in\R^2\text{ and }r>0\,.
\]
The same bound, with the same constant $C_L$, holds for every similarity image;
in particular $\mu_{\mathfrak t}(B_r(\xi))\leqslant C_Lr$ for all $\mathfrak t$, $\xi$ and $r$. Under
hypothesis~\ref{hyp:HU} we have $L=M+2$.
\end{proposizione}

\begin{proof}
Each curve of $\SS_0$ is an embedded regular $C^1$ arc on a compact interval,
hence a bi--Lipschitz image of an interval, so that
$\Lambda_0=\sup_{x,r}r^{-1}\HH^1(\SS_0\cap B_r(x))<+\infty$. Splitting $\R^2$ into
$B_{2\sqrt\vartheta}(q)$ and the annuli
$B_{2^{j+1}\sqrt\vartheta}(q)\sm B_{2^j\sqrt\vartheta}(q)$, with $j\geqslant1$, we
get
\[
\operatorname{Ent}(\SS_0)\leqslant\pi^{-1/2}\Lambda_0\Big(1+\sum_{j\geqslant1}2^je^{-4^{j-1}}\Big)<+\infty\,.
\]
We fix $t$, $q$ and $r$, and we put $t_0=t+r^2$. By Lemma~\ref{v14:mono},
integrated over $(0,t)$, and by the continuity of $\int_{\SS_t}\rho_{q,t_0}$ at
$t=0$,
\[
\int_{\SS_t}\rho_{q,t_0}(\cdot,t)\,\dd s\leqslant\int_{\SS_0}\rho_{q,t_0}(\cdot,0)\,\dd s
+\frac L2\leqslant C_0\,.
\]
On $B_r(q)$ the integrand is at least $(4\pi)^{-1/2}e^{-1/4}r^{-1}$, which gives
the bound. Finally, the length ratios are invariant under similarities, and
$\widetilde\SS_{\mathfrak t}$ is a similarity image of $\SS_{t(\mathfrak t)}$.
\end{proof}

In rescaled variables the monotonicity formula becomes a statement about the
dissipation of the rescaled flow. We define, with
$\mathbf V=\widetilde{\underline{k}}+\xi^\perp$,
\begin{equation}\label{rc:D}
D(\mathfrak t)=\int_{\widetilde\SS_{\mathfrak t}}|\mathbf V|^2\widetilde\rho\,\dd\sigma\,,\qquad
\mathscr D(\mathfrak t)=\int_{\mathfrak t}^{+\infty} D(\mathfrak s)\,\dd\mathfrak s\,.
\end{equation}
The function $D$ measures how far the rescaled network at time $\mathfrak t$ is from
being a shrinker, and $\mathscr D(\mathfrak t)$ is the dissipation left after time $\mathfrak t$.

The next lemma is a localized version of the rescaled monotonicity formula
of~\cite[Proposition~7.5]{mannovplusch}.

\begin{lem}\label{rc:local}
Let $f\in C^1_c(\R^2)$, and let $I$ be an interval of rescaled times such that
the support of $f$ contains no end--point of $\widetilde\SS_{\mathfrak t}$ for $\mathfrak t\in I$. Then on
$I$
\[
\frac{\dd}{\dd\mathfrak t}\int f\widetilde\rho\,\dd\mu_{\mathfrak t}=-\int f|\mathbf V|^2\widetilde\rho\,\dd\mu_{\mathfrak t}
+\int\langle\nabla f\,\vert\,\mathbf V\rangle\widetilde\rho\,\dd\mu_{\mathfrak t}\,.
\]
\end{lem}

\begin{proof}
The rescaled networks move with normal velocity $\mathbf V$, and the end--points
of the curves at a $3$--point have a common velocity. We apply
formula~\eqref{v14:fv} in the variable $\mathfrak t$, with $\varphi=f\widetilde\rho$,
$X^\perp=\mathbf V$ and $\widetilde{\underline{k}}$ in place of $\underline{k}$. The
$3$--point terms vanish by formula~\eqref{eq:herring}, and the end--points do not meet
the support of $f$. Since $\nabla\widetilde\rho=-\xi\widetilde\rho$ and $\mathbf V$ is normal,
we have
\[
\langle\nabla(f\widetilde\rho)\,\vert\,\mathbf V\rangle-f\widetilde\rho\langle\widetilde{\underline{k}}\,\vert\,\mathbf V\rangle
=\widetilde\rho\langle\nabla f\,\vert\,\mathbf V\rangle-f\widetilde\rho\Big\langle\xi^\perp+\widetilde{\underline{k}}\,\Big\vert\,\mathbf V\Big\rangle\,,
\]
which gives the identity.
\end{proof}

The finiteness of the total dissipation in the following lemma also follows
from~\cite[Proposition~7.5 and Lemma~7.6]{mannovplusch}, and the existence of the limit
$\Theta_\infty$ from~\cite[Definition~7.3]{mannovplusch}.

\begin{lem}\label{rs:F3}
Under hypothesis~\ref{hyp:HU} we have
$\mathscr D(\mathfrak t_0)\leqslant\int\widetilde\rho\,\dd\mu_{\mathfrak t_0}+\sqrt{\pi/2}\,(M+2)<+\infty$, and the limit
\[
\Theta_\infty=\lim_{\mathfrak t\to+\infty}\Theta(\mu_{\mathfrak t})=\lim_{\mathfrak t\to+\infty}(2\pi)^{-1/2}\int\widetilde\rho\,\dd\mu_{\mathfrak t}
\]
exists.
\end{lem}

\begin{proof}
By a change of variables, for $\mathfrak t=-\frac12\log(T-t)$ we have
$\int_{\SS_t}\rho_{x_0,T}(\cdot,t)\,\dd s=\Theta(\mu_{\mathfrak t})$ and
\[
\int_{\SS_t}\Big|\underline{k}+\frac{(x-x_0)^\perp}{2(T-t)}\Big|^2\rho_{x_0,T}\,\dd s
=(2\pi)^{-1/2}\,\frac{e^{2\mathfrak t}}2\,D(\mathfrak t)\,.
\]
Hence, by Lemma~\ref{v14:mono} with $(q,t_0)=(x_0,T)$,
\[
\frac{\dd}{\dd\mathfrak t}\int\widetilde\rho\,\dd\mu_{\mathfrak t}=-D(\mathfrak t)+\overline b(\mathfrak t)\,,\qquad
\overline b(\mathfrak t)=2\sqrt{2\pi}\,e^{-2\mathfrak t}\sum_rb_r(t(\mathfrak t))\,,
\]
and $\int_{\mathfrak t_0}^{+\infty}|\overline b|\,\dd\mathfrak t\leqslant\sqrt{2\pi}\,\frac{M+2}2$, by
inequality~\eqref{v14:bdry}. Integrating, we get
$\int_{\mathfrak t_0}^SD\leqslant\int\widetilde\rho\,\dd\mu_{\mathfrak t_0}+\sqrt{\pi/2}\,(M+2)$ for every $S$.
Finally, the function $\int\widetilde\rho\,\dd\mu_{\mathfrak t}-\int_{\mathfrak t_0}^{\mathfrak t}\overline b$ is nonincreasing
and bounded from below, and $\int_{\mathfrak t_0}^{\mathfrak t}\overline b$ converges; so
$\int\widetilde\rho\,\dd\mu_{\mathfrak t}$ converges.
\end{proof}

The next lemma is a version of the monotonicity formula centered at points of the
network near $x_0$. It says that, at small scales, the Gaussian density ratios at
such points are at least one, up to an error which tends to zero with the scale.

The values $1$ and $\frac32$ of the density at the points of $\SS_t$, for $t<T$,
are computed in~\cite[Remark~8.23]{mannovplusch}.

\begin{lem}\label{sh:F2}
Let $\omega_\partial(r)=\frac{M+2}2\operatorname{erfc}(d_0/4r)$, so that
$\omega_\partial(r)\to0$ as $r\to0$. For $t\in(0,T)$, $q\in\SS_t$ with
$|q-x_0|\leqslant d_0/2$ and $0<r^2\leqslant t$,
\[
\int_{\SS_{t-r^2}}\rho_{q,t}(\cdot,t-r^2)\,\dd s\geqslant\widehat\Theta(q,t)-\omega_\partial(r)
\geqslant1-\omega_\partial(r)\,,
\]
where $\widehat\Theta(q,t)\in\{1,\frac32\}$ is the density of $\SS_t$ at $q$.
\end{lem}

\begin{proof}
The end--points satisfy $|P^r-q|\geqslant d_0/2$. By Lemma~\ref{v14:mono} with $t_0=t$
on $[t-r^2,t']$, with $t'<t$, the Gaussian integral at time $t-r^2$ is at least
the one at time $t'$ minus $\sum_r\frac12\operatorname{erfc}(d_0/4r)=\omega_\partial(r)$.
As $t'\uparrow t$ we have
\[
\int_{\SS_{t'}}\rho_{q,t}(\cdot,t')\,\dd s=(2\pi)^{-1/2}\int_{(\SS_{t'}-q)/\sqrt{2(t-t')}}
\widetilde\rho\,\dd\sigma\longrightarrow\widehat\Theta(q,t)\,.
\]
Indeed, since the flow is smooth near time $t$, the networks
$(\SS_{t'}-q)/\sqrt{2(t-t')}$ converge in $C^1$ on compact sets to the tangent cone of
$\SS_t$ at $q$, which is a line or three halflines at angles $2\pi/3$, and
their length ratios are bounded by $C_L$, which controls the Gaussian tails.
Finally, the point $q\in \Omega$ is not an end--point, so that $\widehat\Theta(q,t)\geqslant1$.
\end{proof}

At the times at which $D$ is small, the curvature of the rescaled network is
controlled in $L^2$ on compact sets.

A bound of this kind, without an explicit constant, is used in the proof
of~\cite[Proposition~8.20]{mannovplusch}.

\begin{lem}\label{v14:goodtimes}
For all $\mathfrak t\geqslant\mathfrak t_0$ and $R>0$,
\begin{equation}\label{eq:goodtimeestimate}
\int_{\widetilde\SS_{\mathfrak t}\cap B_R}\widetilde k^2\,\dd\sigma\leqslant2e^{R^2/2}D(\mathfrak t)
+2\int_{\widetilde\SS_{\mathfrak t}\cap B_R}|\xi^\perp|^2\,\dd\sigma
\leqslant2e^{R^2/2}D(\mathfrak t)+2C_LR^3\,.
\end{equation}
Every interval $[\mathfrak t,\mathfrak t+h]$ contains a time $\mathfrak s$ with
$D(\mathfrak s)\leqslant\mathscr D(\mathfrak t)/h$. In particular, if $D(\mathfrak t_k)\to0$, then for
every $R$
\begin{equation}\label{iso:L2}
\limsup_{k\to+\infty}\int_{\widetilde\SS_{\mathfrak t_k}\cap B_R}\widetilde k^2\,\dd\sigma
\leqslant2C_LR^3\,,\qquad
\lim_{k\to+\infty}\int_{\widetilde\SS_{\mathfrak t_k}\cap B_R}|\mathbf V|^2\,\dd\sigma=0\,.
\end{equation}
\end{lem}

\begin{proof}
We use the inequality
$|\widetilde{\underline{k}}|^2\leqslant2|\mathbf V|^2+2|\xi^\perp|^2$, the
lower bound $\widetilde\rho\geqslant e^{-R^2/2}$ on $B_R$, the bound
$|\xi^\perp|\leqslant R$ and Proposition~\ref{mD:length}. The second
assertion follows from the Chebyshev inequality.
\end{proof}

\subsection{The rescaled limit set}\label{v14:limitset}

We study the set $\mathscr T$ of limits of the rescaled measures using a metric
on positive Radon measures with a finite linear length--ratio bound. We fix
functions $f_1,f_2,\dots\in C^1_c(\R^2)$ such that every $f\in C_c(\R^2)$ is a
uniform limit of a subsequence of $(f_j)$ with supports in a common compact set,
and for measures $\nu,\nu'$ in this class we put
\[
d(\nu,\nu')=\sum_{j\geqslant1}2^{-j}\min\Big\{1,\Big|\int f_j\,\dd\nu-\int f_j\,\dd\nu'\Big|\Big\}\,.
\]
For $C>0$ let $\mathcal M_C$ be the set of positive Radon measures $\nu$ on
$\R^2$ with $\nu(B_r(x))\leqslant Cr$ for all $x\in\R^2$ and $r>0$. On
$\mathcal M_C$ the metric $d$ induces weak--$*$ convergence by the local mass
bound and the choice of the functions $f_j$. The same mass bound gives
sequential weak--$*$ precompactness, and $\mathcal M_C$ is closed because the mass
of open balls is lower semicontinuous. Thus $(\mathcal M_C,d)$ is compact.

For every $\nu\in\bigcup_{C>0}\mathcal M_C$ its \emph{rotation orbit}
$\mathscr F(\nu)=\{(\mathrm R_\alpha)_\#\nu\}_{\alpha\in\R}$ is compact,
as the continuous image of the circle in any $\mathcal M_C$ containing $\nu$.
Every cone $\mathcal C$ has a finite linear length--ratio bound, since each
line or halfline contributes at most $2r$ per unit of multiplicity in a
ball of radius $r$. We write $\mathscr F(\mathcal C)=\mathscr F(\mu_{\mathcal C})$.
For $N\geqslant1$, $\mathscr F_N=\mathscr F(N\HH^1\llcorner\ell_0)$ is the
rotation orbit of the length measure of a line with multiplicity $N$, with
$\ell_0=\R\mathbf e(0)$. We set $\mathscr F_0=\{0\}$.

Let $\mathcal M=\mathcal M_{C_L}$. It is invariant under rotations, and
$\mu_{\mathfrak t}\in\mathcal M$ for all $\mathfrak t$ by Proposition~\ref{mD:length}.
We denote by $\mathscr T$ the set of subsequential limits of $\mu_{\mathfrak t}$
as $\mathfrak t\to+\infty$.

Along the sequences of times of~\cite[Proposition~8.20]{mannovplusch}, the convergence of
the Gaussian densities in the next lemma is proved there, by means of the tightness
of the rescaled measures~\cite[Lemma~8.19]{mannovplusch}.

\begin{lem}\label{rc:limits}
Let $\mathfrak t_k\to+\infty$, let $\mu_{\mathfrak t_k}\to\mu$, and let $S>0$. Then
$\mu_{\mathfrak t_k+\mathfrak s_k}\to\mu$ for every choice
of $\mathfrak s_k\in[-S,S]$, and $\Theta(\mu)=\Theta_\infty$.
\end{lem}

\begin{proof}
It suffices to consider $S=1$ and to iterate. Let $f\in C^1_c(B_R)$. For $\mathfrak t$ so
large that $d_0e^{\mathfrak t-1}/\sqrt2>R$, Lemma~\ref{rc:local}, the Cauchy--Schwarz
inequality and Proposition~\ref{mD:length} give, for $|\mathfrak s|\leqslant1$,
\[
\Big|\int f\widetilde\rho\,\dd\mu_{\mathfrak t+\mathfrak s}-\int f\widetilde\rho\,\dd\mu_{\mathfrak t}\Big|
\leqslant\|f\|_{C^0}\,\mathscr D(\mathfrak t-1)+\|\nabla f\|_{C^0}\,(2C_LR)^{1/2}\mathscr D(\mathfrak t-1)^{1/2}\,,
\]
which tends to zero by Lemma~\ref{rs:F3}. The functions $f\widetilde\rho$ range over all of
$C^1_c(\R^2)$, which is dense in $C_c(\R^2)$, and the masses are locally
bounded, so that $\mu_{\mathfrak t_k+\mathfrak s_k}\to\mu$. For the density we use the tail
bound
\[
\int_{\R^2\sm B_R}\widetilde\rho\,\dd\mu_{\mathfrak t}\leqslant\sum_{j\geqslant0}C_L2^{j+1}Re^{-4^jR^2/2}\,,
\]
which is uniform in $\mathfrak t$, and Lemma~\ref{rs:F3}.
\end{proof}

\begin{lem}\label{rs:continuum}
The set $\mathscr T$ is a nonempty, compact and connected subset of $\mathcal M$.
\end{lem}

\begin{proof}
The map $\mathfrak t\mapsto\mu_{\mathfrak t}$ is continuous with values in the compact metric space
$(\mathcal M,d)$, and
$\mathscr T=\bigcap_{S\geqslant\mathfrak t_0}\overline{\{\mu_{\mathfrak t}\,\,\vert\,\,\mathfrak t\geqslant S\}}$ is a
decreasing intersection of nonempty, compact and connected sets.
\end{proof}

Every element of $\mathscr T$ can be reached at times at which the dissipation
is small.

\begin{lem}\label{iso:good}
For every $\mu\in\mathscr T$ there are $\mathfrak t'_k\to+\infty$ with $D(\mathfrak t'_k)\to0$ and
$\mu_{\mathfrak t'_k}\to\mu$.
\end{lem}

\begin{proof}
Let $\mu_{\mathfrak t_k}\to\mu$. Since $\int_{\mathfrak t_k-1}^{\mathfrak t_k+1}D\leqslant\mathscr D(\mathfrak t_k-1)$,
there is $\mathfrak s_k\in[-1,1]$ with
$D(\mathfrak t_k+\mathfrak s_k)\leqslant\frac12\mathscr D(\mathfrak t_k-1)\to0$. We put
$\mathfrak t'_k=\mathfrak t_k+\mathfrak s_k$ and we apply Lemma~\ref{rc:limits}.
\end{proof}

\begin{lem}\label{rs:equiv}
Let $\nu_0\in\mathcal M$ and $\mathscr F=\mathscr F(\nu_0)$. The following
properties are equivalent.
\begin{enumerate}[label=(\alph*)]
\item There is a function $\alpha:[\mathfrak t_0,+\infty)\to\R$, with no regularity
required, such that $(\mathrm R_{-\alpha(\mathfrak t)})_\#\mu_{\mathfrak t}\to\nu_0$ as $\mathfrak t\to+\infty$.
\item We have $\mathscr T\subseteq\mathscr F$.
\item We have $d(\mu_{\mathfrak t},\mathscr F)\to0$ as $\mathfrak t\to+\infty$.
\end{enumerate}
\end{lem}

\begin{proof}
We use the fact that $\int g_k\,\dd\nu_k\to\int g\,\dd\nu$ if $\nu_k\to\nu$ in
$\mathcal M$ and $g_k\to g$ uniformly with supports in a fixed compact set; this
applies to $g_k=f\circ\mathrm R_{a_k}$ with $a_k\to a$.

\emph{(a) implies (b).} If $\mu_{\mathfrak t_k}\to\mu$, we pass to a subsequence with
$\alpha(\mathfrak t_k)\to a$ in $\R/2\pi\mathbb Z$. Then
\[
\int f\,\dd\mu_{\mathfrak t_k}=\int f\circ\mathrm R_{\alpha(\mathfrak t_k)}\,\dd(\mathrm R_{-\alpha(\mathfrak t_k)})_\#\mu_{\mathfrak t_k}
\to\int f\circ\mathrm R_a\,\dd\nu_0\,,
\]
so that $\mu=(\mathrm R_a)_\#\nu_0$.

\emph{(b) implies (c).} Otherwise $d(\mu_{\mathfrak t_k},\mathscr F)\geqslant\eps>0$ along
some sequence $\mathfrak t_k\to+\infty$, and a subsequential limit lies in
$\mathscr T\sm\mathscr F$.

\emph{(c) implies (a).} By the compactness of $\mathscr F$ we can choose
$\alpha(\mathfrak t)$ with $d(\mu_{\mathfrak t},(\mathrm R_{\alpha(\mathfrak t)})_\#\nu_0)=d(\mu_{\mathfrak t},\mathscr F)$.
Given $\mathfrak t_k\to+\infty$, we pass to a subsequence with $\alpha(\mathfrak t_k)\to a$. Then
$\mu_{\mathfrak t_k}\to(\mathrm R_a)_\#\nu_0$, and
\[
\int f\,\dd(\mathrm R_{-\alpha(\mathfrak t_k)})_\#\mu_{\mathfrak t_k}=\int f\circ\mathrm R_{-\alpha(\mathfrak t_k)}\,\dd\mu_{\mathfrak t_k}\to\int f\,\dd\nu_0\,.
\]
Since every sequence has such a subsequence, (a) follows.
\end{proof}

\subsection{Compactness at good times}\label{v14:compact}

Along a sequence of times at which the dissipation tends to zero, the rescaled
networks converge to a shrinker, possibly with collapsed curves and with lines
coming from far away. In this subsection we show that such a limit is a cone:
the $3$--points which stay bounded collapse to the origin, and every other piece
is a halfline or a line through the origin.

A \emph{shrinker curve} is a regular $C^2$ curve $\sigma$ with
$\underline{k}+\sigma^\perp=0$, that is,
$k=-\langle\sigma\,\vert\,\nu\rangle$, where $\partial_s\tau=k\nu$ and
$\nu=\mathrm R\tau$.

\begin{lem}\label{iso:conserved}
Along a shrinker curve we have $\langle\sigma\,\vert\,\nu\rangle=c\,e^{|\sigma|^2/2}$ for
a constant $c$.
\begin{enumerate}[label=(\alph*)]
\item If $c=0$, the curve lies on a line through the origin, and its arclength
coordinate along this line is strictly monotone.
\item If $c\neq0$, then $|c|\leqslant|\sigma|\leqslant R_c$ along the curve, where
$R_c<+\infty$ depends only on $c$.
\end{enumerate}
In particular a shrinker curve which passes through the origin, or which is
unbounded, lies on a line through the origin.
\end{lem}

The last assertion is also contained in~\cite[Remark~8.9]{mannovplusch}.

\begin{proof}
Let $p=\langle\sigma\,\vert\,\nu\rangle$. Since $\partial_s\nu=-k\tau$, we have
\[
\partial_sp=-k\langle\sigma\,\vert\,\tau\rangle=p\langle\sigma\,\vert\,\tau\rangle=p\,\partial_s\frac{|\sigma|^2}2\,,
\]
so that $pe^{-|\sigma|^2/2}$ is constant. If $c=0$, then $k=0$ and
$\langle\sigma\,\vert\,\nu\rangle=0$, so the curve is a segment of a line through the
origin with constant unit tangent, which gives (a). Since $|p|\leqslant|\sigma|$,
we have $|c|\leqslant|\sigma|e^{-|\sigma|^2/2}$, which gives both bounds in (b).
\end{proof}

Let $\mathfrak t'_k\to+\infty$ with $D(\mathfrak t'_k)\to0$, which we call a \emph{good sequence}, and
with $\mu_{\mathfrak t'_k}\to\mu$. We write $\SS^k=\widetilde\SS_{\mathfrak t'_k}$, we denote by
$O^1_k,\dots,O^M_k$ the positions of its $3$--points, labeled by $1,\dots,M$.
For a curve--end $(i,e)$, where the curve $e$ is incident to the label $i$, we
denote by $\gamma^k_{i,e}:[0,L^k_{i,e}]\to\R^2$ the arclength parametrization
of $e$ in $\SS^k$ starting at $O^i_k$.

The next proposition refines the compactness of the rescaled networks along
good times in~\cite[Proposition~8.20]{mannovplusch}. It follows the $3$--points
that escape to infinity and gives quantitative convergence of individual arcs.

\begin{proposizione}[Compactness at small shrinker defect]\label{iso:compact}
After passing to a subsequence, the following properties hold.
\begin{enumerate}[label=(\alph*)]
\item For each $i$, either $O^i_k\to Q_i\in\R^2$ or $|O^i_k|\to+\infty$. We denote
by $J$ the set of labels $i$ for which $O^i_k$ converges in $\R^2$.
\item For each curve--end $(i,e)$ with $i\in J$ we have
$L^k_{i,e}\to L_{i,e}\in[0,+\infty]$, and $L_{i,e}=+\infty$ unless $e$ is an
interior curve whose other end--point has label $j\in J$.
\item If $L=L_{i,e}>0$, there is a shrinker curve $\sigma_{i,e}$ on $[0,L]$, or on
$[0,+\infty)$ if $L=+\infty$, parametrized by arclength, with $\sigma_{i,e}(0)=Q_i$,
such that $\gamma^k_{i,e}\to\sigma_{i,e}$ in $C^1([0,\lambda])$ for every finite
$\lambda<L$. If $L<+\infty$, the convergence holds in $C^1$ after the affine
reparametrization of $[0,L^k_{i,e}]$ onto $[0,L]$, and $\sigma_{i,e}(L)=Q_j$.
\item If $L_{i,e}=0$, the unit tangent of $e$ converges uniformly on $e$ to a unit
vector $\tau_{i,e}$ when oriented away from $O^i_k$, and $Q_j=Q_i$ for the
label $j$ of the other end--point.
\item (\emph{Herring condition.}) For $i\in J$ we have
$\sum_e\tau^{\rm out}_{i,e}=0$, where $\tau^{\rm out}_{i,e}=\partial_s\sigma_{i,e}(0)$
if $L_{i,e}>0$ and $\tau^{\rm out}_{i,e}=\tau_{i,e}$ if $L_{i,e}=0$.
\item If $L_{i,e}=+\infty$, then $\sigma_{i,e}$ lies on a line through the origin
and $|\sigma_{i,e}(t)|\geqslant t-|Q_i|$.
\item There are lines $\ell_1,\dots,\ell_N$ through the origin, with
$N\leqslant C_L$, possibly repeated, and unit vectors $v_n$ with
$\ell_n=\R v_n$, such that
\begin{equation}\label{iso:decomp}
\mu=\sum_{(i,e):\,L_{i,e}=+\infty}(\sigma_{i,e})_\#\HH^1\llcorner[0,+\infty)
+\sum_{e:\,0<L_{i,e}<+\infty}(\sigma_{i,e})_\#\HH^1\llcorner[0,L_{i,e}]
+\sum_{n=1}^N\HH^1\llcorner\ell_n\,,
\end{equation}
where the middle sum counts each such curve once. Moreover, there are
$h_k\to+\infty$ with $h_k\leqslant\frac13L^k_{i,e}$ for all the curve--ends with
$i\in J$ and $L_{i,e}=+\infty$, with the following property. Let $A_k$ be the union
of the arcs $\gamma^k_{i,e}([0,h_k])$ over these curve--ends and of the curves
of finite limiting length joining $3$--points with labels in $J$. For every
$R\in\{2^m\,\,\vert\,\,m\geqslant0\}$ and all large $k$, the components of
$(\SS^k\sm A_k)\cap\overline B_{4R}$ which meet $\overline B_{2R}$ are exactly $N$
arcs $\beta^{k,R}_1,\dots,\beta^{k,R}_N$. Each lies in the interior of a single
curve and contains no $3$--point. They admit arclength parametrizations on
$[a^{k,R}_n,b^{k,R}_n]$ with $0$ at a point nearest to the origin, for which
$a^{k,R}_n\to-4R$ and $b^{k,R}_n\to4R$. Let $\phi^{k,R}_n$ be the increasing
affine map from $[-4R,4R]$ onto $[a^{k,R}_n,b^{k,R}_n]$. Then
$\beta^{k,R}_n\circ\phi^{k,R}_n\to(s\mapsto sv_n)$ in $C^1([-4R,4R])$.
In the original arclength parameter the convergence holds in $C^1([-3R,3R])$,
and $\beta^{k,R}_n(s)$ lies outside $\overline B_{2R}$ whenever
$|s|\geqslant3R$ for all sufficiently large $k$.
\item Consequently, for every $R\in\{2^m\}$ and $k$ large, the arcs
$\beta^{k,R}_n$ are pairwise disjoint and disjoint from $A_k$, and
$\SS^k\cap\overline B_{2R}\subseteq A_k\cup\beta^{k,R}_1\cup\dots\cup\beta^{k,R}_N$.
For every $R>0$, all large $k$ and every curve--end with $i\in J$ and
$L_{i,e}=+\infty$, we have $\gamma^k_{i,e}(t)\notin\overline B_R$ for
$R+|Q_i|+1\leqslant t\leqslant h_k$. In particular, if $N=0$, then
$\SS^k\cap\overline B_R\subseteq A_k$ for every $R$ and all large $k$.
\end{enumerate}
\end{proposizione}

\begin{proof}
By formula~\eqref{iso:L2}, for every $R$ the curvature is bounded in $L^2$ on
$\SS^k\cap B_R$, uniformly in $k$, and $\int_{\SS^k\cap B_R}|\mathbf V|^2\to0$.

\emph{Proof of (a) and (b).} Property~(a) follows from the compactness of
$\R^2\cup\{\infty\}$. For (b), the end--points of $\SS^k$ have modulus at least
$d_0e^{\mathfrak t'_k}/\sqrt2$, so that a boundary curve has length at least
$d_0e^{\mathfrak t'_k}/\sqrt2-|O^i_k|\to+\infty$, and an interior curve whose other end--point
escapes has length at least $|O^j_k|-|O^i_k|\to+\infty$. We pass to a subsequence
along which all the $3M$ lengths converge in $[0,+\infty]$.

\emph{Proof of (c).} We fix $\lambda<L$. For $k$ large we have
$\gamma^k_{i,e}([0,\lambda])\subseteq B_R$ with $R=\sup_k|O^i_k|+\lambda+1$. These
maps have unit speed and second derivatives bounded in $L^2(0,\lambda)$, so that
a subsequence converges weakly in $W^{2,2}$ and strongly in $C^1$, and a diagonal
argument with $\lambda\uparrow L$ gives a limit $\sigma$ of class $C^1$ with unit
speed on $[0,L)$. The normal part of the position vector converges uniformly,
because the normals do, and the convergence $\int|\mathbf V|^2\to0$, together with
the weak lower semicontinuity, gives $\partial_s^2\sigma+\sigma^\perp=0$
almost everywhere. Hence $\sigma\in C^2$, and by bootstrapping $\sigma$ is smooth.
If $0<L<+\infty$, the same argument for the maps
$t\mapsto\gamma^k_{i,e}(L^k_{i,e}t)$ on $[0,1]$ gives the convergence on the closed
interval; then $O^j_k=\gamma^k_{i,e}(L^k_{i,e})$ converges, so that $j\in J$ and
$\sigma_{i,e}(L)=Q_j$.

\emph{Proof of (d) and (e).} For (d), we first extract a subsequence along which
the initial unit tangents of all the finitely many collapsing curve--ends
converge. The curve lies in $B_R$ with $R=\sup_k|O^i_k|+1$, and the oscillation
of its unit tangent is at most
$(L^k_{i,e}\int_{\SS^k\cap B_R}\widetilde k^2)^{1/2}\to0$.
This proves uniform convergence to the limiting initial tangent.
Property~(e) follows from
formula~\eqref{eq:herring} at $O^i_k$ and from the convergence of the unit
tangents at $O^i_k$ given by (c) and (d).

\emph{Proof of (f).} If $\sigma=\sigma_{i,e}$ were bounded, with
$\sigma([0,+\infty))\subseteq B_R$, we could choose $\lambda>C_L(R+1)$, and for $k$
large we would have $\gamma^k_{i,e}([0,\lambda])\subseteq B_{R+1}$, contradicting
Proposition~\ref{mD:length}. So $\sigma$ is unbounded, and by
Lemma~\ref{iso:conserved} it runs along a line through the origin with unit speed
in a fixed direction.

\emph{Proof of (g) and (h).} We choose $h_k\to+\infty$ with
$h_k\leqslant\frac13L^k_{i,e}$ and
\[
\sup_{[0,h_k]}\big(|\gamma^k_{i,e}-\sigma_{i,e}|+|\partial_s\gamma^k_{i,e}-\partial_s\sigma_{i,e}|\big)\to0
\]
for all the curve--ends with $i\in J$ and $L_{i,e}=+\infty$. By (f) we have
$|\gamma^k_{i,e}(t)|\geqslant t-|Q_i|-o(1)$ on $[0,h_k]$, which gives the penultimate
assertion of (h), and the length measures of $A_k$ converge to the first two
sums in formula~\eqref{iso:decomp}. Let $\nu$ be the limit of the length measures
of $\mathcal R_k=\SS^k\sm A_k$, which exists as the difference of two convergent
sequences of measures. The closures of the residual intervals on individual
curves have end--points among the cuts $\gamma^k_{i,e}(h_k)$, the escaping
$3$--points and the end--points of the network. All these points leave every
fixed ball.

We fix $R\geqslant1$, and we take $k$ large enough that these points lie
outside $B_{8R}$. Inside $\overline B_{4R}$ the residual intervals therefore
have no cuts or graph vertices. The components $\beta^k_1,\dots,\beta^k_{N_k}$
of $\mathcal R_k\cap\overline B_{4R}$ which meet $\overline B_{2R}$ are compact
sub--arcs of individual curves with both end--points on $\partial B_{4R}$. Each
has length at least $4R$, so $N_k\leqslant C_L$ by
Proposition~\ref{mD:length}. We parametrize $\beta^k_n$ by arclength on an
interval $[a^k_n,b^k_n]$, with $0$ at a point nearest to the origin. This interval
has length at most $4C_LR$ and contains $[-2R,2R]$. After passing to a
subsequence, $a^k_n\to a_n$ and $b^k_n\to b_n$. As in (c), a further subsequence
converges in $C^1$ on compact subintervals of $(a_n,b_n)$ to shrinker curves
$\lambda^R_n$ which meet $\overline B_{2R}$. The convergence holds also on the
closed interval, after the affine reparametrization of $[a^k_n,b^k_n]$ onto
$[a_n,b_n]$. Indeed, by formula~\eqref{iso:L2} the curvature of $\SS^k$ is bounded
in $L^2$ on $B_{5R}$, uniformly in $k$, so that, by the Cauchy--Schwarz
inequality, the unit tangents of the arcs $\beta^k_n$ are H\"older continuous
with exponent $\frac12$ in the arclength, with a constant independent of $k$, up
to the end--points. The affine changes of parameter have slopes tending to $1$,
so the reparametrized curves and their first derivatives are equicontinuous
on $[a_n,b_n]$. Thus
$\lambda^R_n$ is of class $C^1$ on $[a_n,b_n]$ and has its ends on
$\partial B_{4R}$.

We do this for $R=2^m$, $m\geqslant0$. At each radius there are only finitely
many components, uniformly bounded in number, and finitely many choices of
parent component and orientation at the next radius. Successive extraction,
followed by one diagonal subsequence, therefore stabilizes simultaneously at
every dyadic radius the number $N(2^m)$, all parent indices and orientations,
and the limits of all parameter end--points and offsets. More explicitly, each
$\beta^k_n$ for radius $R$ lies in a component $\beta^k_{n'}$ for radius $2R$.
With consistent orientations, its parameter offset has modulus at most
$8C_LR$. The stabilized parent index and convergent offset show that
$\lambda^R_n$ is a sub--arc of $\lambda^{2R}_{n'}$. The
increasing union of such a chain of sub--arcs is a shrinker curve, with one
constant $c$ in Lemma~\ref{iso:conserved}, which meets $\partial B_{2^{m+2}}$ for
every $m$. Hence $c=0$, and every $\lambda^R_n$ is a parametrization with unit
speed of a diameter $\ell_n\cap\overline B_{4R}$. Uniform convergence preserves
the minimizing property at parameter $0$, so $a_n=-4R$, $b_n=4R$ and
$\lambda^R_n(s)=sv_n$. Let $\phi^k_n$ be the increasing affine map from
$[-4R,4R]$ onto $[a^k_n,b^k_n]$. We have $\phi^k_n\to\operatorname{id}$ in $C^1$
and $\beta^k_n\circ\phi^k_n\to\lambda^R_n$ in $C^1([-4R,4R])$ by the
closed--interval convergence above. This also gives $C^1$ convergence in the
original parameter on $[-3R,3R]$. Since $(\phi^k_n)^{-1}(s)=s+o(1)$ uniformly
on $[a^k_n,b^k_n]$, we have $|\beta^k_n(s)|\geqslant|s|-o(1)$ there. Thus for
all large $k$ and $|s|\geqslant3R$ the image lies outside $\overline B_{2R}$.

The arc convergence gives
$\nu\llcorner B_{2R}=\sum_{n\leqslant N(R)}\HH^1\llcorner(\ell_n\cap B_{2R})$.
These decompositions agree on $B_1$, which determines the multiset of
lines through the origin. Hence $N(R)=N$ and
$\nu=\sum_{n\leqslant N}\HH^1\llcorner\ell_n$. This proves (g), with
$\beta^{k,R}_n=\beta^k_n$. In (h), the arcs are disjoint as distinct components,
they are disjoint from $A_k$ by construction, and every point of
$\SS^k\cap\overline B_{2R}$ not in $A_k$ lies on one of them.
\end{proof}

For trees, the next lemma corresponds to~\cite[Lemma~8.10 and Remark~8.34]{mannovplusch}.

\begin{lem}\label{iso:origin}
In the situation of Proposition~\ref{iso:compact} we have $Q_i=0$ for every
$i\in J$, every curve joining $3$--points with labels in $J$ has
$L\in\{0,+\infty\}$, and for every curve--end with $L_{i,e}=+\infty$ we have
$\sigma_{i,e}(t)=t\,\tau^{\rm out}_{i,e}$. Consequently $\mu$ is a cone, the middle
sum in formula~\eqref{iso:decomp} is empty, and the length measures of $A_k$
converge to the first sum.
\end{lem}

\begin{proof}
Let $B=\{i\in J\,\,\vert\,\,Q_i\neq0\}$, and call a curve--end $(i,e)$ with
$i\in B$ \emph{radial} if $L_{i,e}>0$ and $\sigma_{i,e}$ lies on a line through the
origin. A radial curve--end has $\tau^{\rm out}_{i,e}=\pm Q_i/|Q_i|$, and by (e) the
three limiting vectors at label $i$ make angles $2\pi/3$, so at most one of them
is radial.

Let $(i,e)$ be a non--radial curve--end with $i\in B$. If $L_{i,e}>0$,
then $\sigma_{i,e}$ has $c\neq0$ in Lemma~\ref{iso:conserved}, so that it is bounded
and $L_{i,e}<+\infty$ by (f). In either case $L_{i,e}<+\infty$, so (b) gives an
interior curve with other end--point labeled $j\in J$. If $L_{i,e}=0$, then
$Q_j=Q_i\neq0$ by (d). If $L_{i,e}>0$, then
$|Q_j|=|\sigma_{i,e}(L_{i,e})|\geqslant|c|>0$. Thus $j\in B$. The graph with
vertex set $B$ and edges given by the curves carrying a non--radial curve--end
has minimum degree at least two. If $B$ were nonempty this subgraph of a tree
would contain a cycle, so $B=\varempty$.

If a curve joins $3$--points with labels $i,j\in J$ and $0<L<+\infty$, then
$\sigma_{i,e}$ runs from the origin to the origin along a line through the
origin, monotonically by Lemma~\ref{iso:conserved}(a), which is impossible.
Finally, if $L_{i,e}=+\infty$, then $\sigma_{i,e}$ starts at the origin and moves
with unit speed along a line through the origin, so that
$\sigma_{i,e}(t)=t\,\partial_s\sigma_{i,e}(0)$.
\end{proof}

Two labels $i,j\in J$ belong to the same \emph{cluster} if the unique path
between them in the tree consists entirely of curves of limiting length zero.
We also use the cluster to denote its labeled subtree. An \emph{end} of a
cluster $\mathcal K$ is a curve--end $(i,e)$ with $i\in\mathcal K$ and
$L_{i,e}=+\infty$. By Lemma~\ref{iso:origin}, its limiting tangent
$\tau^{\rm out}_{i,e}$ gives the halfline $\R_+\tau^{\rm out}_{i,e}$ in
formula~\eqref{iso:decomp}.

The relations between parabolic and Huisken rescalings are discussed
in~\cite[Remarks~7.4 and~8.22]{mannovplusch}, and the limits of parabolic rescalings are
self--similarly shrinking flows by~\cite[Proposition~8.17]{mannovplusch}.

\begin{corollary}\label{v14:cones}
The limit set $\mathscr T$ and the tangent flows at $(x_0,T)$ are related as
follows.
\begin{enumerate}[label=(\alph*)]
\item Every $\mu\in\mathscr T$ is the length measure of a cone.
\item If $(\mu_s)_{s<0}$ is a tangent flow at $(x_0,T)$, then
$\mu_{-1/2}\in\mathscr T$ and $\mu_s=\mu_{-1/2}$ for every $s<0$. Conversely,
for every $\mu\in\mathscr T$ there is a tangent flow with $\mu_s=\mu$ for all
$s<0$.
\end{enumerate}
\end{corollary}

\begin{proof}
Property~(a) follows from Lemma~\ref{iso:good}, Proposition~\ref{iso:compact} and
Lemma~\ref{iso:origin}. For (b), let the tangent flow be taken along
$\lambda_k$, and let $\mathfrak t_k=-\log(\lambda_k/\sqrt2)$. For $s<0$ we have
$\lambda_k^{-1}(\SS_{T+\lambda_k^2s}-x_0)=\sqrt{-2s}\,\widetilde\SS_{\mathfrak t_k-\frac12\log(-2s)}$.
The corresponding length measure is the push--forward of
$\sqrt{-2s}\,\mu_{\mathfrak t_k-\frac12\log(-2s)}$ under $x\mapsto\sqrt{-2s}\,x$.
For $s=-\frac12$ this gives $\mu_{-1/2}=\lim\mu_{\mathfrak t_k}\in\mathscr T$.
By Lemma~\ref{rc:limits}, $\mu_{\mathfrak t_k-\frac12\log(-2s)}\to\mu_{-1/2}$
for every $s<0$. By (a), $\mu_{-1/2}$ is a cone measure and is invariant under
$\nu\mapsto c\,(x\mapsto cx)_\#\nu$ for $c>0$. Thus $\mu_s=\mu_{-1/2}$ for every
$s<0$. The converse follows in the same way by taking
$\lambda_k=\sqrt2\,e^{-\mathfrak t_k}$ for an increasing sequence with
$\mu_{\mathfrak t_k}\to\mu$.
\end{proof}

\subsection{Thin strips and the zero number}\label{v14:strip}

We now establish two tools for networks which lie in thin strips. The first one
says that a tree with a $3$--point near the center of a thin strip has large
curvature energy, since its curves must turn quickly to stay in the strip. The
second one is the classical monotonicity of the number of intersections with a
fixed segment.

\begin{lem}\label{lem:strip}
Let $\Gamma$ be a smooth embedded regular network whose graph is a tree with at
most $n\geqslant1$ $3$--points, without end--points in $B_1$, and suppose that
$\Gamma\cap B_1\subseteq\{(x,y)\,\,\vert\,\,|y|<\eps\}$ with $0<\eps<\frac1{32(n+1)}$.
If a $3$--point of $\Gamma$ lies in $B_{1/2}$, then
\begin{equation}\label{eq:strip}
\int_{\Gamma\cap B_1}k^2\,\dd s\geqslant\frac{c_0}\eps\,,\qquad
c_0=\frac18\Big(\frac\pi6-\arcsin\frac14\Big)^2>0\,.
\end{equation}
\end{lem}

\begin{proof}
Starting at a $3$--point in $B_{1/2}$, we consider its component in the subgraph
formed by all $3$--points and the curves of length smaller than $8\eps$. This
component includes the starting $3$--point even when it contains no curve.
It is a subtree with at most $n$ $3$--points, since a curve of length smaller than
$8\eps$ starting in $B_{3/4}$ ends in $B_1$, hence not at an end--point. So all its
vertices lie within intrinsic distance $8(n-1)\eps$ of the starting $3$--point,
hence in $B_{3/4}$, because $8n\eps<\frac14$. Let $Q$ be a vertex of order at
most one of this subtree. At least two of the three curves at $Q$ have length at
least $8\eps$, and their first $8\eps$ of arclength lie in
$B_{3/4+8\eps}\subseteq B_1$ and have vertex--free relative interiors.

Of two unit vectors at angle $2\pi/3$, one has vertical component of
modulus at least $\frac12$, and we consider the curve with this tangent at $Q$. If
its vertical component kept a modulus larger than $\frac14$ along the first $8\eps$
of arclength, its vertical displacement would exceed $2\eps$, which is impossible
in the strip. So on an arc of length at most $8\eps$ its tangent turns by at least
$\alpha_0=\frac\pi6-\arcsin\frac14$, and the Cauchy--Schwarz inequality gives
$\alpha_0^2\leqslant8\eps\int_{\Gamma\cap B_1}k^2$.
\end{proof}

\begin{lem}[Zero number on a fixed segment]\label{v14:zero}
Let $\SS_t$ be a curvature flow of a regular network, let
$[t_a,t_b]\subseteq(0,T)$, and let $\Sigma$ be a compact segment of a line $H$.
We assume that for every $t\in[t_a,t_b]$ the following conditions hold.
\begin{enumerate}[label=(\arabic*)]
\item The end--points of $\Sigma$ do not lie on $\SS_t$.
\item No $3$--point and no end--point of $\SS_t$ lies on $\Sigma$.
\end{enumerate}
Then the number $n(t)=\#(\SS_t\cap\Sigma)$ is finite for every $t\in[t_a,t_b]$, and
it is nonincreasing. If for some $t^*\in(t_a,t_b)$ a point of $\SS_{t^*}\cap\Sigma$
is a tangential intersection, then $n(t)<n(t')$ whenever
$t_a\leqslant t'<t^*<t\leqslant t_b$.
\end{lem}

\begin{proof}
Conditions (1) and (2) are open in $t$, so they hold on an interval
$[t_a-\theta_0,t_b]\subseteq(0,T)$ for some $\theta_0>0$, and by compactness there
is $d>0$ such that, for these $t$, the end--points of $\Sigma$ have distance at least
$3d$ from $\SS_t$, and the $3$--points and the end--points of $\SS_t$ have distance at
least $3d$ from $\Sigma$. Then every point of $\SS_t\cap H$ within distance $2d$ of
$\Sigma$ lies on $\Sigma$.

For a curve $e$ we write $\partial_t\gamma^e=A\,\partial_x^2\gamma^e+B\,\partial_x\gamma^e$
with $A=|\partial_x\gamma^e|^{-2}$ and $B$ smooth up to $x=0,1$ for $t>0$; both
sides have normal part $\underline{k}$. The signed distance $u_e(x,t)$ of
$\gamma^e(x,t)$ from $H$ is an affine function of $\gamma^e$, so that it solves
the linear equation $\partial_tu=A\,\partial_x^2u+B\,\partial_xu$. Its zeros are the
points of $e$ on $H$, and its multiple zeros are the tangential intersections. We
use Angenent's theorem~\cite{angen5}: for such an equation on
$I\times(\tau_1,\tau_2]$, where $I$ is a compact interval, with $u\neq0$ at the
end--points of $I$, the number $z(t)$ of zeros of $u(\cdot,t)$ in $I$ is finite
and nonincreasing for $t\in(\tau_1,\tau_2]$, and $z(t_1)>z(t_2)$ whenever
$\tau_1<t_1<t^*<t_2\leqslant\tau_2$ and $u(\cdot,t^*)$ has a multiple zero.

\emph{Finiteness.} Fix $t^*\in(t_a-\theta_0,t_b]$ and a curve $e$. Consider the components of
\[
  \{x\,\vert\,\dist(\gamma^e(x,t^*),\Sigma)<2d\}
\]
containing a zero of $u_e(\cdot,t^*)$. Each corresponding subarc has length
at least $4d$. Indeed it reaches $\Sigma$ and must travel a distance at
least $2d$ on either side of that intersection, since both end--points of $e$
are at distance at least $3d$ from $\Sigma$. There are therefore only
finitely many such components $I_1,\dots,I_m$. Let $I'_j\subseteq I_j$
be the smallest compact interval containing all the points $x\in I_j$ with
$\dist(\gamma^e(x,t^*),\Sigma)\leqslant d$. Its end--points are at distance exactly
$d$ from $\Sigma$, hence they are not zeros, so that $u_e\neq0$ at the end--points of
$I'_j$ on some interval $[t^*-\vartheta,t^*]$, and every point of
$\SS_{t^*}\cap\Sigma$ on $e$ has its parameter in some $I'_j$. Angenent's theorem on
$I'_j\times[t^*-\vartheta,t^*]$ gives finitely many zeros at time $t^*$.

\emph{Local comparison.} We fix $t^*\in[t_a,t_b]$, and we let
$\SS_{t^*}\cap\Sigma=\{q_1,\dots,q_n\}$, with $q_i=\gamma^{e_i}(p_i,t^*)$, where
$p_i\in(0,1)$ by (2) and $q_i$ is interior to $\Sigma$ by (1). We choose
$\eta,\varrho>0$ such that the intervals $I_i=[p_i-\eta,p_i+\eta]$ are disjoint on
each curve, $u_{e_i}(p_i\pm\eta,t^*)\neq0$,
$\gamma^{e_i}(I_i,t^*)\subseteq B_{\varrho/2}(q_i)$ and
$B_\varrho(q_i)\cap H\subseteq\Sigma$. The compact sets
$\gamma^e([0,1]\sm\bigcup_{e_i=e}(p_i-\eta,p_i+\eta),t^*)$ do not meet $\Sigma$. By
continuity there is $\theta\in(0,\theta_0)$ such that, for $|t-t^*|\leqslant\theta$,
these sets still do not meet $\Sigma$, $u_{e_i}(p_i\pm\eta,t)\neq0$ and
$\gamma^{e_i}(I_i,t)\subseteq B_\varrho(q_i)$. Then $n(t)=\sum_iz_i(t)$ for
$|t-t^*|\leqslant\theta$ and $t\in[t_a,t_b]$, where $z_i(t)$ is the number of
zeros of $u_{e_i}(\cdot,t)$ in $I_i$, with $z_i(t^*)=1$, and by Angenent's theorem
on $I_i\times[t^*-\theta,t^*+\theta]$ each $z_i$ is nonincreasing. Hence
$n(t)\geqslant n(t^*)$ for $t\in(t^*-\theta,t^*]$ and $n(t)\leqslant n(t^*)$ for
$t\in[t^*,t^*+\theta]$. If $q_i$ is a tangential intersection and
$t^*\in(t_a,t_b)$, then $z_i(t_1)>z_i(t_2)$ for $t^*-\theta<t_1<t^*<t_2<t^*+\theta$,
so that $n(t_1)>n(t_2)$.

\emph{Conclusion.} If $t_a\leqslant t_1<t_2\leqslant t_b$ and $n(t_2)>n(t_1)$, let
$t'=\sup\{t\in[t_1,t_2]\,\,\vert\,\,n\leqslant n(t_1)\text{ on }[t_1,t]\}$. The local
comparison at $t'$ gives $n(t')\leqslant n(t_1)$ and $n\leqslant n(t_1)$ on
$[t',t'+\theta]$, so that $t'=t_2$, which is a contradiction. The strict inequality
follows from the local one and from the monotonicity.
\end{proof}

\subsection{Planar topology of trees in a Jordan domain}\label{v14:topology}

The classification in Section~\ref{v14:class} uses the planar topology of a
tree $\Gamma$ whose end--points lie on the boundary of a Jordan domain $\Omega$.
Each component of $\Omega\sm\Gamma$ is bounded by the path between two consecutive
end--points and by the boundary arc between them (Lemma~\ref{sh:regions} and
Figure~\ref{fig:regions}). For a subtree, the end--points beyond each exterior edge
form a consecutive block (Lemma~\ref{mB:blocks}).

We use the following consequences of the Jordan curve theorem and of the
Jordan--Schoenflies theorem; see \cite[Chapter~2]{MoharThomassen} and
\cite[Chapters~4, 9]{Moise}.

\begin{lem}\label{v14:jordan}
Let $\Omega\subseteq\R^2$ be a bounded Jordan domain.
\begin{enumerate}[label=(\alph*)]
\item There is a homeomorphism $h$ of $\R^2$ with $h(\Omega)=B_1$ and
$h(\partial \Omega)=\partial B_1$.
\item Let $X\subseteq\overline \Omega$ be closed and $p\in\partial \Omega\sm X$. Then $p$ has
arbitrarily small neighborhoods $V$ with $V\cap \Omega$ connected and disjoint from
$X$. In particular $V\cap \Omega$ lies in one component $D$ of $\Omega\sm X$, and for
every $y\in D$ there is a path from $y$ to $p$ in $D\cup\{p\}$.
\item Let $z_1\neq z_2$ be points of $\partial \Omega$, and let $c$ and $c'$ be points
of the two different components of $\partial \Omega\sm\{z_1,z_2\}$. Then every path
$\kappa$ in $\overline \Omega$ from $z_1$ to $z_2$ meets every path $\lambda$ in
$\overline \Omega$ from $c$ to $c'$.
\item (\emph{Plane graphs.}) Let $G\subseteq\R^2$ be a connected graph whose edges
are Jordan arcs meeting only at common end--points, with $V$ vertices and $E$
edges. Then $\R^2\sm G$ has $E-V+2$ components, the \emph{faces}. If $G$ is
$2$--connected, the boundary of every face is a cycle of $G$, and every edge lies
on the boundary of exactly two faces.
\end{enumerate}
\end{lem}

\begin{proof}
Property~(a) is the Jordan--Schoenflies theorem, and (d) is
\cite[Section~2.2 and Proposition~2.1.5]{MoharThomassen}. For (b), for $r$ small
the sets $V=h^{-1}(B_r(h(p)))$ are neighborhoods of $p$ disjoint from $X$, and
$h(V\cap \Omega)=B_r(h(p))\cap B_1$ is convex. We join $y$ to a point of $V\cap \Omega$
inside $D$, and this point to $p$ by the preimage of a segment.

For (c), by (a) we may assume $\Omega=B_1$. Let $\kappa$ and $\lambda$ be as in the
statement, and assume that $c,c'\notin\kappa$, since otherwise there is nothing
to prove. Let $\kappa'\subseteq\kappa$ be an arc from
$z_1$ to $z_2$, and let $\alpha$ be the arc formed by the segments $[z_1,2z_1]$ and
$[2z_2,z_2]$ and by the arc of $\partial B_2$ from $2z_1$ to $2z_2$ through $2c$.
Then $Z=\kappa'\cup\alpha$ is a Jordan curve and $Z\cap\overline B_1=\kappa'$. The
segment $[c,3c]$ meets $Z$ only at $2c$, where $Z$ is a circular arc crossed
transversally, and $3c$ lies in the unbounded component of $\R^2\sm Z$, so that
$c$ lies in the bounded one. The segment $[c',3c']$ does not meet $Z$, so that
$c'$ lies in the unbounded one. Hence $\lambda$ meets $Z$, and
$\lambda\cap Z\subseteq\overline B_1\cap Z=\kappa'$.
\end{proof}

\begin{lem}\label{sh:regions}
Let $\Omega$ be a bounded Jordan domain and $\Gamma\subseteq\overline \Omega$ an embedded tree
whose edges are regular $C^1$ arcs, with $L\geqslant2$ vertices of order one,
its \emph{end--points}, such that $\Gamma\cap\partial \Omega$ is the set of its end--points. We fix the counterclockwise orientation of $\partial \Omega$ and
label the end--points $E_1,\dots,E_L$ in this cyclic order, with indices modulo $L$.
We denote by $A_i$ the open arc traversed in this orientation from $E_i$ to
$E_{i+1}$ and containing no end--point (so the two arcs are distinguished also when
$L=2$), and by $\pi_i$ the path of the tree from $E_i$ to $E_{i+1}$.
\begin{enumerate}[label=(\alph*)]
\item The set $\Omega\sm\Gamma$ has exactly $L$ components $R_1,\dots,R_L$, the
\emph{regions}. The region $R_i$ is the bounded component of
$\R^2\sm(\pi_i\cup\overline{A_i})$, and $\partial R_i=\pi_i\cup\overline{A_i}$; in
particular $\Omega\cap\partial R_i$ is the path $\pi_i$ without its two end--points. Every
point of $A_i$ has a neighborhood $V$ with $V\cap \Omega\subseteq R_i$.
The positive orientation of $\partial R_i$ traverses $A_i$ from $E_i$ to
$E_{i+1}$ and returns along $\pi_i$.
\item We have $\Omega\cap\overline{R_i}\cap\overline{R_k}=\Omega\cap\pi_i\cap\pi_k$ for
$i\neq k$.
\item Every edge $e$ lies on exactly two of the paths $\pi_i$. If $x$ is an
interior point of $e$ and $D\subseteq \Omega$ is a ball centered at $x$ such that
$D\cap\Gamma$ is an arc of $e$ dividing $D$ into two components, then these
components lie in the two different regions whose boundary paths contain $e$.
\item Let $\kappa:[0,1]\to \Omega$ be a curve with $\kappa(0)\in R_i$, $\kappa(1)\in R_k$
and $\kappa^{-1}(\Gamma)=\{t_1<\dots<t_n\}$. Then there are regions
$R_i=\mathcal Q_0,\mathcal Q_1,\dots,\mathcal Q_n=R_k$ with
$\kappa((t_m,t_{m+1}))\subseteq\mathcal Q_m$, where $t_0=0$ and $t_{n+1}=1$, and
$\kappa(t_m)\in \Omega\cap\overline{\mathcal Q_{m-1}}\cap\overline{\mathcal Q_m}$. If
$\kappa(t_m)$ is an interior point of an edge $e$, then $\mathcal Q_{m-1}$ and
$\mathcal Q_m$ are among the two regions of $e$ in~(c).
\end{enumerate}
\end{lem}

\RegionsFigure

\begin{proof}
\emph{Proof of (a).} If $L=2$, the tree is an arc, and we subdivide it and the two
arcs $A_i$ by an interior vertex each; this changes neither the faces below nor
the argument. The plane graph $G=\Gamma\cup\partial \Omega$, whose edges are the edges of
$\Gamma$ and the arcs $A_i$, subdivided if $L=2$, is connected. If $\Gamma$ has
$V_\Gamma$ vertices, then $G$ has $V_\Gamma$ vertices and $(V_\Gamma-1)+L$ edges, up
to the same number added to both counts when $L=2$. By
Lemma~\ref{v14:jordan}(d) it has $L+1$ faces. One of them is $\R^2\sm\overline \Omega$,
which is connected, open, disjoint from $G$ and has boundary $\partial \Omega\subseteq G$;
the other ones are the components of $\Omega\sm\Gamma$, since $\Gamma\subseteq\overline \Omega$.
So $\Omega\sm\Gamma$ has $L$ components.

The graph $G$ is $2$--connected. Indeed, removing a vertex $v$ of $\Gamma$ which is
not an end--point leaves subtrees each containing an end--point of $\Gamma$, since a component
of $\Gamma\sm\{v\}$ with one vertex is an end--point, and one with several vertices has at
least two vertices of order one, at most one of which is adjacent to $v$. These
subtrees are joined through the circle $\partial \Omega$. Removing an end--point leaves
the tree connected and attached to the arc $\partial \Omega\sm\{E\}$. Hence every face
is bounded by a cycle of $G$, and every edge lies on the boundary of exactly two
faces. The arc $A_i$ lies on the boundary of $\R^2\sm\overline \Omega$, hence of exactly
one bounded face. Since $\Gamma$ has no cycle, the boundary cycle of a bounded face
contains an arc $A_i$. There are $L$ bounded faces and $L$ arcs, so each bounded
face $R_i$ contains exactly one arc, $A_i$, in its boundary cycle, and the rest of
the cycle is a path in $\Gamma$ from $E_i$ to $E_{i+1}$, that is, $\pi_i$. So
$\partial R_i=\pi_i\cup\overline{A_i}$, which is a Jordan curve, and $R_i$, being
connected, open and bounded with this boundary, is the bounded component of its
complement. For $p\in A_i$, Lemma~\ref{v14:jordan}(b) with $X=\Gamma$ gives a
neighborhood $V$ with $V\cap \Omega$ connected and contained in one region. The point
$p$ lies in the closure of that region, and $R_i$ is the only bounded face with
$A_i$ on its boundary. Along $A_i$, $R_i$ and $\Omega$ occupy the same local side,
so their positively oriented boundaries traverse $A_i$ in the same direction.
This can be seen in the disk coordinates of Lemma~\ref{v14:jordan}(a) using an
orientation--preserving homeomorphism.

\emph{Proof of (b), (c) and (d).} Distinct components are open and disjoint, so
that $\overline{R_i}\cap\overline{R_k}\subseteq\partial R_i\cap\partial R_k$, and
inside $\Omega$ this set is $\pi_i\cap\pi_k$; conversely, $\pi_i\cap\pi_k\cap \Omega$ lies in
both closures. This proves (b).

For (c), the two faces with $e$ on their boundary are bounded, since the boundary
of $\R^2\sm\overline \Omega$ is $\partial \Omega$, so that $e$ lies on exactly two paths
$\pi_i$. Each of the two components $D_\pm$ of $D\sm e$ is connected and disjoint
from $G$, so it lies in a face $F_\pm$, and $x\in\partial F_\pm$, so that
$e\subseteq\partial F_\pm$, since the boundary of a face is a cycle of $G$, by
Lemma~\ref{v14:jordan}(d). Conversely, each of the two faces whose boundary
contains $e$ has $x$ in its closure, so it meets $D\sm e$ and it contains $D_+$ or
$D_-$. Hence $F_+$ and $F_-$ are distinct, and they are these two faces.

Finally, each set $\kappa((t_m,t_{m+1}))$ is connected and does not meet $\Gamma$,
so it lies in one region, and $\kappa(t_m)$ is in the closure of the two adjacent
ones. The last assertion of (d) follows from (c), applied with a small ball
around $\kappa(t_m)$.
\end{proof}

Under hypothesis~\ref{hyp:HU} we label the end--points $P^1,\dots,P^{M+2}$ in the
counterclockwise order of $\partial \Omega$. We write $R_i(t)$ for the region of
$\Omega\sm\SS_t$ whose boundary contains the arc $A_i$ from $P^i$ to $P^{i+1}$ and
$\pi_i$ for the path of the tree from $P^i$ to $P^{i+1}$. The fixed end--points
and the fixed graph give the same labels at every time. Under a similarity,
the image of $R_i(t)$ has the same label $i$, as determined by the image of
$A_i$.

\subsubsection*{Directed subtrees}

Let $\mathrm T$ be the graph of a tree all of whose vertices have order one or
three. For a nonempty set $Y$ of $3$--points, we denote by $\mathrm T[Y]$ the
\emph{subgraph induced on} $Y$: its vertices are the elements of $Y$, and its
edges are the edges of $\mathrm T$ with both end--points in $Y$. If $\mathrm T[Y]$ is
connected we call it a \emph{subtree with $3$--point set $Y$}; it has $\#Y-1$
edges. Its \emph{outgoing curve--ends} are the curve--ends $(i,e)$ with $i\in Y$ and
$e$ not an edge of $\mathrm T[Y]$; there are $3\#Y-2(\#Y-1)=\#Y+2$ of them, on
distinct edges.

\begin{definizione}\label{v14:directed}
A \emph{directed subtree} is a subtree $K=\mathrm T[Y]$ together with a unit
vector $\tau_{i,e}$ for every curve--end $(i,e)$ with $i\in Y$, such that the three
vectors at each $3$--point of $K$ sum to zero, and $\tau_{j,e}=-\tau_{i,e}$ for every
edge $e$ of $K$ joining $i$ and $j$. The outgoing curve--ends of $K$ are also
called its \emph{exterior curve--ends}, and their vectors its \emph{exterior
directions}. We also say that these vectors form a \emph{hexagonal labeling} of
$K$.
\end{definizione}

The limiting unit tangents of a collapsing cluster give a directed subtree in
this sense. In any directed subtree the vectors lie in one system of six
directions and satisfy the following balance laws.

Assertion~(a) of the next lemma is also shown in the proof
of~\cite[Lemma~8.10]{mannovplusch}.

\begin{lem}\label{mB:dirs}
Let $K$ be a directed subtree with $n\geqslant1$ $3$--points.
\begin{enumerate}[label=(\alph*)]
\item There is a unit vector $e_0$ such that every vector of $K$ is $\zeta^ke_0$
with $k\in\mathbb Z/6$. The $3$--points split into two \emph{parity} classes, with
vectors $\{e_0,\zeta^2e_0,\zeta^4e_0\}$ and $\{\zeta e_0,\zeta^3e_0,\zeta^5e_0\}$
respectively, and adjacent $3$--points have opposite parities.
\item (\emph{Balance.}) For every $Y'\subseteq Y$ with $\mathrm T[Y']$ connected, the
outgoing vectors of $\mathrm T[Y']$, with respect to $\mathrm T[Y']$, sum to zero;
there are $\#Y'+2$ of them.
\item (\emph{Noncollinearity.}) For every unit vector $w$, a $3$--point has at most
one of its three vectors in $\{w,-w\}$. Consequently no $\mathrm T[Y']$ as in (b)
has all its outgoing vectors in $\{w,-w\}$.
\item The exterior directions of $K$ contain at least three distinct vectors, and
all the angular gaps between cyclically consecutive distinct exterior directions
are smaller than $\pi$. A family of $q\geqslant1$ unit vectors contained in a
closed convex sector of opening smaller than $\pi$, or in a single ray, does not
sum to zero.
\item Two exterior curve--ends with the same direction lie at two distinct,
non--adjacent $3$--points of the same parity. In particular, repeated exterior
directions require $n\geqslant3$.
\end{enumerate}
\end{lem}

\begin{proof}
\emph{Proof of (a).} The three vectors at a $3$--point sum to zero, so they make
angles $2\pi/3$. If they are $\{e,\zeta^2e,\zeta^4e\}$ and $v$ is the vector
of an edge of $K$ at this $3$--point, the other end--point carries the vector
$-v=\zeta^3v$, so that it belongs to the other class. The claim follows by
induction along $K$.

\emph{Proof of (b) and (c).} For (b), we sum the Herring identities over $Y'$: the
two curve--ends of an edge of $\mathrm T[Y']$ cancel. For (c), two of the three
vectors at a $3$--point make the angle $2\pi/3$, while $w$ and $-w$ make the
angle $\pi$. If all the outgoing vectors of $\mathrm T[Y']$ were in $\{\pm w\}$,
every $3$--point of $\mathrm T[Y']$ would have at most one outgoing curve--end, hence
order at least two in the finite tree $\mathrm T[Y']$, which is impossible.

\emph{Proof of (d) and (e).} If the exterior directions took at most two values,
their zero sum would force them into a set $\{\pm w\}$, contrary to (c). If a gap
were at least $\pi$, all the directions would lie in a closed half--plane
$\{\langle x\,\vert\,u\rangle\geqslant0\}$, and the zero sum would force
$\langle\cdot\,\vert\,u\rangle=0$ on all of them, that is, at most two values. The
vectors in a closed convex sector of opening smaller than $\pi$, or on a ray, have
positive inner product with a fixed unit vector, so they do not sum to zero.
Finally, distinct curve--ends at one $3$--point have distinct vectors, and $3$--points
with a common vector have the same parity by (a), so they are not adjacent.
\end{proof}

\begin{lem}\label{mA:turn}
Let $(Q,e)$ and $(Q',e')$ be two distinct exterior curve--ends of a directed
subtree $K$, with vectors $w=\tau_{Q,e}$ and $w'=\tau_{Q',e'}$, and let
$Q=J_1,J_2,\dots,J_m=Q'$ be the $3$--points of the path of $K$ from $Q$ to $Q'$,
with $m=1$ if $Q=Q'$. We travel along $e$ into $Q$, along the path, and out along
$e'$. At each $J_l$ the direction of travel, read off from the vectors, is
multiplied by $\zeta^{\epsilon_l}$ with $\epsilon_l\in\{1,-1\}$, and
\begin{equation}\label{mA:turneq}
w'=-\zeta^{\epsilon_1+\dots+\epsilon_m}\,w\,.
\end{equation}
Hence $w'=w$ if and only if $\epsilon_1+\dots+\epsilon_m\equiv3$ modulo $6$, which
forces $m$ to be odd and $m\geqslant3$; and $w'=-w$ if and only if
$\epsilon_1+\dots+\epsilon_m\equiv0$ modulo $6$, which forces $m$ to be even and
$m\geqslant2$.
\end{lem}

\begin{proof}
When we arrive at a $3$--point with direction of travel $d$, the arriving curve--end
has vector $-d$, and by Lemma~\ref{mB:dirs}(a) the other two vectors are
$-d\zeta^{\pm2}=d\zeta^{\mp1}$. The direction of travel along $e$ into $Q$ is $-w$,
and along $e'$ out of $Q'$ it is $w'$, which gives formula~\eqref{mA:turneq}.
Finally, a sum of $m$ numbers $\pm1$ has the parity of $m$ and modulus at most
$m$.
\end{proof}

\subsubsection*{Blocks of end--points}

In the next lemma $\SS$ is a time slice of a flow as in hypothesis~\ref{hyp:HU}, with
graph $\mathrm T$, and $K=\mathrm T[Y]$ is a subtree with $n\geqslant1$ $3$--points
and exterior curve--ends $e_1,\dots,e_p$, where $p=n+2\geqslant3$, at the
$3$--points $x_1,\dots,x_p$ of $K$, which are not necessarily distinct. For each $a$
we denote by $T_a$ the closure of the component of $\SS\sm K$ containing the
interior of $e_a$, that is, the edge $e_a$ and everything beyond it, and by
$\mathcal L_a=T_a\cap\partial \Omega$ the set of original end--points of $\SS$ belonging
to $T_a$. Thus the attachment point $x_a$ is not in $\mathcal L_a$. Each $T_a$
is a tree in which $x_a$ has order one and every other vertex of order one
is an original end--point, so that $\mathcal L_a\neq\varempty$; the trees $T_a$ are pairwise
edge--disjoint, and the sets $\mathcal L_a$ form a partition of the end--points. For a
region $R=R_i$ we write $\pi(R)=\pi_i$.

\begin{lem}\label{mB:blocks}
We suppose that there is a closed ball $B\subseteq \Omega$ with $K\subseteq B^\circ$
such that $\SS\cap B$ consists of $K$ and of initial arcs of $e_1,\dots,e_p$,
and $\SS\cap\partial B=\{b_1,\dots,b_p\}$ consists precisely of their transverse
crossings, one on each initial arc, in counterclockwise order. Let
$U_a$ be the component of $B^\circ\sm\SS$ whose closure contains the open arc of
$\partial B$ from $b_a$ to $b_{a+1}$ counterclockwise, and $R(a)$ the region of
$\Omega\sm\SS$ containing it, with indices modulo $p$. Then the following
properties hold.
\begin{enumerate}[label=(\alph*)]
\item The regions $R(1),\dots,R(p)$ are distinct. The path $\pi(R(a))$ contains
$e_a$ and $e_{a+1}$, the two regions whose boundary paths contain $e_a$ are
$R(a-1)$ and $R(a)$, and $R(1),\dots,R(p)$ are exactly the regions whose boundary
path contains two exterior curve--ends of $K$.
\item Each $\mathcal L_a$ is a block of cyclically consecutive end--points.
The blocks $\mathcal L_1,\dots,\mathcal L_p$ occur in this counterclockwise order
on $\partial \Omega$. The outer boundary arc of $R(a)$ runs counterclockwise
from the last end--point of $\mathcal L_a$ to the first of $\mathcal L_{a+1}$.
\end{enumerate}
At any other time of the flow, we denote by $R(a)$ the region whose boundary arc
is the one described in~(b). Then all the statements of (a) and (b), except the
inclusion $U_a\subseteq R(a)$, hold at every time.
\end{lem}

\begin{proof}
\emph{Proof of (a).} Lemma~\ref{sh:regions}, applied to the Jordan domain
$B^\circ$ and to the tree $\SS\cap B$ with end--points $b_1,\dots,b_p$, shows that the
sets $U_a$ are the $p$ components of $B^\circ\sm\SS$, and that
$B^\circ\cap\partial U_a$ is the path of $\SS\cap B$ between $b_a$ and $b_{a+1}$
with those two points removed. It consists of the initial portions of $e_a$
and $e_{a+1}$ in $B^\circ$ and the path in $K$ between $x_a$ and $x_{a+1}$.
Since $U_a\subseteq R(a)$, the interior points of those initial portions lie in
$\Omega\cap\partial R(a)\subseteq\pi(R(a))$. A path between end--points of
the tree that contains an interior point of an edge contains the whole edge.
Let $D$ be a small ball centered at $b_a$ such that $D\cap\SS$ is an arc of
$e_a$ crossing $\partial B$ transversally.
The two components of $D\sm e_a$ contain points of $B^\circ$ close to the two arcs
of $\partial B$ adjacent to $b_a$, so they meet $R(a-1)$ and $R(a)$ respectively,
and hence they lie in them. By Lemma~\ref{sh:regions}(c) these are the two
regions whose paths contain $e_a$, and they are distinct.

A path of the tree between two end--points meets $Y$ in a subpath, so it contains at
most two exterior curve--ends of $K$, namely the edges through which it enters and
leaves $K$. If $R(a)=R(b)$ with $a\neq b$, its path would contain at least three
curve--ends among $e_a,e_{a+1},e_b,e_{b+1}$, so the regions $R(a)$ are distinct.
Finally, if $\pi(R)$ contains an exterior curve--end $e_a$, then
$R\in\{R(a-1),R(a)\}$.

\emph{Proof of (b).} We color each end--point with the index $a$ such that the end--point
belongs to $\mathcal L_a$. A path of the tree between end--points of the same color
stays in $T_a$, while a path between end--points of different colors passes through
$K$ and contains two exterior curve--ends. So the cyclically consecutive end--points
$P^i$ and $P^{i+1}$ have different colors exactly when $\pi_i$ contains two
exterior curve--ends, that is, by (a), for exactly $p$ indices $i$, namely those of
the boundary arcs of $R(1),\dots,R(p)$. In a cyclic sequence in which $p$ colors
occur there are at least $p$ changes of color, with equality if and only if every
color class is a cyclic interval. Thus each $\mathcal L_a$ is a block.

Orient $\partial U_a$ and $\partial R(a)$ positively. By Lemma~\ref{sh:regions}(a),
$\partial U_a$ traverses the circle arc from $b_a$ to $b_{a+1}$ and returns along
the tree, inward on $e_{a+1}$ and outward on $e_a$. Along the shared initial
arcs the two faces lie locally on the same side, by $U_a\subseteq R(a)$.
Their positive boundary orientations therefore agree there. The oriented tree
path of $\partial R(a)$ runs from an end--point of $\mathcal L_{a+1}$ to one of
$\mathcal L_a$. Its outer boundary arc consequently runs counterclockwise
from $\mathcal L_a$ to $\mathcal L_{a+1}$. This holds for every $a$ and gives
both the cyclic block order and the specified arc between successive blocks.

The last assertion holds because (b), and the statements of (a) about the paths
$\pi(R(a))$, concern only the graph, the fixed end--points and the labels of the
regions: the edge $e_a$ lies on $\pi_i$ if and only if exactly one of the end--points
$P^i$, $P^{i+1}$ lies in $\mathcal L_a$.
\end{proof}

\subsubsection*{Clusters}

We return to the situation of Proposition~\ref{iso:compact} and
Lemma~\ref{iso:origin}, and we show that the clusters are directed subtrees, so
that the previous lemmas apply to them.

That the $3$--points of a core and its ends are related as in the next lemma is
also proved, by induction, in the proof of~\cite[Lemma~8.10]{mannovplusch}.

\begin{lem}\label{mA:hex}
Let $\mathcal K$ be a cluster with $n$ $3$--points.
\begin{enumerate}[label=(\alph*)]
\item There is a unit vector $e_0$ such that every vector $\tau^{\rm out}_{i,e}$
with $i\in\mathcal K$ is equal to $\zeta^{l(i,e)}e_0$ with $l(i,e)\in\mathbb Z/6$,
the \emph{label} of $(i,e)$. At each $3$--point the three labels are
$\{l_i,l_i+2,l_i+4\}$ for some $l_i\in\mathbb Z/6$. On a collapsed curve
$e=O^iO^j$ we have $l(j,e)=l(i,e)+3$. For large $k$, the counterclockwise order
of the three curves at $O^i_k$ is the counterclockwise order of their
corresponding labeled directions.
\item A curve joining two $3$--points of $\mathcal K$ is collapsed. Hence $\mathcal K$
spans the subtree $\mathrm T[\mathcal K]$, whose edges are the collapsed curves, and
with the vectors $\tau^{\rm out}$ it is a directed subtree. Its exterior curve--ends
are the ends of $\mathcal K$; they lie on $n+2$ distinct curves, whose other
end--points are not in $\mathcal K$.
\item (\emph{Balance.}) For every $Y\subseteq\mathcal K$ with $\mathrm T[Y]$
connected, the outgoing curve--ends of $\mathrm T[Y]$ are $\#Y+2$ in number, and
their vectors $\tau^{\rm out}$ sum to zero.
\item (\emph{Noncollinearity.}) For every such $Y$ the outgoing directions do not
lie on one line. The directions of the ends of $\mathcal K$ take $q\geqslant3$
distinct values, and all the gaps between cyclically consecutive ones are smaller
than $\pi$.
\end{enumerate}
\end{lem}

\begin{proof}
We first prove (b). By Lemma~\ref{iso:origin}, a curve $e$ joining two $3$--points
$O^i,O^j\in\mathcal K$ has $L\in\{0,+\infty\}$, and if $L=+\infty$, then $e$ and the
path of collapsed curves from $O^j$ to $O^i$ would form a cycle. A curve--end at a
$3$--point of $\mathcal K$ which is not on a collapsed curve has $L=+\infty$, by
Proposition~\ref{iso:compact}(b) and Lemma~\ref{iso:origin}, so it is an end. By
Proposition~\ref{iso:compact}(d),(e) the vectors satisfy the rules of
Definition~\ref{v14:directed}.

The first assertions of (a) are Lemma~\ref{mB:dirs}(a). The unit tangents of the
three curves at $O^i_k$ converge to three vectors at mutual angles $2\pi/3$,
and the cyclic order of three embedded arcs leaving a point with distinct tangents
is the cyclic order of the tangents. Finally, (c) and (d) are
Lemma~\ref{mB:dirs}(b),(c),(d).
\end{proof}

The next lemma is the topological core of the classification of
Section~\ref{v14:class}: a configuration which is close to a balanced union of
rays near the origin cannot coexist, disjointly, with a second balanced
configuration near the origin, unless all the rays are collinear.

\begin{lem}\label{red:sep}
Let $\Gamma^k$ and $\Gamma'^k$ be disjoint subsets of embedded networks $\SS^k$, and
let $w_1,\dots,w_p$, with $p\geqslant2$, and $w'_1,\dots,w'_q$, with
$q\geqslant1$, be unit vectors, not necessarily distinct, with
$\sum_aw_a=0=\sum_bw'_b$. We assume the following.
\begin{enumerate}[label=(\alph*)]
\item The set $\Gamma^k$ is the union of a set $Z^k\subseteq B_{r_k}$, with
$r_k\to0$, and of $p$ arcs $\alpha^k_a:[0,\frac32]\to\R^2$, parametrized by
arclength and contained in curves of $\SS^k$, with $\alpha^k_a(0)\in Z^k$,
$\alpha^k_a\to(t\mapsto tw_a)$ in $C^1([0,\frac32])$, and the arcs
$\alpha^k_a([\frac18,\frac32])$ pairwise disjoint. Moreover $\Gamma^k\cap\overline B_{5/4}$
is a tree, a subgraph of $\SS^k$ with vertices added at the points of
$\partial B_{5/4}$, whose vertices of order one are exactly its $p$ points on
$\partial B_{5/4}$.
\item The set $\Gamma'^k$ is path--connected, it is contained in $B_{6/5}$, and it
contains points $x^k_b\to w'_b$, for $b=1,\dots,q$.
\end{enumerate}
We pass to a subsequence along which the counterclockwise order of the points
$\alpha^k_a\cap\partial B_1$ does not depend on $k$, we number the arcs in this
order, and we let $S_a$ be the closed sector from $w_a$ counterclockwise to
$w_{a+1}$ if $w_{a+1}\neq w_a$, and $S_a=\R_+w_a$ if $w_{a+1}=w_a$, with indices
modulo $p$. Then there is $a$ such that $w'_b\in S_a$ for all $b$. Consequently,
if the vectors $w_a$ do not lie on one line, (a) and (b) cannot hold for all large
$k$, and if all the vectors $w_a$ lie on a line $\R v$, then $w'_b\in\R v$ for all
$b$.
\end{lem}

\begin{proof}
\emph{Step 1: polar graphs.} For $k$ large we have
$\frac{\dd}{\dd t}|\alpha^k_a(t)|^2>0$ on $[\frac18,\frac32]$ and
$|\alpha^k_a(t)|<\frac14$ for $t\leqslant\frac18$, so that $\alpha^k_a$ meets every
circle $\partial B_r$ with $r\in[\frac14,\frac54]$ exactly once and transversally,
and $\alpha^k_a\cap\{\frac14\leqslant|x|\leqslant\frac54\}$ is a polar graph
$\phi=f^k_a(r)$, with $f^k_a\to\arg w_a$ uniformly. These arcs are disjoint, so
the cyclic order of $f^k_1(r),\dots,f^k_p(r)$ does not depend on $r$, and we
choose lifts with $f^k_a<f^k_{a+1}<f^k_a+2\pi$, where $f^k_{p+1}=f^k_1+2\pi$.
After passing to a subsequence, $f^k_{a+1}-f^k_a\to g_a\in[0,2\pi]$ uniformly, with
$\sum_ag_a=2\pi$ and $g_a\equiv\arg w_{a+1}-\arg w_a$. Not all the vectors $w_a$ are
equal, since they sum to zero, so $g_a<2\pi$. Thus $g_a=0$ if $w_{a+1}=w_a$, and
otherwise $g_a$ is the counterclockwise angle from $w_a$ to $w_{a+1}$, that is, the
opening of $S_a$. Let
\[
V^k_a=\Big\{\frac14<r<\frac54,\ f^k_a(r)<\phi<f^k_{a+1}(r)\Big\}\,.
\]
This set is connected, it does not meet $\Gamma^k$, and its closure contains the
open arc of $\partial B_{5/4}$ between the $a$th and the $(a+1)$th points of
$\Gamma^k$ on this circle.

\emph{Step 2: the sector containing $\Gamma'^k$.} By Lemma~\ref{sh:regions},
applied to $B_{5/4}$ and to the tree $\Gamma^k\cap\overline B_{5/4}$, the set
$B_{5/4}\sm\Gamma^k$ has exactly $p$ components $U^k_a$, where $U^k_a$ contains all
the points of $B_{5/4}$ near the open arc between the $a$th and the $(a+1)$th
boundary points. So $V^k_a\subseteq U^k_a$, and
$\{\frac14<|x|<\frac54\}\sm\Gamma^k=\bigcup_aV^k_a$. The set $\Gamma'^k$ is
path--connected and contained in $B_{5/4}\sm\Gamma^k$, so it lies in one component
$U^k_{a(k)}$, and for $k$ large its points $x^k_b$ lie in $V^k_{a(k)}$. We pass to
a subsequence with $a(k)=a$ and we let $k\to+\infty$: then $w'_b\in S_a$ for all $b$.

\emph{Step 3: consequences.} If the vectors $w_a$ do not lie on one line, the
nonzero numbers $g_a$ are the gaps between cyclically consecutive distinct
directions, which are smaller than $\pi$ by the argument of
Lemma~\ref{mB:dirs}(d). So $S_a$ is a closed convex sector of opening smaller than
$\pi$, or a ray, and $\sum_bw'_b\neq0$ by Lemma~\ref{mB:dirs}(d), which is a
contradiction. If all the vectors $w_a$ lie on $\R v$, then $g_a\in\{0,\pi\}$, so
$S_a$ is either a ray, which is impossible as before, or a closed half--plane
bounded by $\R v$, and then the zero sum forces every $w'_b$ onto $\R v$.
\end{proof}

\begin{lem}\label{red:pieces}
In the situation of Proposition~\ref{iso:compact} and Lemma~\ref{iso:origin}, for
a cluster $\mathcal K$ and $\lambda\in(0,\frac32]$ we put
\[
\Gamma^k_{\mathcal K}(\lambda)=\{O^i_k\,\,\vert\,\,i\in\mathcal K\}\ \cup
\bigcup_{e\text{ collapsed curve of }\mathcal K}e\ \cup
\bigcup_{(i,e)\text{ end of }\mathcal K}\gamma^k_{i,e}([0,\lambda])\,,
\]
and for a line $\ell_n=\R v_n$ of formula~\eqref{iso:decomp} we put
$\Gamma^k_n(\lambda)=\beta^{k,1}_n([-\lambda,\lambda])$, where $\beta^{k,1}_n$ is
given by Proposition~\ref{iso:compact}(g) with $R=1$. Then the following
properties hold.
\begin{enumerate}[label=(\alph*)]
\item The set $\Gamma^k_{\mathcal K}(\lambda)$ is path--connected, the collapsed
curves of $\mathcal K$ lie in $B_{r_k}$ with $r_k\to0$, and
$\gamma^k_{i,e}\to(t\mapsto t\tau^{\rm out}_{i,e})$ in $C^1([0,\frac32])$ for every
end. For $k$ large, $\Gamma^k_{\mathcal K}(\frac32)$ satisfies hypothesis~(a) of
Lemma~\ref{red:sep} with the $n+2$ directions of the ends of $\mathcal K$, and
$\Gamma^k_{\mathcal K}(1)$ satisfies hypothesis~(b) with the same directions. The
piece $\Gamma^k_n(\frac32)$ satisfies hypothesis~(a) with $p=2$,
$Z^k=\{\beta^{k,1}_n(0)\}$, $\alpha^k_{1,2}(t)=\beta^{k,1}_n(\pm t)$ and
$w_{1,2}=\pm v_n$, and $\Gamma^k_n(1)$ satisfies hypothesis~(b) with the directions
$\pm v_n$.
\item For $k$ large, any two pieces built from different clusters, from a cluster
and a line, or from two different indices $n\neq n'$ are disjoint.
\item All the lines $\ell_1,\dots,\ell_N$ coincide.
\end{enumerate}
\end{lem}

\begin{proof}
\emph{Proof of (a).} In Lemma~\ref{red:sep}, take $Z^k$ to be the union of
all collapsed curves and all $3$--points of $\mathcal K$; it is a singleton if the
cluster has one $3$--point. The path--connectedness is clear, and the convergence
statements are Proposition~\ref{iso:compact}(c),(d) with Lemma~\ref{iso:origin}.
Each $3$--point of $\mathcal K$ has all its three curves in
$\Gamma^k_{\mathcal K}(\frac32)$, as collapsed curves or ends, by
Lemma~\ref{mA:hex}(b); the ends lie on distinct curves, and the network is a tree.
Arcs of distinct curves meet only at common $3$--points, which lie in $B_{r_k}$, so
the arcs $\gamma^k_{i,e}([\frac18,\frac32])$ of the ends are pairwise disjoint, and
each initial arc crosses $\partial B_{5/4}$ once. So
$\Gamma^k_{\mathcal K}(\frac32)\cap\overline B_{5/4}$ is a tree whose vertices of
order one are its $n+2$ points on $\partial B_{5/4}$. The directions sum to zero
by Lemma~\ref{mA:hex}(c), and $\Gamma^k_{\mathcal K}(1)\subseteq B_{6/5}$ contains the
points $\gamma^k_{i,e}(1)\to\tau^{\rm out}_{i,e}$. The statements on $\Gamma^k_n$
follow from Proposition~\ref{iso:compact}(g), since $\beta^{k,1}_n$ is an embedded
arc in the interior of a curve and contains no $3$--point.

\emph{Proof of (b).} Arcs of distinct curves meet only at common $3$--points, and
distinct clusters have no common $3$--point. If one curve carries ends $(i,e)$ and
$(j,e)$ of two different clusters, then $L^k_{i,e}\to+\infty$, and
$\gamma^k_{i,e}([0,\frac32])$ and $\gamma^k_{j,e}([0,\frac32])$ correspond to
disjoint parameter ranges of one embedded arc. A cluster piece lies in $A_k$ for
$h_k\geqslant\frac32$, and the arcs $\beta^{k,1}_n$ are pairwise disjoint and
disjoint from $A_k$, by Proposition~\ref{iso:compact}(h).

\emph{Proof of (c).} We apply Lemma~\ref{red:sep} with
$\Gamma^k=\Gamma^k_n(\frac32)$ and $\Gamma'^k=\Gamma^k_{n'}(1)$: it gives
$v_{n'}\in\R v_n$, that is, $\ell_{n'}=\ell_n$.
\end{proof}

\section{Classification of tangent flows}\label{v14:class}

In this section and in Sections~\ref{v14:conesec} and~\ref{v14:lines} we
assume hypothesis~\ref{hyp:HU}, fix $x_0\in \Omega$ and use the notation of
Section~\ref{v14:prelim}. A point $\xi$ of the rescaled plane at time $\mathfrak t$
corresponds to the physical point $x_0+\sqrt2\,e^{-\mathfrak t}\xi$ at time $t(\mathfrak t)$. By
Proposition~\ref{mD:length}, $\mu_{\mathfrak t}(B_r(\xi))\leqslant C_Lr$ for all $\mathfrak t$,
$\xi$ and $r$. The constants may depend on $M$ and $C_L$.

Corollary~\ref{v14:cones} gives static tangent cones. The decomposition along a
good sequence a priori allows several clusters of $3$--points and several lines.
Embeddedness rules out mixtures and leaves two alternatives, a line counted
with multiplicity or a single cluster. We use the angular gaps between the
ends of a cluster to identify the cones with distinct directions. The
connectedness of $\mathscr T$ then puts all the limits in a single rotation
orbit.

\subsection{The alternatives along a good sequence}

We fix the setting used throughout this section. Let $\mathfrak t'_k$ be a good
sequence with $\mu_{\mathfrak t'_k}\to\mu$. We pass to the subsequence given by
Proposition~\ref{iso:compact} and we use the notation of that proposition,
namely $\SS^k$, $O^i_k$, $\gamma^k_{i,e}$, $L_{i,e}$,
$\tau^{\rm out}_{i,e}$, $J$, $N$, $\ell_n$, $\beta^{k,R}_n$, $h_k$ and $A_k$,
as well as the clusters and their ends, which are defined after
Lemma~\ref{iso:origin}. We recall that, by Lemma~\ref{mA:hex}, a cluster with
$n$ $3$--points is a directed subtree. Its $n+2$ ends lie on distinct curves,
whose other end--points are not in the cluster, and the directions of the ends
sum to zero, are not collinear, and all the gaps between consecutive distinct
directions are smaller than $\pi$.

\begin{proposizione}\label{mA:pieces}
In the situation described above, the following properties hold.
\begin{enumerate}[label=(\alph*)]
\item There is at most one cluster.
\item If $J\neq\varempty$, then $N=0$ in formula~\eqref{iso:decomp}.
\item All the lines $\ell_1,\dots,\ell_N$ coincide.
\end{enumerate}
\end{proposizione}

\begin{proof}
Let $\Gamma^k_{\mathcal K}(\lambda)$ and $\Gamma^k_n(\lambda)$ be the pieces of
Lemma~\ref{red:pieces}. In order to prove (a), suppose, by contradiction,
that $\mathcal K$ and $\mathcal K'$ are two distinct clusters. The sets
$\Gamma^k=\Gamma^k_{\mathcal K}(\frac32)$ and
$\Gamma'^k=\Gamma^k_{\mathcal K'}(1)$ are disjoint and they satisfy the
hypotheses of Lemma~\ref{red:sep}, by Lemma~\ref{red:pieces}(a),(b). That lemma
then gives a contradiction, because the directions of the ends of
$\mathcal K$ do not lie on one line (Lemma~\ref{mA:hex}(d)). The same argument
with $\Gamma'^k=\Gamma^k_1(1)$ gives a contradiction when there are a cluster
$\mathcal K$ and $N\geqslant1$ lines, which proves (b). Finally, (c) is
Lemma~\ref{red:pieces}(c).
\end{proof}

The classification of the limits along the good sequences is now immediate.

Under the multiplicity--one assumption the possible limits are described
in~\cite[Lemma~8.10 and Remark~8.34]{mannovplusch}; the next theorem does not use this
assumption.

\begin{Teorema}\label{mA:class}
We assume hypothesis~\ref{hyp:HU}. Let $\mathfrak t'_k$ be a good sequence with
$\mu_{\mathfrak t'_k}\to\mu$. After passing to a subsequence, exactly one of the
following two alternatives holds.
\begin{enumerate}[label=(\arabic*)]
\item We have $J=\varempty$ and $\mu=N\,\HH^1\llcorner\ell$ for a line $\ell$
through $0$ and an integer $N\geqslant0$; moreover $|O^i_k|\to+\infty$ for every
$3$--point.
\item The set $J$ is a single cluster of $n\in\{1,\dots,M\}$ $3$--points, every
curve joining two $3$--points of $J$ is collapsed, $N=0$, the $3$--points which are
not in $J$ escape to infinity, and
\[
\mu=\sum_{(i,e)\ \text{end of }J}\HH^1\llcorner\R_+\tau^{\rm out}_{i,e}\,,
\]
where the directions $\tau^{\rm out}_{i,e}$ are those of a hexagonal labeling
of $J$.
\end{enumerate}
\end{Teorema}

\begin{proof}
By Lemma~\ref{iso:origin}, the measure $\mu$ is the sum of the halflines of the
ends of the clusters and of the lines of formula~\eqref{iso:decomp}. If
$J=\varempty$, Proposition~\ref{mA:pieces}(c) gives alternative~(1), and the
$3$--points escape by the definition of $J$ in
Proposition~\ref{iso:compact}(a). If $J\neq\varempty$,
Proposition~\ref{mA:pieces}(a),(b) gives one cluster $\mathcal K=J$ and $N=0$,
and Lemma~\ref{mA:hex}(b) shows that every curve between two $3$--points of $J$ is
collapsed; this is alternative~(2).
\end{proof}

We call the cones which appear in alternative~(2) \emph{hexagonal cluster cones
with $n$ $3$--points}. They consist of $n+2$ halflines from the origin, counted
with multiplicity, whose directions lie in one six--direction system
$\{\zeta^je_0\}_{j\in\mathbb Z/6}$.

\subsection{Consecutive parallel ends}

In alternative~(2) of Theorem~\ref{mA:class}, consider the ends of the
cluster with the same direction. Two neighboring ones are joined inside
the cluster by a path with exactly three $3$--points. This bounds the number
of ends that can share a direction.

\begin{lem}\label{mA:consec}
In the situation described above, assume that $J$ is a single cluster
$\mathcal K$ with $n$ $3$--points and that $N=0$ in formula~\eqref{iso:decomp}.
Let $w$ be a direction carried by $N_w\geqslant2$ ends of $\mathcal K$. For
large $k$ the arcs $\gamma^k_{i,e}([\frac14,\frac32])$ of these ends are
disjoint graphs over $\R_+w$, and we order them by the value of
$\langle\cdot\,\vert\,\mathrm Rw\rangle$ at the point where $\langle\cdot\,\vert\,w\rangle=1$;
after passing to a subsequence, this order does not depend on $k$. We call two
of these ends \emph{consecutive} if no third one lies between them. Let
$(Q,e)$ and $(Q',e')$ be consecutive ends, with
$\langle\cdot\,\vert\,\mathrm Rw\rangle$ larger on $e'$. Then the following properties
hold.
\begin{enumerate}[label=(\alph*)]
\item The path of $\mathcal K$ from $Q'$ to $Q$ has exactly three $3$--points
$Q'$, $J_*$ and $Q$. Traveling inwards along $e'$, through the path and
outwards along $e$, the direction of travel turns counterclockwise by
$\pi/3$ at each of them.
\item At $J_*$ the outgoing directions are $\zeta w$ towards $Q'$,
$\zeta^5w$ towards $Q$, and $-w$.
\item Let $(Q^1,e^1),\dots,(Q^{N_w},e^{N_w})$ be the ends with direction $w$,
in the above order, and let $J^l_*$ be the middle $3$--point between $Q^l$ and
$Q^{l+1}$. Then the $2N_w-1$ $3$--points
$Q^1,\dots,Q^{N_w},J^1_*,\dots,J^{N_w-1}_*$ are pairwise distinct. Hence
$2N_w-1\leqslant n\leqslant M$.
\end{enumerate}
\end{lem}

\begin{proof}
\emph{Proof of (a).} We fix $k$ large. The arcs of the ends converge in
$C^1$ on every fixed compact parameter interval to $t\mapsto t\,\tau^{\rm out}_{i,e}$.
For an end with direction $w$, the coordinate $\langle\gamma^k_{i,e}(t)\,\vert\,w\rangle$
is below $1$ on $[0,\frac14]$, strictly increasing on $[\frac14,3]$, and
above $1$ at $t=\frac32$. Let $c_k$ and $c'_k$ be the first crossing points
of the line $\{\langle x\,\vert\,w\rangle=1\}$ on $e$ and on $e'$ respectively,
and let $\Sigma_k$ be the segment between them.

We claim that the open segment $\Sigma_k^\circ$ contains no point of $\SS^k$.
Indeed, by Proposition~\ref{iso:compact}(h) with $N=0$ and $R=2$, the set
$\SS^k\cap\overline B_2$ is contained in the union of the collapsed curves, which
lie in $B_{r_k}$ with $r_k\to0$, and of the arcs $\gamma^k_{i,e}([0,3])$ of the
ends. Since $c_k,c'_k\to w$, the arcs converging to other rays stay a positive
distance from $\Sigma_k$ for large $k$. Each arc with direction $w$ meets
$\{\langle\cdot\,\vert\,w\rangle=1\}\cap\overline B_2$ only at its crossing point, and
none of these crossing points lies between $c_k$ and $c'_k$, because the two
ends are consecutive.

We now consider the closed curve $Z_k$ formed by the arc of $e'$ from $c'_k$ to
$Q'$, the path of $\mathcal K$ from $Q'$ to $Q$, the arc of $e$ from $Q$ to
$c_k$, and the segment $\Sigma_k$. The network portion is an embedded path,
and $\Sigma_k$ meets it only at its two end--points. Hence $Z_k$ is a Jordan
curve. The first crossings and the fact that the collapsed path lies in
$B_{r_k}$ imply that the network portion, except at $c_k$ and $c'_k$, lies in
$\{\langle x\,\vert\,w\rangle<1\}$. All of $Z_k$ lies in $B_2$, so its interior
$D_k$ lies in $B_2\cap\{\langle x\,\vert\,w\rangle<1\}$. Let $J_l$ be a
$3$--point of the path. If the third curve at $J_l$ pointed into $D_k$, the
closure of the component of $\SS^k\sm\{J_l\}$ containing it would be a subtree
which is disjoint from the path and from $e$, $e'$ except at $J_l$, and which
contains an end--point. Since the end--points lie outside $B_2$, this subtree would leave
$D_k$ through $\Sigma_k^\circ$, which is impossible. Hence the interior angle
of $D_k$ at every $3$--point of the path is $2\pi/3$.

Orient $Z_k$ positively. Since $D_k$ lies on the $\langle x\,\vert\,w\rangle<1$
side of the cut, the positive traversal follows $\Sigma_k$ from $c_k$ to
$c'_k$ in direction $\mathrm Rw$. It runs inward along $e'$ and outward along
$e$. The corners at the $3$--points $J_l$ have signed turn $+\pi/3$. At $c_k$
the travel directions tend to $w$ and $\mathrm Rw$, and at $c'_k$ they tend
to $\mathrm Rw$ and $-w$, so both signed turns are $+\pi/2+o(1)$.
Along each smooth network piece the oriented unit tangents lie in a fixed
open semicircle and converge uniformly to a constant by the $C^1$ convergence
on the two arms and by Proposition~\ref{iso:compact}(d) on the collapsed edges.
On that semicircle we lift the tangent angle continuously. Its signed change
along the piece is the difference of the two end angles, hence is $o(1)$.
The straight cut contributes zero. If $m$ is the number of $3$--points of the
path, the theorem of turning tangents for $Z_k$ gives
\[
2\pi=m\,\frac\pi3+\pi+o(1)\,,
\]
hence $m=3$.

\emph{Proof of (b).} By (a) the limiting directions of travel are $-w$ along
$e'$, then $-\zeta w$ and $-\zeta^2w$ along the two curves of the path, and
finally $-\zeta^3w=w$ along $e$. Therefore, at $J_*$ the curve towards $Q'$ has outgoing
direction $\zeta w$, the curve towards $Q$ has outgoing direction
$-\zeta^2w=\zeta^5w$, and the third curve has direction
$-(\zeta w+\zeta^5w)=-w$.

\emph{Proof of (c).} The three labels at a $3$--point are distinct, so that the
$3$--points $Q^l$ are pairwise distinct. By (b) no curve--end at a middle $3$--point
has direction $w$, hence $J^l_*\neq Q^{l'}$ for all $l$ and $l'$. Again by (b),
applied to the pair $(Q^l,Q^{l+1})$, the curve at $J^l_*$ with outgoing direction
$\zeta^5w$ leads to $Q^l$. If we had $J^l_*=J^{l'}_*$ with $l<l'$, the same curve
would lead also to $Q^{l'}$, so that $Q^l=Q^{l'}$, which is a contradiction.
\end{proof}

\subsection{The gap formula}

The previous lemma concerns the ends with the same direction. More generally,
the angles between \emph{all} the consecutive ends of a cluster are determined
by its combinatorics, as we now show.

Let $\mathcal K$ be a single cluster with $n$ $3$--points, with $N=0$ in
formula~\eqref{iso:decomp}, and let $(x_1,e_1),\dots,(x_p,e_p)$ be its ends,
where $p=n+2$. We denote by $\gamma^k_b=\gamma^k_{x_b,e_b}$ their arcs and by
$w_b=\tau^{\rm out}_{x_b,e_b}$ their directions. For large $k$ each arc
$\gamma^k_b([\frac18,\frac32])$ crosses every circle $\partial B_r$ with
$r\in[\frac14,\frac54]$ exactly once and transversally, and we call $c^k_b$ its
crossing point with $\partial B_1$. We number the ends so that the points
$c^k_1,\dots,c^k_p$ are in counterclockwise order on $\partial B_1$; after
passing to a subsequence, this numbering does not depend on $k$. The indices
are taken modulo $p$. Let $\varphi_a^k>0$ be the counterclockwise gap from
$c_a^k$ to $c_{a+1}^k$. We denote by $\pi_a$ the path of $\mathcal K$
from $x_a$ to $x_{a+1}$ and by $m_a\geqslant1$ the number of its $3$--points,
end--points included.

\begin{lem}\label{mA:gap}
In this situation the following properties hold.
\begin{enumerate}[label=(\alph*)]
\item We have $\sum_{a=1}^pm_a=3n$, and $m_a=1$ if and only if $x_a=x_{a+1}$.
\item The counterclockwise angle from $w_a$ to $w_{a+1}$ equals the limiting gap
$\varphi_a=\lim_{k\to\infty}\varphi_a^k=(3-m_a)\pi/3$. In particular
$m_a\in\{1,2,3\}$, and $w_{a+1}=w_a$ if and only if $m_a=3$.
\end{enumerate}
\end{lem}

\begin{proof}
By Proposition~\ref{iso:compact}(h) with $N=0$, for large $k$ the set
$\SS^k\cap\overline B_2$ is contained in the union of the collapsed curves, which
lie in $B_{r_k}$ with $r_k\to0$, and of the arcs $\gamma^k_b([0,3])$. Hence
$\Gamma=\SS^k\cap\overline B_1$ is a tree whose end--points are
$c^k_1,\dots,c^k_p$, and the open arc $\Sigma_a$ of $\partial B_1$ from $c^k_a$
to $c^k_{a+1}$ contains no point of $\SS^k$. Lemma~\ref{sh:regions}(a), applied
to $B_1$ and $\Gamma$, shows that $B_1\sm\Gamma$ has exactly $p$ components
$D_1,\dots,D_p$, where the boundary of $D_a$ consists of the arc
$\overline\Sigma_a$ and of the path of $\Gamma$ from $c^k_a$ to $c^k_{a+1}$,
which is formed by the initial arcs of $e_a$ and $e_{a+1}$ and by $\pi_a$.

\emph{Proof of (a).} Let $Q$ be a $3$--point of $\mathcal K$. A small ball
centered at $Q$ is divided by the three curves at $Q$ into three sectors, and
each sector lies in one component $D_a$, whose boundary path then passes
through $Q$ along the two curves which bound the sector. Since the boundary path
of $D_a$ is a simple path, it passes through $Q$ at most once, along one pair
of curves; hence distinct sectors lie in distinct components, and $Q$ lies on
exactly three of the paths $\pi_a$. Summing over the $3$--points we get
$\sum_am_a=3n$. Finally, the path $\pi_a$ consists of one $3$--point exactly when
$x_a=x_{a+1}$.

\emph{Proof of (b).} The boundary $Z$ of $D_a$ is a piecewise $C^1$ Jordan
curve, and we compute its total turning. Let $J_l$ be a $3$--point of $\pi_a$.
If the third curve at $J_l$ pointed into $D_a$, the closure of the component of
$\SS^k\sm\{J_l\}$ containing it would be a subtree meeting $Z$ only at $J_l$,
hence contained in $\overline D_a\subseteq\overline B_1$; this is impossible,
because this subtree contains an end--point and the end--points lie outside $B_2$.
Therefore the interior angle of $D_a$ at each of the $m_a$ $3$--points of
$\pi_a$ is $2\pi/3$.

Orient $Z$ positively. The signed turn at each $3$--point is $+\pi/3$.
The arc $\overline\Sigma_a$ is traversed counterclockwise and contributes
$\varphi_a^k$. At $c_a^k$ the outward nearly radial tangent turns onto
$\overline\Sigma_a$, and at $c_{a+1}^k$ the circular tangent turns onto the
inward nearly radial arc. Both signed corner turns are $+\pi/2+o(1)$.
On each smooth arc of the tree path, the oriented tangents converge
uniformly to a constant by Proposition~\ref{iso:compact}(c),(d). Their
angles can therefore be lifted to a common small interval on that arc,
and the signed turn is the $o(1)$ difference of the endpoint angles.
The theorem of turning tangents gives
\[
2\pi=\varphi^k_a+m_a\,\frac\pi3+\pi+o(1)\,.
\]
Thus $\varphi_a^k$ converges to $\varphi_a=(3-m_a)\pi/3$. Since
$\varphi_a^k>0$ and $m_a\geqslant1$, we have $0\leqslant\varphi_a\leqslant2\pi/3$.
As $c_b^k\to w_b$, this limit is the counterclockwise angle from $w_a$ to
$w_{a+1}$, including the zero gap when the directions coincide.
\end{proof}

Figure~\ref{mofig:gaps} shows the change in angle when the boundary path passes through one additional $3$--point.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[mo base]
\begin{scope}[xshift=-3.65cm]
\node[mo panel] at (0,2.26) {Two $3$--points on the boundary path};
\def\rr{1.60}\def\aa{.35}
\pgfmathsetmacro{\ll}{-.5*\aa+sqrt(\rr*\rr-.75*\aa*\aa)}
\pgfmathsetmacro{\xx}{\aa+.5*\ll}\pgfmathsetmacro{\yy}{.8660254*\ll}
\pgfmathsetmacro{\angtop}{atan2(\yy,\xx)}
\coordinate (L) at (-\aa,0);\coordinate (R) at (\aa,0);
\fill[moLight] (L)--(R)--(\angtop:\rr) arc (\angtop:{180-\angtop}:\rr)--cycle;
\draw[mo thin] (0,0) circle (\rr);
\draw[mo emph] (\angtop:\rr) arc (\angtop:{180-\angtop}:\rr);
\draw[mo arm] ({180-\angtop}:\rr)--(L)--(R)--(\angtop:\rr);
\draw[mo arm] (L)--({180+\angtop}:\rr) (R)--(-\angtop:\rr);
\node[mo point] at (L) {};\node[mo point] at (R) {};
\node[mo note] at (0,.74) {$D_a$};
\node[mo note] at (0,-2.05) {$m_a=2\qquad\varphi_a^k\to\pi/3$};
\end{scope}
\begin{scope}[xshift=3.65cm]
\node[mo panel] at (0,2.26) {Three $3$--points on the boundary path};
\def\rr{1.60}\def\ax{.22}\def\ay{.38105}
\pgfmathsetmacro{\ar}{asin(\ay/\rr)}
\coordinate (O) at (0,0);\coordinate (U) at (\ax,\ay);\coordinate (D) at (\ax,-\ay);
\fill[moLight] (O)--(D)--(-\ar:\rr) arc (-\ar:\ar:\rr)--(U)--cycle;
\draw[mo thin] (O) circle (\rr);
\draw[mo emph] (-\ar:\rr) arc (-\ar:\ar:\rr);
\draw[mo arm] (180:\rr)--(O)--(D)--(-\ar:\rr) (O)--(U)--(\ar:\rr);
\pgfmathsetmacro{\sl}{-.22+sqrt(\rr*\rr-.1452)}
\draw[mo arm] (U)--++(120:\sl) (D)--++(240:\sl);
\foreach \q in {O,U,D}{\node[mo point] at (\q) {};}
\node[mo note] at (1.0,0) {$D_a$};
\node[mo note] at (0,-2.05) {$m_a=3\qquad\varphi_a^k\to0$};
\end{scope}
\end{tikzpicture}
\caption{The shaded face meets two consecutive ends of the cluster. Its boundary
turns through $\pi/3$ at each $3$--point on the tree path and through $\pi/2+o(1)$ at
each of its two crossing points with $\partial B_1$. As the cluster collapses, the
circular gap $\varphi_a^k$ tends to $\varphi_a=(3-m_a)\pi/3$. The picture on
the right has a positive circular gap at finite scale and a repeated ray in the limit.}
\label{mofig:gaps}
\end{figure}

For parallel ends the order in Lemma~\ref{mA:consec} agrees with the
cyclic order within their block on $\partial B_1$. Indeed the graphs
are disjoint in a common strip about the ray near radius one, and their
intersections remain ordered as one deforms the transverse segment into
the corresponding short circular arc, keeping transversality by $C^1$
convergence. Lemma~\ref{mA:gap}(b) therefore also gives the count $m_a=3$.
The direction of travel and the signs of the turns are as in
Lemma~\ref{mA:consec}(a).

\Needspace{6\baselineskip}
\begin{corollary}\label{mA:cherry}
In the situation of Lemma~\ref{mA:gap}, if $n\geqslant2$ then at least two of
the angles between consecutive ends are equal to $2\pi/3$. The directions
$w_1,\dots,w_p$ are pairwise distinct if and only if $n\leqslant2$, and in this
case the cone $\sum_b\HH^1\llcorner\R_+w_b$ is a standard triod, when $n=1$, or
the union of two lines at angle $\pi/3$, when $n=2$.
\end{corollary}

When the directions are pairwise distinct, the last assertion is also a
consequence of~\cite[Lemma~8.10]{mannovplusch}.

\begin{proof}
By Lemma~\ref{mA:gap}(b), the angle between two consecutive ends is equal to
$2\pi/3$ exactly when $m_a=1$, and it vanishes exactly when $m_a=3$.

Let $n\geqslant2$. The tree $\mathrm T[\mathcal K]$ has at least two vertices
of order one. Such a $3$--point $Q$ carries two ends, which are consecutive by
the proof of Lemma~\ref{mA:gap}(a), so that $x_a=x_{a+1}=Q$ and $m_a=1$ for the
corresponding index $a$. This proves the first assertion.

The nonnegative cyclic gaps sum to $2\pi$. Since $m_a\leqslant n$,
for $n\leqslant2$ every gap is positive, so all directions are distinct.
Conversely, suppose that the directions are pairwise
distinct. Then no angle vanishes, hence $m_a\leqslant2$ for every $a$.
Moreover, if $n\geqslant2$, at least two of the numbers $m_a$ are equal to one,
by the first part of the proof, and Lemma~\ref{mA:gap}(a) gives
\[
3n=\sum_{a=1}^pm_a\leqslant2(n+2)-2\,,
\]
that is, $n\leqslant2$. Finally, for $n=1$ the cone is a triod, while for
$n=2$ both $3$--points are vertices of order one of $\mathrm T[\mathcal K]$, so
that $(m_a)=(1,2,1,2)$ and the angles are $2\pi/3$, $\pi/3$,
$2\pi/3$, $\pi/3$.
\end{proof}

\begin{esempio}\label{mA:list}
We write $n_j$ for the number of ends with direction $\zeta^je_0$, and we
record a cone by the cyclic multiplicity vector $(n_0,\dots,n_5)$. Attaching a $3$--point to an end
of direction $\zeta^je_0$ replaces it by two ends of directions
$\zeta^{j\pm1}e_0$, and every hexagonal labeling arises from a single $3$--point
in this way. Not every vector obtained in this way, however, is the cone of a
cluster. Indeed, by Lemma~\ref{mA:gap} the cyclic order of the ends must be the
angular order of their directions, with consecutive angles
$(3-m_a)\pi/3$, where the numbers $m_a$ are the numbers of triangles at the
vertices of a triangulation of a polygon with $p=n+2$ sides: the plane tree
$\mathrm T[\mathcal K]$ with its ends is dual to such a triangulation, and
$m_a\leqslant3$.

Removing an ear from a triangulated polygon deletes an entry $1$ in
its incidence tuple and subtracts $1$ from the two neighboring entries.
Conversely, attaching an ear replaces consecutive entries $(a,b)$ by
$(a+1,1,b+1)$. The resulting tuple satisfies $m_a\leqslant3$ exactly when
$a,b\leqslant2$. Starting with $(1,1,1)$, the incidence tuples up to cyclic
permutation and reversal, through $n=5$, are
\[
\begin{array}{c|l}
n&\text{incidence tuples}\\\hline
1&(1,1,1)\\
2&(1,2,1,2)\\
3&(1,2,2,1,3)\\
4&(1,2,3,1,2,3),\ (1,3,1,3,1,3)\\
5&(1,2,3,2,1,3,3)\,.
\end{array}
\]
Every triangulation has an ear, so the removal rule proves exhaustiveness
inductively. The angular gaps $3-m_a$ then give the following cyclic
multiplicity vectors, up to rotation and reflection
(see Figure~\ref{fig:cones}):
\[
\begin{array}{ll}
(1,0,1,0,1,0)&\text{for $n=1$, a triod}\,,\\
(0,1,1,0,1,1)&\text{for $n=2$, a standard cross}\,,\\
(0,1,1,1,0,2)&\text{for $n=3$, the cone $\mathcal C_3$ with one doubled ray}\,,\\
(0,2,0,2,0,2)\ \text{ or }\ (0,1,2,0,1,2)&\text{for $n=4$}\,,\\
(0,1,2,1,0,3)&\text{for $n=5$}\,.
\end{array}
\]
In particular the six halflines of three lines at mutual angles $\pi/3$,
that is, the vector $(1,1,1,1,1,1)$, are not the cone of a cluster, since by
Corollary~\ref{mA:cherry} two of its angles would be equal to $2\pi/3$.

The same ear recursion gives all incidence tuples for $n\geqslant4$. Write
$3^{[r]}$ for a block of $r$ entries equal to $3$. Up to cyclic permutation
and reversal, the tuples for $n=2q$ and $n=2q+1$, respectively, with
$q\geqslant2$, are
\[
E_q=(1,2,3^{[q-1]},1,2,3^{[q-1]})\,,\qquad
O_q=(1,2,3^{[q-1]},2,1,3^{[q]})\,.
\]
At $n=4$ the table gives $E_2$ and one additional tuple $(1,3,1,3,1,3)$,
which admits no attachment because every consecutive pair contains a $3$.
In $E_q$ the two eligible pairs $(1,2)$ are exchanged by
a half--turn, and attaching at either gives $O_q$ up to cyclic permutation.
In $O_q$ the eligible pairs $(1,2)$ and $(2,1)$ are exchanged by reversal
of cyclic order. Either attachment gives $E_{q+1}$ up to cyclic permutation
and reversal. Since ear removal preserves the bound, this proves the list
by induction. Each of $E_q$ and $O_q$ has two ears, so its dual tree is a path.

Recording a ray and then advancing by $3-m_a$ steps in $\mathbb Z/6$ after
each entry $m_a$ gives the respective vectors
\[
(0,1,q,0,1,q)\quad\text{if $n=2q$}\,,\qquad
(0,1,q,1,0,q+1)\quad\text{if $n=2q+1$}\,.
\]
For instance, on the octagon with diagonals $(0,2)$, $(2,7)$, $(3,7)$,
$(3,6)$ and $(4,6)$, the tuple is a cyclic permutation of the reverse of
$E_3$ and gives $(0,1,3,0,1,3)$. Under~(H$_\Omega$), Theorem~\ref{mA:main}
excludes all these repeated--ray cluster candidates as interior tangent--flow slices.

The bound $N_w\leqslant\frac{n+1}2$ of Lemma~\ref{mA:consec}(c) is attained
among the combinatorial candidates by $(0,1,q,1,0,q+1)$ for every odd
$n\geqslant3$, with $q=(n-1)/2$. Finally,
by Corollary~\ref{mA:cherry}, the hexagonal cluster cones with pairwise distinct
directions are exactly the triod, for $n=1$, and the standard cross, for $n=2$.
\end{esempio}

\ConesFigure

\subsection{The limit set up to rotations}

We denote by $\mathscr K_M$ the set of length measures of the cones
$\sum\HH^1\llcorner\R_+\tau_a$, where the $\tau_a$ are the exterior vectors of a
directed subtree with $n\leqslant M$ $3$--points (Definition~\ref{v14:directed}). By
Lemma~\ref{mA:hex}(b) the set $\mathscr K_M$ contains the hexagonal cluster cones
with $n\leqslant M$ $3$--points, and it is invariant under rotations. Each
candidate has $n+2$ halflines counted with multiplicity, so its mass in a ball
of radius $r$ is at most $2(n+2)r$. By Proposition~\ref{mD:length} we have
$C_L\geqslant\sqrt{\pi}\,e^{1/4}(M+2)>2(M+2)$, hence $\mathscr K_M\subseteq\mathcal M$.
For a cone $\mathcal C$ we consider the group of its symmetries
\[
G_{\mathcal C}=\big\{\alpha\in\R/2\pi\mathbb Z\,\,\big\vert\,\,
\mu_{\mathrm R_\alpha\mathcal C}=\mu_{\mathcal C}\big\}\,.
\]

\begin{lem}\label{mA:finite}
The set $\mathscr K_M$ is the union of finitely many orbits
$\mathscr F(\mathcal C)$. For every cone $\mathcal C$ with
$\mu_{\mathcal C}\in\mathscr K_M$ the group $G_{\mathcal C}$ is finite, and no
element of $\mathscr K_M$ is a multiple of the length measure of a line.
\end{lem}

\begin{proof}
A hexagonal labeling is determined, up to the choice of $e_0$, by a tree with
at most $M$ vertices and by labels in $\mathbb Z/6$, and the cone depends only
on the multiset of the labels of the ends and on $e_0$; this gives the first
assertion. A rotation which preserves a cone with finitely many halflines
permutes them, hence the group $G_{\mathcal C}$ is finite. The last assertion
is Lemma~\ref{mB:dirs}(d).
\end{proof}

Since there are only finitely many types of cones up to rotation, the
connectedness of $\mathscr T$ confines all its elements to a single type.

\begin{corollary}\label{mA:T}
We assume hypothesis~\ref{hyp:HU}. Then either $\mathscr T\subseteq\mathscr F_N$ for one
integer $N\geqslant0$, or $\mathscr T\subseteq\mathscr F(\mathcal C)$ for one
cone $\mathcal C$ with $\mu_{\mathcal C}\in\mathscr K_M$. In the second case
every element of $\mathscr T$ is the limit along a good sequence for which
alternative~(2) of Theorem~\ref{mA:class} holds, with $n+2$ equal to the number
of halflines of $\mathcal C$ counted with multiplicity.
\end{corollary}

\begin{proof}
By Lemma~\ref{rs:continuum}, the set $\mathscr T$ is compact and connected, and
by Lemma~\ref{iso:good} every $\mu\in\mathscr T$ is the limit along a good
sequence. Hence, by Theorem~\ref{mA:class}, every $\mu\in\mathscr T$ lies in
some $\mathscr F_N$ or in $\mathscr K_M$, and in the first case
$2N=\mu(B_1)\leqslant C_L$. It follows that $\mathscr T$ is contained in the
union of the sets $\mathscr F_N$ with $0\leqslant N\leqslant C_L/2$ and of the
finitely many orbits of Lemma~\ref{mA:finite}.

Each of these finitely many sets is compact for the metric $d$, being a
continuous image of the circle, and any two of them are disjoint. Indeed, two
orbits are equal or disjoint, the sets $\mathscr F_N$ are distinguished by the
value $\nu(B_1)=2N$ of their elements $\nu$, and no element of $\mathscr K_M$
lies in some $\mathscr F_N$, by Lemma~\ref{mA:finite}. Since finitely many
pairwise disjoint compact sets have positive mutual distances, the connected
set $\mathscr T$ is contained in one of them.

In the second case, let $\mu\in\mathscr T$. A good sequence with limit $\mu$
cannot satisfy alternative~(1), because $\mu$ is not a multiple of a line;
hence it satisfies alternative~(2), and $n+2=\mu(B_1)$.
\end{proof}

In particular, if $\mu_{\mathrm R_\alpha\mathcal C}\in\mathscr T$ for some
$\alpha$ and some cone $\mathcal C$ with $\mu_{\mathcal C}\in\mathscr K_M$, then
$\mathscr T\subseteq\mathscr F(\mathcal C)$, and Lemma~\ref{rs:equiv} gives the
following property.
\begin{enumerate}[label=(R$_{\mathcal C}$)]
\item\label{mA:R} We have $d(\mu_{\mathfrak t},\mathscr F(\mathcal C))\to0$ as $\mathfrak t\to+\infty$.
\end{enumerate}
Likewise, if $\mathscr T\subseteq\mathscr F_N$, then
$d(\mu_{\mathfrak t},\mathscr F_N)\to0$ as $\mathfrak t\to+\infty$.

\section{Common local estimates and exclusion of repeated rays}\label{v14:conesec}

Our two exclusions start with the local displacement estimate of
Theorem~\ref{v3:thm:cost}. Moving a $3$--point a distance $d$ in time at
most $Ad^2$ costs at least $cd$ in curvature energy in a ball of radius
$Rd$ about its departure or arrival point if that ball contains no
end--point. This gives clearance from $3$--points along straight portions of a
static limit. Between two good slices the zero--number principle then gives
ordered graphs. On a repeated ray we compare the rescaled area of a corridor
joining two consecutive sheets (Theorem~\ref{mA:main}). On a multiple line
we compare the separation of two sheets across the origin
(Theorem~\ref{mB:noL}).

\subsection{Static one--time limits}\label{v14:static}

Here the center is arbitrary and the curvatures tend to zero in local $L^2$.
The limiting pieces are straight, and several distinct vertices may remain.
At each vertex the outgoing directions balance. When a vertex is present,
multiple portions can occur only on rays issuing from vertices. Without
vertices, parallel lines may coincide.

In this subsection $\Gamma_j\subseteq\R^2$ are smooth embedded regular networks
whose graphs are trees with at most $M$ $3$--points, all the other vertices
being end--points, such that
\begin{equation}\label{v14:statichyp}
\begin{gathered}
\HH^1(\Gamma_j\cap B_r(x))\leqslant C_Lr\ \ (x\in\R^2,\ r>0)\,,\qquad
\text{no end--point in }B_{\rho_j}\,,\ \rho_j\to+\infty\,,\\
\int_{\Gamma_j\cap B_R}k^2\,\dd s\to0\ \ (R>0)\,,
\end{gathered}
\end{equation}
and we put $\mu_j=\HH^1\llcorner\Gamma_j$. There are finitely many combinatorial types of trees with at
most $M$ $3$--points, so after passing to a subsequence the labeled graph of
$\Gamma_j$ is fixed: it has $3$--points $O^1,\dots,O^n$, with $n\leqslant M$, whose
positions in $\Gamma_j$ we denote by $O^1_j,\dots,O^n_j$, and curves $e$. A
\emph{curve--end} is a pair $(i,e)$ such that the $3$--point $O^i$ is an end--point of
the curve $e$; there are $3n$ curve--ends. For a curve--end $(i,e)$ we denote by
$\gamma^j_{i,e}:[0,L^j_{i,e}]\to\R^2$ the arclength parametrization of $e$ in
$\Gamma_j$ starting at $O^i_j$.

\begin{lem}[Compactness at small spatial curvature energy]\label{mB:static}
After passing to a subsequence, $\mu_j\to\mu$ and the following
properties hold. Here the spatial density is
$\Theta_\mu(x)=\lim_{r\downarrow0}\mu(B_r(x))/(2r)$; the decomposition below
ensures that this limit exists at every point of the support.
\begin{enumerate}[label=(\alph*)]
\item (\emph{Decomposition.})
\begin{enumerate}[label=(\roman*)]
\item For each $i$, either $O^i_j\to Q_i\in\R^2$ or $|O^i_j|\to+\infty$. We
denote by $\mathcal J$ the set of indices $i$ of the first kind, and by
$V=\{Q_i\,\,\vert\,\,i\in\mathcal J\}$ the set of \emph{vertex points}.
\item For $i\in\mathcal J$ and every curve--end $(i,e)$ we have
$L^j_{i,e}\to L_{i,e}\in[0,+\infty]$, and $L_{i,e}=+\infty$ unless the other
end--point of $e$ is a $3$--point $O^{i'}$ with $i'\in\mathcal J$.
\item There is a unit vector $\tau_{i,e}$ with the following properties. If
$L_{i,e}>0$, then $\gamma^j_{i,e}\to(t\mapsto Q_i+t\tau_{i,e})$ in
$C^1([0,\lambda])$ for every finite $\lambda<L_{i,e}$; if moreover
$L_{i,e}<+\infty$, the convergence holds in $C^1([0,L_{i,e}])$ after an affine
reparametrization, and $Q_{i'}=Q_i+L_{i,e}\tau_{i,e}$. If $L_{i,e}=0$, the unit
tangent of $e$, oriented away from $O^i$, converges uniformly to $\tau_{i,e}$,
and $Q_{i'}=Q_i$. If $L_{i,e}<+\infty$, then $\tau_{i',e}=-\tau_{i,e}$.
\item (\emph{Herring condition.}) We have $\sum_e\tau_{i,e}=0$ for every
$i\in\mathcal J$.
\item There are lines $\ell_1,\dots,\ell_{N_\ell}$, with $N_\ell\leqslant C_L$,
possibly repeated and not necessarily through the origin, such that
\begin{equation}\label{ej:decomp}
\mu=\sum_{L_{i,e}=+\infty}\HH^1\llcorner(Q_i+\R_+\tau_{i,e})
+\sum_{0<L_{i,e}<+\infty}\HH^1\llcorner[Q_i,Q_{i'}]
+\sum_{n=1}^{N_\ell}\HH^1\llcorner\ell_n\,,
\end{equation}
where the middle sum counts each curve once. The summands are the \emph{pieces}
of $\mu$, namely \emph{rays}, \emph{segments} and \emph{lines}.
\item There are $h_j\to+\infty$ with the following property. Let $A_j$ be the
union of the arcs $\gamma^j_{i,e}([0,h_j])$ over the curve--ends with
$i\in\mathcal J$ and $L_{i,e}=+\infty$, and of the curves of finite limiting length joining
$3$--points with labels in $\mathcal J$. For every $R=2^k$, with $k\geqslant0$, and $j$
large, for each $n$ with $\ell_n\cap B_{2R}\neq\varempty$ there is an arc
$\beta^j_n\subseteq\Gamma_j\sm A_j$, interior to one curve and containing no
$3$--point, which converges in $C^1$, after parametrization by arclength, to the
chord $\ell_n\cap\overline B_{4R}$, and these arcs are pairwise disjoint. If
$N_\ell=0$, then $\Gamma_j\cap\overline B_R\subseteq A_j$ for every $R$ and $j$
large.
\end{enumerate}
\item (\emph{Collinearity off $V$.}) Every point $x\in\operatorname{spt}\mu\sm V$
has a neighborhood in which $\mu$ is a positive integer multiple of the length
measure of a line through $x$.
\item (\emph{Vertex points.}) Two labels $i,i'\in\mathcal J$ belong to the same
\emph{cluster} if the path from $O^i$ to $O^{i'}$ consists entirely of curves
with $L=0$. We also use the cluster to denote its labeled subtree.
The $3$--points converging to a point $q\in V$ form exactly one cluster
$K_q$, and no piece passes through $q$, that is, every piece containing $q$ has
an end--point at $q$. Near $q$ the measure $\mu$ is the \emph{cluster cone}
$\sum_a\HH^1\llcorner(q+\R_+w_a)$, where $w_a$ runs over the directions
$\tau_{i,e}$ of the exterior curve--ends of $K_q$, counted with multiplicity. Its
density is $\frac{n_q+2}2$ if $K_q$ has $n_q$ $3$--points.
\item (\emph{No lines.}) If $\mathcal J\neq\varempty$, there are no lines in
formula~\eqref{ej:decomp}. If $\mathcal J=\varempty$, then $\mu$ is a finite sum
of pairwise parallel lines.
\item (\emph{Multi--rays.}) Let $\mathcal J\neq\varempty$. Every segment has
multiplicity one, that is, $\Theta_\mu=1$ at its interior points. If $z\in V$ and
$w$ is a direction of multiplicity $m\geqslant2$ among the exterior directions of
$K_z$, then the $m$ exterior curve--ends of $K_z$ with direction $w$ have
$L=+\infty$, the ray $z+(0,+\infty)w$ contains no point of $V$ and meets no other
piece, and $\mu=m\HH^1\llcorner(z+\R w)$ locally near each point of
that open ray. We call it a
\emph{multi--ray} of multiplicity $m$. Conversely, every point
$x\in\operatorname{spt}\mu\sm V$ with $\Theta_\mu(x)\geqslant2$ lies on a
multi--ray. Distinct multi--rays are disjoint.
\item (\emph{Stationarity.}) We have $\int\operatorname{div}_\mu X\,\dd\mu=0$ for
every $X\in C^1_c(\R^2,\R^2)$, where $\operatorname{div}_\mu$ is the tangential
divergence along the pieces.
\end{enumerate}
\end{lem}

A cluster with $n_K$ $3$--points is a subtree $K$ with $n_K-1$ collapsed curves. Its
\emph{exterior curve--ends} are the $n_K+2$ curve--ends at its $3$--points which are
not collapsed curves of $K$. With the vectors $\tau_{i,e}$ of (a)(iii) and
(a)(iv), the subtree $K$ is a directed subtree in the sense of
Definition~\ref{v14:directed}, so that Lemma~\ref{mB:dirs} applies: all its
vectors lie in one six--direction system, and its exterior directions sum to
zero, take at least three distinct values and have angular gaps smaller than
$\pi$.

\begin{proof}
\emph{Proof of (a)(i)--(iv).} The masses $\mu_j(B_R)\leqslant C_LR$ are bounded,
so a subsequence converges weakly. Property~(i) follows from the compactness of
$\R^2\cup\{\infty\}$. For (ii), if the other end--point of $e$ is an end--point of the network, then
$L^j_{i,e}\geqslant\rho_j-|O^i_j|\to+\infty$, and if it is an escaping $3$--point
$O^{i'}$, then $L^j_{i,e}\geqslant|O^{i'}_j|-|O^i_j|\to+\infty$. We pass to a
subsequence along which all the lengths $L^j_{i,e}$ converge in $[0,+\infty]$.

For (iii), let $0<\lambda<L_{i,e}$. For $j$ large we have
$\gamma^j_{i,e}([0,\lambda])\subseteq B_R$ with $R=\sup_j|O^i_j|+\lambda+1$.
These maps have unit speed and
$\int_0^\lambda|\partial_t^2\gamma^j_{i,e}|^2\,\dd t\leqslant\int_{\Gamma_j\cap B_R}k^2\,\dd s\to0$,
so they are bounded in $W^{2,2}(0,\lambda)$. A subsequence converges weakly in
$W^{2,2}$ and strongly in $C^1$ to a curve $\sigma$ with unit speed and
$\int_0^\lambda|\sigma''|^2\leqslant\liminf_j\int_0^\lambda|\partial_t^2\gamma^j_{i,e}|^2=0$.
Hence $\sigma(t)=Q_i+t\tau_{i,e}$, and a diagonal argument with
$\lambda\uparrow L_{i,e}$ gives the convergence on every interval $[0,\lambda]$.
If $0<L_{i,e}<+\infty$, the same argument for the maps
$t\mapsto\gamma^j_{i,e}(L^j_{i,e}t)$ on $[0,1]$, whose speeds tend to $L_{i,e}$
and whose second derivatives tend to zero in $L^2$, gives the $C^1$ convergence on
the closed interval; the end--point $O^{i'}_j$ converges to $Q_i+L_{i,e}\tau_{i,e}$,
so that $i'\in\mathcal J$. If $L_{i,e}=0$, the curve lies in $B_R$ with
$R=\sup_j|O^i_j|+1$, and by the Cauchy--Schwarz inequality the oscillation of
its unit tangent is at most $(L^j_{i,e}\int_{\Gamma_j\cap B_R}k^2)^{1/2}\to0$; we
pass to a subsequence along which the tangent at $O^i_j$ converges. The last
assertion follows by reversing the parametrization.

Property~(iv) follows from the Herring condition at $O^i_j$ and from the
convergence of the unit tangents at $O^i_j$ given by (iii).

\emph{Proof of (a)(v) and (a)(vi).} By (iii) and a diagonal argument we choose
$h_j\to+\infty$ with $h_j\leqslant\frac13L^j_{i,e}$ and
\[
\sup_{[0,h_j]}\big(|\gamma^j_{i,e}(t)-Q_i-t\tau_{i,e}|+|\partial_t\gamma^j_{i,e}(t)-\tau_{i,e}|\big)\to0
\]
for all the curve--ends with $i\in\mathcal J$ and $L_{i,e}=+\infty$. Let $A_j$ be
the union of the arcs $\gamma^j_{i,e}([0,h_j])$ over these curve--ends and of the
curves of finite limiting length joining $3$--points with labels in $\mathcal J$. Since
$|\gamma^j_{i,e}(t)|\geqslant t-|Q_i|-1$ on $[0,h_j]$ for $j$ large, the length
measures of $A_j$ converge to the first two sums in formula~\eqref{ej:decomp};
the collapsed curves have lengths tending to zero. Hence the length measures of
$\mathcal R_j=\overline{\Gamma_j\sm A_j}$ converge to the measure
$\nu=\mu-(\text{first two sums})$.

The set $\mathcal R_j$ is a finite union of arcs, each contained in one curve,
whose end--points are points $\gamma^j_{i,e}(h_j)$, escaping $3$--points or end--points of the network;
for every $R$ these end--points lie outside $B_{8R}$ for $j$ large. No $3$--point with label in
$\mathcal J$ lies on $\mathcal R_j$, since the three curve--ends at such a $3$--point
begin with arcs of $A_j$. We fix $R\geqslant1$ and $j$ large, and we consider a
component $\beta$ of $\mathcal R_j\cap\overline B_{4R}$ meeting $\overline B_{2R}$.
It is an arc with both end--points on $\partial B_{4R}$, so its length lies in
$[4R,4C_LR]$, and there are at most $C_L$ such components. By the
Cauchy--Schwarz inequality, the oscillation of its unit tangent is at most
$(4C_LR\int_{\Gamma_j\cap\overline B_{4R}}k^2)^{1/2}\to0$. Parametrized by
arclength from one end--point, after passing to a subsequence along which the
number $N(R)$ of these components is constant, each component converges in $C^1$
to a straight segment with unit speed from $\partial B_{4R}$ to
$\partial B_{4R}$ meeting $\overline B_{2R}$, that is, to a chord
$\ell\cap\overline B_{4R}$ of a line $\ell$. The established $C^1$ convergence
of the unit--speed parametrizations, together with convergence of their
parameter intervals, gives convergence of the length measures. The
components which do not meet $\overline B_{2R}$ do not meet $B_{2R}$. Hence
$\nu\llcorner B_{2R}=\sum_\beta\HH^1\llcorner(\ell_\beta\cap B_{2R})$, the sum
running over the $N(R)$ components.

We do this for $R=2^k$, $k\geqslant0$, with a diagonal subsequence. A measure of
the form $\sum\HH^1\llcorner(\ell\cap B_{2R})$, with finitely many lines $\ell$
meeting $B_{2R}$, determines this multiset of lines: its support in $B_{2R}$ is
the union of the chords, and the multiplicity of a line is the density at almost
every point of its chord. So the multisets $\mathscr L_k$ of the lines meeting
$B_{2^{k+1}}$ obtained at the scales $R=2^k$ are compatible, in the sense that
$\mathscr L_k$ is the submultiset of $\mathscr L_{k+1}$ of the lines meeting
$B_{2^{k+1}}$. Their cardinalities are at most $C_L$, so they stabilize, and
$\nu=\sum_{n=1}^{N_\ell}\HH^1\llcorner\ell_n$ with $N_\ell\leqslant C_L$. This is
formula~\eqref{ej:decomp}. For (vi), given $R=2^k$ and a line $\ell_n$ meeting
$B_{2R}$, let $\beta^j_n$ be a component at the scale $R$ converging to the chord
$\ell_n\cap\overline B_{4R}$, choosing different components for repeated lines.
Distinct components are disjoint. They lie in $\mathcal R_j$, which meets $A_j$
only at end--points far away, and they contain no $3$--point with label in $\mathcal J$ nor an
escaping $3$--point, which is far away.

Finally, let $N_\ell=0$, so that the length measures of $\mathcal R_j$ converge
weakly to $\nu=0$, and let $R>0$. For $j$ large the end--points of the arcs of
$\mathcal R_j$ lie outside $B_{8R}$, so that an arc of $\mathcal R_j$ meeting
$\overline B_R$ joins $\overline B_R$ to $\partial B_{2R}$, and its length in
$\overline B_{2R}$ is at least $R$. On the other hand, by the upper
semicontinuity of the mass of compact sets,
$\HH^1(\mathcal R_j\cap\overline B_{2R})\to\nu(\overline B_{2R})=0$. Hence, for $j$ large, no arc of $\mathcal R_j$
meets $\overline B_R$, and $\Gamma_j\cap\overline B_R\subseteq A_j$.

\emph{Proof of (b).} Let $x\in\operatorname{spt}\mu\sm V$, and let $\delta>0$ be
such that $\overline B_{2\delta}(x)$ contains no point of $V$ and meets only the
pieces containing $x$; this is possible since the pieces are finitely many closed
sets. The pieces end only at points of $V$, so every piece meeting
$B_{2\delta}(x)$ passes through $x$. In $B_{2\delta}(x)$ the pieces are carried,
for $j$ large, by arcs of $\Gamma_j$: a ray $Q_i+\R_+\tau_{i,e}$ by
$\gamma^j_{i,e}$ on the parameters near $|x-Q_i|$, a segment by its curve, and a
line $\ell_n$ by $\beta^j_n$, with $R=2^k>|x|+1$. These arcs are pairwise
disjoint near $x$. Indeed, arcs of distinct curves meet only at common $3$--points,
and no $3$--point comes near $x$, because the bounded $3$--points converge to $V$
and the others escape. Two such arcs of one curve, which happens for a curve
of infinite limiting length joining $3$--points with labels in $\mathcal J$, carrying a ray from each
end, have disjoint parameter ranges, since $L^j\to+\infty$. Finally, the arcs
$\beta^j_n$ are disjoint from $A_j$ and from each other.

We suppose that two pieces through $x$ have different directions
$v\neq\pm v'$. For $j$ large the first arc is a graph
$\{x+rv+f_j(r)\,\mathrm Rv\,\,\vert\,\,|r|\leqslant\delta\}$ with $\sup|f_j|\to0$, and the
second arc contains a connected subarc $\Gamma'_j$ which converges to
$x+[-\delta',\delta']v'$, with $\delta'=\delta/2$, and along which
$|\langle\cdot-x\,\vert\,v\rangle|<\delta$. The continuous function
$\langle p-x\,\vert\,\mathrm Rv\rangle-f_j(\langle p-x\,\vert\,v\rangle)$ on $\Gamma'_j$ takes values
close to $\pm\delta'\langle v'\,\vert\,\mathrm Rv\rangle\neq0$ at the two end--points, so it
vanishes somewhere, and the two arcs intersect, which is a contradiction. So all
the pieces through $x$ are collinear, and near $x$ the measure $\mu$ is their
number times the length measure of their common line.

\emph{Proof of (c).} We fix $q\in V$ and $\delta>0$ smaller than one third of the
distance from $q$ to $V\sm\{q\}$ and to the pieces not containing $q$. A curve
joining two $3$--points converging to $q$ has $L\in\{0,+\infty\}$, since
$0<L<+\infty$ would give $L=|Q_{i'}-Q_i|=0$ by (a)(iii). A curve--end at a $3$--point
converging to $q$ with $0<L<+\infty$ ends at a point of $V\sm\{q\}$, so that
$L\geqslant3\delta$. Hence every curve--end at such a $3$--point is a collapsed curve
or converges in $C^1([0,\frac32\delta])$ to $t\mapsto q+t\tau_{i,e}$. We rescale
by the factor $\delta^{-1}$ about $q$, and we keep the notation.

Let $K$ be a cluster at $q$, with $n_K$ $3$--points and exterior directions
$w_1,\dots,w_p$, where $p=n_K+2\geqslant3$. Let $\Gamma^j$ consist of
the $3$--points of $K$ (including the single $3$--point if $n_K=1$),
the collapsed curves of $K$ and the initial arcs $\alpha^j_a$ of length
$\frac32$ of its exterior curve--ends. For $j$ large we have
$\frac{\dd}{\dd t}|\alpha^j_a(t)|^2>0$ for $t\in[\frac18,\frac32]$ and
$|\alpha^j_a(t)|<\frac14$ for $t\leqslant\frac18$, so that each $\alpha^j_a$ meets
$\partial B_{5/4}$ exactly once, transversally. The exterior curve--ends of $K$
lie on distinct curves, since a curve joining two $3$--points of $K$ with $L=+\infty$
would close a cycle with collapsed curves, so the arcs $\alpha^j_a([\frac18,\frac32])$
are pairwise disjoint. Every $3$--point of $K$ has its three curves in $\Gamma^j$, so
$\Gamma^j\cap\overline B_{5/4}$ is a tree whose vertices of order one are exactly
its $p$ points on $\partial B_{5/4}$. By Lemma~\ref{mB:dirs}, the vectors $w_a$
sum to zero and take at least three distinct values.

We suppose first that there is a second cluster $K'$ at $q$, and we let
$\Gamma'^j$ be the union of its collapsed curves and of the initial arcs of length
$1$ of its exterior curve--ends. This set is path--connected, it lies in
$B_{6/5}$ for $j$ large, and it contains the points $\gamma^j_{i,e}(1)\to\tau_{i,e}$,
whose $n_{K'}+2\geqslant3$ limit vectors sum to zero. It is disjoint from
$\Gamma^j$: the clusters have no common $3$--point, and a curve carrying a
curve--end of each of them has $L=+\infty$, so that the two initial parameter
ranges are disjoint. We suppose instead that a piece passes through $q$ without
having an end--point there. It is carried by an arc without $3$--points as in (b), which
is disjoint from $\Gamma^j$: the arc $\beta^j_n$ is disjoint from
$A_j\supseteq\Gamma^j$; an arc of a ray from $Q_{i'}\neq q$ or of a segment
through $q$ belongs to a curve which is not a curve of $K$ with $L<+\infty$, and
if it is an exterior curve of $K$ with $L=+\infty$ the parameter ranges are
disjoint. In this case we let $\Gamma'^j$ be its subarc of the parameters within
$1$ of the point nearest to $q$, which contains points converging to $\pm v$,
where $v$ is the direction of the piece. In both cases Lemma~\ref{red:sep} is
contradicted. Hence $K_q$ is the only cluster at $q$, and no piece passes through
$q$. The pieces meeting $B_{3\delta/2}(q)$ therefore issue from $q$, and they are
exactly the rays and the segments of the exterior curve--ends of $K_q$, of length
at least $3\delta$. This gives the cluster cone, whose density is
$\frac p2=\frac{n_q+2}2$.

\emph{Proof of (d).} Let $\mathcal J\neq\varempty$, let $C$ be a connected
component of the union of the rays and the segments, and let $V_C=V\cap C$. Every
ray or segment contained in $C$ has its end--points in $V_C$, and by (c) the
pieces with an end--point at $q\in V_C$ are the exterior curve--ends of $K_q$ with
$L>0$; the exterior curve--ends have $L>0$. By Lemma~\ref{mB:dirs}(b) the exterior
directions of each $K_q$ sum to zero, and a segment $[q,q']$ of $C$ contributes
$\tau$ at $q$ and $-\tau$ at $q'$. Summing over $q\in V_C$, we see that the
directions of the rays of $C$ sum to zero.

We consider the graph whose vertices are the clusters $K_q$, with $q\in V_C$, and
whose edges are the segments of $C$. Contracting each cluster of the tree to a
point we obtain a tree, of which this graph is a subgraph; so it is a forest, and
it has a vertex $K$ of order at most one. All the exterior curve--ends of $K$ but
at most one are rays of $C$. If $K$ has exactly three distinct exterior
directions, they are pairwise non--opposite: if $\pm u$ and $v$ were the three
directions, with multiplicities $a,b,c\geqslant1$, the zero sum
$(a-b)u+cv=0$ would force $v\in\R u$. So removing one curve--end leaves two
non--parallel directions. If $K$ has at least four distinct directions, at least
three of them remain, and three distinct unit vectors never lie on one line.
Hence $C$ has two non--parallel ray directions.

We now suppose that there is a line $\ell=\{\langle x\,\vert\,\mathrm Rv\rangle=h\}$ in
formula~\eqref{ej:decomp}. Some ray direction $\tau$ of $C$ has
$\langle\tau\,\vert\,\mathrm Rv\rangle\neq0$, and since the ray directions sum to zero, both
signs occur. So $C$ has points on both sides of $\ell$, arbitrarily far from it,
and since $C$ is connected, $C\cap\ell\neq\varempty$. A point of $C\cap\ell$ in
$V$ would be a vertex point through which the line $\ell$ passes, which is
excluded by (c). A point $y\in C\cap\ell\sm V$ lies on a ray or a segment of $C$,
which by (b) lies on $\ell$; its end--point in $V$ then lies on $\ell$, which is
again excluded. So there are no lines. If $\mathcal J=\varempty$, the measure
$\mu$ is a sum of lines, and by (b) two non--parallel lines cannot occur, since
their intersection point would not lie in $V=\varempty$.

\emph{Proof of (e).} By (d) there are no lines. We prove three claims.

(1) Let $x\in\operatorname{spt}\mu\sm V$ with $\Theta_\mu(x)\geqslant2$. By (b),
at least two distinct pieces $P$ and $P'$ pass through $x$ on a common line.
Their intersection is a closed interval containing $x$, not a whole line, with a
finite end--point $z$. At least one of $P$, $P'$ ends at $z$, say $P$, so that
$z\in V$. If $P'$ did not end at $z$, it would pass through $z$, contrary to (c).
So both pieces issue from $z$ in the direction $w=(x-z)/|x-z|$, and by (c) they
are two exterior curve--ends of $K_z$ with direction $w$.

(2) Let $w$ have multiplicity $m\geqslant2$ among the exterior directions of
$K_z$, and suppose that one of the corresponding pieces is a segment
$P=[z,z']$; let $P''$ be another one. If $P''$ is a ray or a segment longer than
$P$, it passes through $z'\in V$; if it is a shorter segment $[z,z'']$, then $P$
passes through $z''\in V$. Both alternatives contradict (c). If $P''=[z,z']$, the
two distinct curves carrying $P$ and $P''$ join a $3$--point of $K_z$ to a $3$--point
of $K_{z'}$, and together with paths in the connected subtrees $K_z$ and $K_{z'}$
they form a cycle in the tree, which is impossible. So all the $m$ pieces are
rays, all equal, as sets, to $\mathscr R=z+[0,+\infty)w$. If an interior point $x$
of a segment had density at least two, claim (1), applied with $P$ the segment
and $P'$ another piece through $x$, would make the segment one of at least two
exterior curve--ends of a cluster with a common direction, which we have just
excluded. So the segments have multiplicity one.

(3) If $\mathscr R\sm\{z\}$ contained a point of $V$, the rays carrying
$\mathscr R$ would pass through it, contrary to (c). If a piece $P''$ meets
$\mathscr R$ at a point $x'\neq z$, then $x'\notin V$, the piece $P''$ is
collinear with $\mathscr R$ near $x'$ by (b), and the argument of (1), applied to
$P''$ and to one of the rays, shows that $P''$ issues from $z$ in the direction
$w$; so $P''$ is one of the $m$ rays. Hence $\Theta_\mu=m$ on
$\mathscr R\sm\{z\}$. Together with (1) and (2), this shows that every point of
density at least two off $V$ lies on a multi--ray. Two multi--rays from different
vertex points are disjoint by (3), and two multi--rays from the same vertex point
have different directions.

\emph{Proof of (f).} Off $V$, by (b), the measure $\mu$ is locally an integer
multiple of the length measure of a line, whose first variation vanishes. Near a
point $q\in V$, by (c), the measure $\mu$ is the cluster cone of $K_q$, and no
other piece meets a small ball $B$ about $q$. For $X\in C^1_c(B,\R^2)$ and a ray
$q+\R_+w$ we have
$\int_0^{+\infty}\frac{\dd}{\dd t}\langle X(q+tw)\,\vert\,w\rangle\,\dd t=-\langle X(q)\,\vert\,w\rangle$,
so that $\int\operatorname{div}_\mu X\,\dd\mu=-\langle X(q)\,\vert\,\sum_aw_a\rangle=0$, by
Lemma~\ref{mB:dirs}(b). A partition of unity gives (f).
\end{proof}

\subsection{The cost of moving a $3$--point}\label{v2:displacement}

We now use the preceding compactness lemma to estimate the curvature
energy required to move a $3$--point. We give a local formulation which
also applies when the combinatorial type changes at finitely many times.
At each change of topology we use only the continuity and incoming
speed conditions stated below.

\emph{Hypotheses on a compact interval.}
Let $(\Gamma_t)_{a\leqslant t\leqslant b}$ be a family of compact trees in the
plane, with fixed end--points and at most $M$ $3$--points at regular times.
We assume the following properties.
\begin{enumerate}[label=(\roman*)]
\item Apart from a finite set of exceptional times, the family is a smooth
curvature flow of embedded regular trees on each intervening interval.
The sets and their length measures $\mu_t=\HH^1\llcorner\Gamma_t$
are continuous in Hausdorff distance and weakly, respectively, including
at exceptional times. For every $t,x,r$ we have $\mu_t(B_r(x))\leqslant C_Lr$.
\item A $3$--point trajectory $J$ is continuous on $[a,b]$ and follows a
$3$--point on each regular interval. It has locally bounded speed there.
At $a$ or $b$, if that time is regular, this bound is one--sided.
At each exceptional time in $(a,b]$ we require bounded speed on a left
neighborhood of that time.
\end{enumerate}
At an exceptional time before $b$ we require only positional continuity of
$J$ from the right. The hypotheses pass to closed subintervals and to
similarity images. The constants below are independent of the number
of exceptional times and of the bounds on the speeds.

We write
\[
 E(B;[t_1,t_2])=\int_{t_1}^{t_2}\int_{\Gamma_t\cap B} k^2\,\dd s\,\dd t
\]
with integration over regular times. Both energy and displacement scale
as length. Inequalities~\eqref{v14:fvest} and~\eqref{v14:fvloc} hold across the
exceptional times. Indeed, the total length identity on regular intervals,
applied with a cutoff equal to one on the compact union of all slices,
gives finite energy by passage to the end--points and summation.
The first variation can now be integrated by the same procedure, using
Cauchy--Schwarz over the entire interval in inequality~\eqref{v14:fvest}.
Likewise the integrated identity~\eqref{v14:monoid} holds for any pole
later than the two observation times. The estimate~\eqref{v14:bdry} is
obtained by integrating the pointwise bound on each end--point term over the
whole interval, so it has no factor counting exceptional times.

\begin{Teorema}[Local displacement cost]\label{v3:thm:cost}
For $M\geqslant1$, $C_L<+\infty$ and $A>0$ there exist $R<+\infty$ and $c>0$,
depending only on these three parameters, with the following property.
Under the preceding hypotheses, suppose a $3$--point trajectory satisfies
\[
 d=|J(b)-J(a)|>0\,,\qquad b-a\leqslant A d^2 \,.
\]
For $z=J(a)$ or $z=J(b)$, if $B_{Rd}(z)$ contains no fixed end--point, then
\[
 E(B_{Rd}(z);[a,b])\geqslant c d \,.
\]
\end{Teorema}

A length measure can hide the motion of a $3$--point. At a regular time,
in a ball of radius $r$ centered at the $3$--point and free of end--points,
three paths reach the boundary and meet only at their common start.
They give mass at least $3r$. A double line has mass $4r$ in a ball of
radius $r$ centered on it, so it satisfies the same lower bound.

Suppose that after rescaling the $3$--point moves a fixed distance while the
curvature energy tends to zero. Away from the finitely many vertices of the
static limit, such motion is possible only on a ray of multiplicity
$m\geqslant2$. We select a smaller displacement there with vanishing energy
per unit displacement. A Gaussian comparison between the two scales bounds
the number of exterior ends of \emph{every} cluster in the new limit by $2m$.
The cluster supplying the original ray has strictly more than $2m$ exterior
ends by balance and noncollinearity. Thus the maximum number of exterior
ends of a cluster strictly decreases at each step.

\begin{proof}
We fix $\alpha>0$ and we call $[s,t]$ a first $\alpha$--hop if
\[
 |J(t)-J(s)|=\alpha\sqrt{t-s}>0\,,\qquad
 |J(u)-J(s)|<\alpha\sqrt{u-s}\quad(s<u<t)\,.
\]
We first prove the estimate for such hops, centered at departure.

\emph{Subdivision in forward time.}
For each $\varepsilon>0$ and each subinterval $[l,h]$ one can select first $\alpha$--hops with
disjoint time interiors and displacements $d_i$ such that
\begin{equation}
 |J(h)-J(l)|\leqslant \sum_i d_i+\alpha\sqrt{h-l}+\varepsilon \,.
 \label{v3:eq:subdivision}
\end{equation}
We proceed forward in time. At a regular start the path has locally bounded speed, so its first positive
equality with the square--root threshold, if attained, is separated from the start. We restart the
construction at that equality. If the threshold is never reached, the remaining end--point
displacement is at most $\alpha\sqrt{h-l}$. Whenever the construction starts at an exceptional time
before $h$, we skip to a regular time strictly to its right, before $h$ and before any further exceptional time,
losing displacement less than $\varepsilon/(m+1)$, where $m$ counts the exceptional times of
$[l,h]$. Positional continuity permits this. An exceptional time inside a hop requires no skip.

An infinite sequence of completed hops would have end--times
increasing to some $v\leqslant h$. There is a speed bound $L$ on a left
neighborhood of $v$, even when $v$ is exceptional. A completed hop in
this neighborhood takes at least $\alpha^2/L^2$ units of time if $L>0$,
and none is possible when $L=0$. Thus the procedure terminates and the
triangle inequality gives estimate~\eqref{v3:eq:subdivision}.

\emph{Compactness on a low--energy window.}
The first $\alpha$--hop estimate asserts that there are $R_\alpha$, $c_\alpha$ such that every
first $\alpha$--hop $[s,t]$ of displacement $d$, in a flow of the class, with $B_{R_\alpha
d}(J(s))$ free of end--points, has $E(B_{R_\alpha d}(J(s));[s,t])\geqslant c_\alpha d$. If it fails,
then for every $j$ there is such a hop, in some flow of the class, with $B_{jd}(J(s))$ free of
end--points and $E(B_{jd}(J(s));[s,t])<d/j$. We translate the departure to the origin and divide space by
$\sqrt{t-s}$, time by $t-s$. We obtain windows $[0,1]$, balls $B_{R_j}$ containing no end--point, with $R_j\to+\infty$, and
\begin{equation}
 E_j=E(B_{R_j};[0,1])\longrightarrow0\,,\qquad
 J_j(0)=0\,,\quad |J_j(1)|=\alpha\,,\quad |J_j(u)|\leqslant\alpha\sqrt u \,.
 \label{v3:eq:window}
\end{equation}
We select one regular time per window with spatial curvature integral on $B_{R_j}$ at most $2E_j$.
These slices are embedded regular trees with at most $M$ $3$--points, escaping end--points, uniform
length ratios, and spatial curvature integral tending to zero on every fixed ball.

By Lemma~\ref{mB:static}(a)--(e), after passing to a subsequence we obtain
a limit measure $\mu$ and a finite vertex set $V$. The tracked $3$--point
stays bounded, so $V\neq\varempty$. At $q\in V$ a single cluster of $n_q$
$3$--points gives density $(n_q+2)/2$. Off $V$ the measure is locally an
integer multiple of a line, and multiplicity larger than one occurs only on
repeated rays from clusters.

By inequality~\eqref{v14:fvest}, on this same subsequence $\mu^j_{u_j}\to\mu$ for
\emph{every} choice $u_j\in[0,1]$. Approximation of continuous tests by smooth tests is uniform in
$j$ by the length bound. On a compact set the supports also lie uniformly within $o(1)$ of
$\operatorname{spt}\mu$. A violating regular point, after subselection, would lie in a small ball
disjoint from that support, and its tree path to an escaping end--point would supply a fixed positive
length in a closed ball still disjoint from the support. Exceptional slices follow by their Hausdorff traces.

Every limit $q$ of positions $J_j(u_j)$ satisfies
\begin{equation}
                  \mu(\overline B_r(q))\geqslant 3r\qquad(r>0)\,.
 \label{v3:eq:arms}
\end{equation}
We replace exceptional observation times, if necessary, by regular ones at which the position differs
by less than $1/j$. Each of the three branches at a regular $3$--point reaches an end--point. Initial paths
to the first exits of its $r$--ball give three interior--disjoint arcs of length at least $r$. We pass
to the limit on $\overline B_{r+\eta}(q)$ and then decrease $\eta$ to zero. Thus every limiting
position off $V$ lies on a ray of multiplicity at least two.

There is a strict upper bound for these multiplicities. Lemma~\ref{mB:dirs}(b),(c) is a statement
on finite directed trees: the $n+2$ exterior vectors of a directed subtree sum to zero, and they
are not all contained in a set $\{w,-w\}$. Its hypotheses hold for each cluster by the Herring and
opposite--interior--direction conclusions of Lemma~\ref{mB:static}(a),(c), which identify each
cluster as a directed subtree. If $N$ of them equal $w$, the remaining $n+2-N$ have sum $-Nw$.
Equality in the triangle inequality when $n+2-N=N$ would make every remaining vector $-w$. Consequently
\begin{equation}
                              2N<n+2 \,.
 \label{v3:eq:strict}
\end{equation}
This applies to a local cluster even when the static limit has several vertex points.

\emph{Extraction of a smaller hop.}
We pass to a further subsequence on which the compact sets $J_j([1/16,1])$ converge in Hausdorff
distance. Their limit $H$ is connected and has diameter at least $3\alpha/4$ by
formula~\eqref{v3:eq:window}. Every point of $H$ satisfies inequality~\eqref{v3:eq:arms}. We choose
$y\in H\setminus V$. For some $m\geqslant2$ and some $\rho>0$, the measure on $B_{4\rho}(y)$ is a
straight line with multiplicity $m$, and $H$ meets the exterior of $\overline B_{2\rho}(y)$. For
large $j$ the path visits both $B_{\rho/4}(y)$ and that exterior after $1/16$. Between the inner
visit and the nearest crossing of $\partial B_\rho(y)$ towards the exterior visit, we take the
interval $[l_j,h_j]$ in chronological order. The path stays in $\overline B_\rho(y)$ and its
end--points are at least $\rho/2$ apart.

All the networks in $B_{2\rho}(y)$ lie in an open strip about the line of half--width
$\eta_j\to0$. Lemma~\ref{lem:strip} is a single--regular--slice estimate for a tree with at most
$M$ $3$--points in a unit ball containing no end--point, in a strip of half--width less than $1/(32(M+1))$, with a
$3$--point in the inner half--ball. We apply it on each regular slice of $[l_j,h_j]$ in a ball of
radius $\rho/2$ centered at the projection of the marked $3$--point onto the line. The normalized
strip width is $2\eta_j/\rho$, and all ball and $3$--point conditions hold for large $j$. Scaling
back gives $\int_{B_{2\rho}(y)}k^2\,\dd\mu^j_u\geqslant c_0/\eta_j$ with $c_0>0$. In particular
\[
                    h_j-l_j\leqslant \eta_j E_j/c_0\longrightarrow0 \,.
\]
We use inequality~\eqref{v3:eq:subdivision} with coefficient one and $\varepsilon<\rho/8$ here. The
completed displacements sum to at least $\rho/4$ for large $j$. Their energies, each measured on
the entire parent ball $B_{R_j}$ during its hop, sum to at most $E_j$. We select one such hop,
starting at $(p_j,a_j)$, of displacement $d_j$, for which
\[
 a_j\geqslant1/16\,,\qquad 0<d_j\leqslant\sqrt{h_j-l_j}\to0\,,\qquad
 \frac{E(B_{R_j};[a_j,a_j+d_j^2])}{d_j}\leqslant\frac{4E_j}{\rho}\,.
\]
After passing to a subsequence, we have $p_j\to p\in\overline B_\rho(y)$ on the line. Dilation by $d_j^{-1}$ gives a
new window as in formula~\eqref{v3:eq:window}, now with $\alpha=1$, on expanding balls containing no end--point.
We apply the individual--slice compactness and inequality~\eqref{v14:fvest} there, taking a further
subsequence, and we denote its common measure at all observation times by $\nu$.

\emph{Density comparison between the two scales.}
We write $G_r(x)=(4\pi r^2)^{-1/2}\exp(-|x|^2/(4r^2))$. We fix any point $Q$ in the new coordinates,
$v=1/2$, and $r>0$. The Gaussian on the new slice $v$ at scale $r$ has parent pole
\[
 q_j=p_j+d_jQ\,,\qquad t_j=a_j+d_j^2(v+r^2)\,.
\]
We fix $0<h<1/8$. For large $j$, the two parent observation times satisfy
\[
             0<t_j-h^2<a_j+d_j^2v\leqslant1\,.
\]
The lower bound uses the retained backward margin, and the strict middle inequality uses $d_j
r<h$. Both observations precede the same pole. We apply the integrated form of Lemma~\ref{v14:mono}
across the exceptional times. The pole may be later than the window. The integrated absolute error
per end--point $P$ is at most $\tfrac12\operatorname{erfc}(|P-q_j|/(2h))$ over the entire comparison
interval. There are at most $M+2$ end--points and they escape in the parent coordinates.

First we let $j\to+\infty$ at fixed $Q,r,h$. Weak convergence at moving times applies on both scales.
Gaussian tails are uniform since on dyadic annuli the linear mass bound is multiplied by a
Gaussian exponential. Thus
\begin{equation}
                  \int G_r(x-Q)\,\dd\nu(x)
                   \leqslant \int G_h(x-p)\,\dd\mu(x)\,.
 \label{v3:eq:gauss}
\end{equation}
Next we let $h\downarrow0$. The right side tends to $m$, because $p$ has a neighborhood carrying
exactly the $m$--fold line. Finally we let $r\downarrow0$ at any vertex $Q$ of $\nu$. Its local cluster cone gives
\[
              \frac{n_Q+2}{2}\leqslant m \,.
\]
If a ray of this cluster has multiplicity $m'$, inequality~\eqref{v3:eq:strict} gives
$2m'<n_Q+2\leqslant2m$, hence $m'\leqslant m-1$.

\emph{The descent as an induction.}
We call \emph{window sequence} a sequence of windows as in formula~\eqref{v3:eq:window}, for some
$\alpha>0$, on balls $B_{R_j}$ containing no end--point, with $R_j\to+\infty$ and with $E_j\to0$, the flows being
families satisfying the hypotheses of this subsection with at most $M$ $3$--points and length ratios
at most $C_L$. After the subsequence of Lemma~\ref{mB:static} it has a limit $\mu$ with vertex set
$V\neq\varempty$. We set $p(\mu)=\max_{q\in V}(n_q+2)\in\{3,\dots,M+2\}$. For an integer
$P\geqslant3$ let $(\mathrm S_P)$ be the statement: \emph{no window sequence has a subsequential
limit $\mu$ with $p(\mu)\leqslant P$}.

The statements $(\mathrm S_3)$ and $(\mathrm S_4)$ hold. Indeed, if $p(\mu)\leqslant4$, then
inequality~\eqref{v3:eq:strict} gives $2N<4$ for every exterior direction of every cluster. Thus
$\mu$ has no repeated ray, and by inequality~\eqref{v3:eq:arms} the connected set $H$, of diameter
at least $3\alpha/4$, lies in the finite set $V$. This is impossible.

The statement $(\mathrm S_{P-1})$ implies $(\mathrm S_P)$ for $P\geqslant5$. Let $p(\mu)\leqslant
P$. As above $H\not\subseteq V$, and a point $y\in H\setminus V$ lies on a ray of multiplicity
$m\geqslant2$ with $2m\leqslant P-1$ by inequality~\eqref{v3:eq:strict}. The extraction gives, for
all large $j$ of the current subsequence, a window sequence with $\alpha=1$, whose trimming to
$[1/16,1]$ supplies a fresh backward margin. Let $\nu$ be a subsequential limit. By
inequality~\eqref{v3:eq:gauss} and its two limits, $n_Q+2\leqslant2m\leqslant P-1$ at every vertex
$Q$ of $\nu$, that is $p(\nu)\leqslant P-1$, contrary to $(\mathrm S_{P-1})$.

Since $n_q\leqslant M$ always, $(\mathrm S_{M+2})$ says that there is no window sequence, which is
the first $\alpha$--hop estimate for every $\alpha>0$. The repeated multiplicities start at most at
$\lfloor(M+1)/2\rfloor$ and strictly decrease. In each step we first choose the subsequence for
$\mu$ and $H$, then $y,m,\rho$. For $j$ sufficiently large we select the smaller hop and pass to
the subsequence for $p$ and $\nu$. For fixed $Q,r,h$ we let $j\to+\infty$, then $h\downarrow0$ and
finally $r\downarrow0$.

\emph{Arbitrary arrivals and departures.}
We take $\alpha=1/(2\sqrt A)$ and stop the given path when it first reaches distance $d$ from $J(a)$.
On this prefix the unfinished term in inequality~\eqref{v3:eq:subdivision} is at most $d/2$. Every
completed hop starts within distance $d$ of $J(a)$ and has displacement $d_i\leqslant d/2$. Hence
its first--hop cost ball is in $B_{(1+R_\alpha/2)d}(J(a))$, where $R_\alpha$ is the first--hop
radius constant. Summing costs in disjoint time interiors and letting $\varepsilon\downarrow0$
gives at least $c_\alpha d/2$. For a ball centered at arrival, we start instead at the last time the
path is at distance $d$ from $J(b)$ and subdivide the remaining suffix forward. This proves both versions.
\end{proof}

\begin{oss}
The time restriction in Theorem~\ref{v3:thm:cost} is essential. At a smooth
$3$--point with nonzero speed, on an interval $[a,a+h]$ with $h\downarrow0$,
the displacement $d$ is of order $h$. Bounded local curvature and the
length--ratio bound then give $E(B_{Rd};[a,a+h])/d=O(h)$ for fixed $R$.
\end{oss}

\begin{oss}\label{v4:zipper}
There is a noncompact translating regular triod with two parallel asymptotic ends at distance
$g>0$ and one straight end in the opposite direction. We set $V=2\pi/(3g)$. At time zero we take the
straight ray $\{(x,0)\,\,\vert\,\,x\geqslant0\}$ and the two curves
\[
 x(\phi)=V^{-1}\log\frac{\sin\phi}{\sin(\pi/3)}\,,\qquad
 y_\pm(\phi)=\pm V^{-1}(\pi/3-\phi)\,,\qquad 0<\phi\leqslant\pi/3\,.
\]
All three meet at the origin. On the upper arm, oriented outwards (decreasing $\phi$), the unit
tangent is $(-\cos\phi,\sin\phi)$ and $\dd\phi/\dd s=-V\sin\phi$; the lower arm is its reflection.
The three outgoing tangents satisfy the Herring condition. Translating the whole triod by $(-Vt,0)$
solves curvature flow: on the upper arm the signed curvature is $V\sin\phi$, which equals the
normal component of the translation velocity with the left unit normal; the lower arm follows by
reflection. The straight ray has zero normal velocity and curvature. The two curved ends approach
the horizontal lines of heights $\pm\pi/(3V)$. The total instantaneous energy is
\[
 \int k^2\,\dd s=2V\int_0^{\pi/3}\sin\phi\,\dd\phi=V\,.
\]
Thus over an elapsed time $\Delta t$ the energy is $V\Delta t=d$, exactly the $3$--point
displacement. Taking $\Delta t$ proportional to $V^{-2}$ puts this example on the parabolic scale
of Theorem~\ref{v3:thm:cost}. This noncompact example illustrates the linear scaling for
translating models. The optimal constant for compact trees with fixed end--points remains undetermined.
In particular, two thin parallel sheets alone cannot prevent a $3$--point from traveling along
them. The displacement estimate excludes this travel when the available energy tends to zero.
\end{oss}

\subsection{A rotating frame for both exclusions}\label{v14:frame}

In this subsection $\mathcal C$ is a cone whose length measure is
\[
\mu_{\mathcal C}=\sum_{a=1}^qN_a\,\HH^1\llcorner\R_+u_a\,,
\]
where $u_1,\dots,u_q$ are distinct unit vectors and $N_1,\dots,N_q$ are
positive integers, and we put $p=\sum_aN_a$. The hexagonal cluster cones are
examples, and so is the $N$--fold line, for which $q=2$, $u_2=-u_1$ and
$N_1=N_2=N$, so that $\mathscr F(\mathcal C)=\mathscr F_N$. The group
$G_{\mathcal C}$ permutes the vectors $u_a$, hence it is a finite subgroup of
$\R/2\pi\mathbb Z$, namely $\frac{2\pi}g\mathbb Z/2\pi\mathbb Z$ with
$g=\#G_{\mathcal C}$. We denote by $|\cdot|_{S^1}$ and by $|\cdot|_{\mathcal C}$
the distances in $\R/2\pi\mathbb Z$ and in $\R/\frac{2\pi}g\mathbb Z$,
respectively.

Throughout the subsection we assume that
\[
d(\mu_{\mathfrak t},\mathscr F(\mathcal C))\to0\qquad\text{as }\mathfrak t\to+\infty\,.
\]
For a hexagonal cluster cone this is property~\ref{mA:R}, and for the $N$--fold
line it holds when $\mathscr T\subseteq\mathscr F_N$. Since the orbit
$\mathscr F(\mathcal C)$ is compact, we can choose for every $\mathfrak t$ an angle
$\alpha(\mathfrak t)$ such that
\[
d(\mu_{\mathfrak t},\mu_{\mathrm R_{\alpha(\mathfrak t)}\mathcal C})=d(\mu_{\mathfrak t},\mathscr F(\mathcal C))\,.
\]
Finally, we fix $\mathfrak t_8$ such that $d_0e^{\mathfrak t_8}/\sqrt2\geqslant8$, so that for
$\mathfrak t\geqslant\mathfrak t_8$ the rescaled end--points lie outside $B_8$.

We shall repeatedly use two elementary facts. The first one is that the map
$\alpha\mapsto\mu_{\mathrm R_\alpha\mathcal C}$ is continuous. The second one is
that, if $a_k\to a$, $f\in C_c(\R^2)$ and the measures $\nu_k$ satisfy
$\nu_k(B_r)\leqslant C_Lr$ for every $r$, then
\[
\int\big(f\circ\mathrm R_{a_k}-f\circ\mathrm R_a\big)\,\dd\nu_k\to0\,,
\]
because the integrands converge uniformly and have supports in a fixed ball. In
particular $(\mathrm R_{-\alpha(\mathfrak t)})_\#\mu_{\mathfrak t}\to\mu_{\mathcal C}$ as
$\mathfrak t\to+\infty$. Indeed, given $\mathfrak t_k\to+\infty$, we pass to a subsequence such that
$\alpha(\mathfrak t_k)\to a$ in $\R/2\pi\mathbb Z$. Then
$\mu_{\mathfrak t_k}\to\mu_{\mathrm R_a\mathcal C}$ by the first fact, and the second one
gives
\[
\int f\,\dd(\mathrm R_{-\alpha(\mathfrak t_k)})_\#\mu_{\mathfrak t_k}
=\int f\circ\mathrm R_{-\alpha(\mathfrak t_k)}\,\dd\mu_{\mathfrak t_k}
\to\int f\circ\mathrm R_{-a}\,\dd\mu_{\mathrm R_a\mathcal C}
=\int f\,\dd\mu_{\mathcal C}\,.
\]

We choose any minimizing angle at each time. Even modulo
$G_{\mathcal C}$ we need no uniqueness or continuity of this choice.
The next lemma shows slow variation modulo $G_{\mathcal C}$ and
provides a smooth choice of an approximating frame.

\begin{lem}\label{mA:slow}
The following properties hold.
\begin{enumerate}[label=(\alph*)]
\item For every $S>0$ the oscillation
\[
\omega_S(\mathfrak t)=\sup\big\{|\alpha(\mathfrak t')-\alpha(\mathfrak t'')|_{\mathcal C}\,\,\big\vert\,\,\mathfrak t',\mathfrak t''\in[\mathfrak t,\mathfrak t+S]\big\}
\]
tends to zero as $\mathfrak t\to+\infty$.
\item There is a function $\theta\in C^\infty([\mathfrak t_8+2,+\infty))$ such that
$\partial_{\mathfrak t}\theta\to0$ and $|\theta(\mathfrak t)-\alpha(\mathfrak t)|_{\mathcal C}\to0$ as $\mathfrak t\to+\infty$.
Consequently $(\mathrm R_{-\theta(\mathfrak t)})_\#\mu_{\mathfrak t}\to\mu_{\mathcal C}$ and
\[
\vartheta(\mathfrak s)=\sup_{|\mathfrak s'-\mathfrak s|\leqslant2}|\theta(\mathfrak s')-\theta(\mathfrak s)|\longrightarrow0
\qquad\text{as }\mathfrak s\to+\infty\,.
\]
\end{enumerate}
\end{lem}

\begin{proof}
\emph{Proof of (a).} Let $f\in C^1_c(\R^2)$ with support in a ball $B_{R_f}$,
and let $\mathfrak t\geqslant\mathfrak t_8$ be so large that the rescaled end--points lie outside
$B_{R_f}$ after time $\mathfrak t$. We recall from formula~\eqref{rc:D} that
$D(\mathfrak s)=\int|\mathbf V|^2\widetilde\rho\,\dd\mu_{\mathfrak s}$, where
$\mathbf V=\widetilde{\underline{k}}+\xi^\perp$ and
$\widetilde\rho(\xi)=e^{-|\xi|^2/2}$, and that $\mathscr D(\mathfrak t)=\int_{\mathfrak t}^{+\infty} D(\mathfrak s)\,\dd\mathfrak s$.
By Lemma~\ref{rc:local},
\[
\Big|\frac{\dd}{\dd\mathfrak s}\int f\widetilde\rho\,\dd\mu_{\mathfrak s}\Big|
\leqslant\|f\|_\infty D(\mathfrak s)
+\|\nabla f\|_\infty\Big(\int_{B_{R_f}}\widetilde\rho\,\dd\mu_{\mathfrak s}\Big)^{1/2}D(\mathfrak s)^{1/2}\,.
\]
We integrate this inequality on an interval $[\mathfrak t,\mathfrak t']$ with $\mathfrak t'\leqslant\mathfrak t+S$.
Since $\widetilde\rho\leqslant1$ and $\mu_{\mathfrak s}(B_{R_f})\leqslant C_LR_f$, the
Cauchy--Schwarz inequality in $\mathfrak s$ gives
\begin{equation}\label{rs:drift}
\Big|\int f\widetilde\rho\,\dd\mu_{\mathfrak t'}-\int f\widetilde\rho\,\dd\mu_{\mathfrak t}\Big|
\leqslant\|f\|_\infty\mathscr D(\mathfrak t)+\|\nabla f\|_\infty(C_LR_fS)^{1/2}\mathscr D(\mathfrak t)^{1/2}\,,
\end{equation}
and the right--hand side tends to zero as $\mathfrak t\to+\infty$.

Suppose, by contradiction, that (a) fails. Then there are $\eps>0$,
$\mathfrak t_k\to+\infty$ and $\mathfrak t_k',\mathfrak t_k''\in[\mathfrak t_k,\mathfrak t_k+S]$ such that
$|\alpha(\mathfrak t_k')-\alpha(\mathfrak t_k'')|_{\mathcal C}\geqslant\eps$. After passing to a
subsequence, $\alpha(\mathfrak t_k')\to a'$ and $\alpha(\mathfrak t_k'')\to a''$ in
$\R/2\pi\mathbb Z$, so that $|a'-a''|_{\mathcal C}\geqslant\eps$, and moreover
$\mu_{\mathfrak t_k'}\to\mu_{\mathrm R_{a'}\mathcal C}$ and
$\mu_{\mathfrak t_k''}\to\mu_{\mathrm R_{a''}\mathcal C}$. By inequality~\eqref{rs:drift},
\[
\int f\widetilde\rho\,\dd\mu_{\mathrm R_{a'}\mathcal C}=\int f\widetilde\rho\,\dd\mu_{\mathrm R_{a''}\mathcal C}
\]
for every $f\in C^1_c(\R^2)$. Since $\widetilde\rho$ is smooth and positive, the functions
$f\widetilde\rho$ range over all of $C^1_c(\R^2)$, which is dense in $C_c(\R^2)$. Hence
$\mu_{\mathrm R_{a'}\mathcal C}=\mu_{\mathrm R_{a''}\mathcal C}$, that is,
$a'-a''\in G_{\mathcal C}$ and $|a'-a''|_{\mathcal C}=0$, which is a
contradiction.

\emph{Proof of (b).} Let $n_0=\lceil\mathfrak t_8\rceil$. We choose real numbers $a_n$,
for $n\geqslant n_0$, such that $a_n\equiv\alpha(n)$ modulo $\frac{2\pi}g$ and
\[
|a_{n+1}-a_n|=|\alpha(n+1)-\alpha(n)|_{\mathcal C}=\eps_n\leqslant\omega_1(n)\,,
\]
so that $\eps_n\to0$ by (a). Let $\theta_0$ be the piecewise linear
interpolation of the points $(n,a_n)$. We fix a function
$\varrho\in C^\infty_c((0,1))$ with $\varrho\geqslant0$ and $\int\varrho=1$, and
we put
\[
\theta(\mathfrak t)=\int_0^1\theta_0(\mathfrak t-\mathfrak s)\varrho(\mathfrak s)\,\dd\mathfrak s\qquad\text{for }\mathfrak t\geqslant n_0+1\,.
\]
For $\mathfrak t\in[n,n+1]$ we have
\begin{gather*}
|\partial_{\mathfrak t}\theta(\mathfrak t)|\leqslant\max\{\eps_{n-1},\eps_n\}\,,\qquad
|\theta(\mathfrak t)-\theta_0(\mathfrak t)|\leqslant\eps_{n-1}+\eps_n\,,\\
|\theta_0(\mathfrak t)-a_n|\leqslant\eps_n\,,\qquad
|\alpha(n)-\alpha(\mathfrak t)|_{\mathcal C}\leqslant\omega_1(n)\,.
\end{gather*}
Hence $\partial_{\mathfrak t}\theta\to0$ and
$|\theta(\mathfrak t)-\alpha(\mathfrak t)|_{\mathcal C}\leqslant\eps_{n-1}+2\eps_n+\omega_1(n)\to0$.

We write $\theta(\mathfrak t)=\alpha(\mathfrak t)+e(\mathfrak t)$. Then the distance of $e(\mathfrak t)$ from
$G_{\mathcal C}$ in $\R/2\pi\mathbb Z$ tends to zero. Given $\mathfrak t_k\to+\infty$, we
pass to a subsequence such that $e(\mathfrak t_k)\to e_\infty\in G_{\mathcal C}$. The
second elementary fact, applied to the measures
$\nu_k=(\mathrm R_{-\alpha(\mathfrak t_k)})_\#\mu_{\mathfrak t_k}$, which converge to
$\mu_{\mathcal C}$, gives
\[
(\mathrm R_{-\theta(\mathfrak t_k)})_\#\mu_{\mathfrak t_k}\to(\mathrm R_{-e_\infty})_\#\mu_{\mathcal C}=\mu_{\mathcal C}\,.
\]
Finally
$\vartheta(\mathfrak s)\leqslant2\sup_{|\mathfrak s'-\mathfrak s|\leqslant2}|\partial_{\mathfrak t}\theta(\mathfrak s')|$,
which tends to zero.
\end{proof}

\subsection{Clearance and ordered graphs on a frozen interval}\label{v2:clearance}

For any sequence $\mathfrak s_j\to+\infty$, let $\Gamma^j_{t'}$ be the frozen pictures
of Definition~\ref{v14:frozen} with angles $\theta(\mathfrak s_j)$, and let
$\mu^j_{t'}=\HH^1\llcorner\Gamma^j_{t'}$ be their length measures. On every compact
interval $I\subseteq(-\infty,0)$ and for every choice $t'_j\in I$, we have
$\mu^j_{t'_j}\to\mu_{\mathcal C}$. In fact, if
$\mathfrak s'_j=\mathfrak s_j-\frac12\log(-t'_j)$, then the frozen measure at $t'_j$ is
obtained from $(\mathrm R_{-\theta(\mathfrak s'_j)})_\#\mu_{\mathfrak s'_j}$ by a rotation
through $\theta(\mathfrak s'_j)-\theta(\mathfrak s_j)\to0$ and by a dilation of factor
$\sqrt{-2t'_j}$, including the corresponding factor for arclength. The factors
are bounded away from zero and infinity, and the length measure of a cone is
unchanged by this transformation with zero rotation. This gives convergence
for every such choice of times by Lemma~\ref{mA:slow}. The fixed end--points escape
and the length--ratio bound is uniform.

\begin{lem}\label{v2:frozen-clear}
We consider a sequence $(\Gamma^j_{t'})$ defined on intervals exhausting
$(-\infty,0)$, satisfying the hypotheses of Subsection~\ref{v2:displacement}
on compact subintervals, with uniform $M,C_L$ and all fixed end--points escaping
to infinity. Assume that for each compact interval $I\subseteq(-\infty,0)$
and each choice $t'_j\in I$ the length measures $\mu^j_{t'_j}$ converge
weakly on compact sets to the same measure $\mu$. Assume also that
$3$--points can be followed backwards on each such interval by the
trajectories of that subsection. Then the following hold.
\begin{enumerate}[label=(\alph*)]
\item On compact sets the supports are contained in shrinking neighborhoods
of $\operatorname{spt}\mu$, uniformly for $t'\in I$, and
$E^j(B_K;I)\to0$ for every finite $K$.
\item Let $D\subseteq\R^2$ be compact. Suppose that near every point of
$D\cap\operatorname{spt}\mu$ the support coincides with a straight line.
For large $j$ no $3$--point trajectory meets $D$ at any time in $I$.
This also excludes exceptional vertices reached by incoming trajectories.
\end{enumerate}
\end{lem}

\begin{proof}
A sequence of points in a compact set staying a fixed distance from the
limiting support would, after extraction, converge to a point outside it.
A path to an escaping end--point would supply a fixed positive length in a closed
ball disjoint from the support, contradicting weak convergence. For
exceptional slices one can first approximate each point by regular ones
by Hausdorff continuity, enlarging the time interval slightly.

We write $I=[a,b]$ and we choose $R>K$ and a cutoff equal to one on $B_R$,
supported in $B_{2R}$, with gradient bounded by $2/R$.
The integrals of the squared cutoff at times $a$ and $b$ have the same limit.
Using inequality~\eqref{v14:fvloc} on the whole interval gives
\[
 \limsup_{j\to+\infty} E^j(B_K;I)
 \leqslant 32 C_L (b-a)/R\,.
\]
Letting $R\to+\infty$, we obtain (a).

For (b), suppose there are positions of the trajectories in $D$ at times
$t'_j\in I$ converging in space to $y$. Part (a) gives
$y\in\operatorname{spt}\mu$. We choose $\rho>0$ so that the limiting support
in $B_{4\rho}(y)$ is straight. We enlarge $I$ backwards to a compact interval
$I'$ containing a fixed nontrivial interval strictly before $a$. By (a)
the supports in $B_{3\rho}(y)$ lie throughout $I'$ in strips of half--width
$\eta_j\to0$ about this line. At each regular time with a $3$--point in
$B_{2\rho}(y)$, we apply Lemma~\ref{lem:strip} on a ball of radius $\rho/2$
centered at its projection onto the line. The normalized width is
$2\eta_j/\rho$, and the $3$--point is in the inner half--ball for large $j$.
The spatial curvature energy in $B_{3\rho}(y)$ is at least $c_0/\eta_j$.
Thus the total duration of such times tends to zero by (a).

We choose an earlier regular slice in the fixed interval with no $3$--point in
$B_{2\rho}(y)$, and we follow the trajectory backwards to this slice. Between its
last crossing of $\partial B_\rho(y)$ in forward time and the observation
at $t'_j$, the displacement is between $\rho/2$ and $2\rho$ and the
elapsed time tends to zero. The exceptional times have measure zero.
Theorem~\ref{v3:thm:cost} with $A=1$ gives a positive lower bound for
the energy in a fixed ball over $I'$, since the end--points escape. This
contradicts (a).
\end{proof}

In the applications we choose two good slices on opposite sides of the time
$t'=-1$. For example, we can take $a_j\in[-3,-2]$ and $b_j\in[-3/4,-1/2]$. These
intervals have lengths in rescaled time bounded below, and
$\int_{\mathfrak s}^{+\infty} D(\mathfrak t)\,\dd\mathfrak t\to0$, so $a_j,b_j$ can be chosen to give good
sequences in Huisken--rescaled coordinates. After passing to subsequences at the two
slices, Theorem~\ref{mA:class} and Proposition~\ref{iso:compact}(c)--(h) describe
those slices, with the same limiting cone in the frozen coordinates. The
following argument applies to both cluster cones and multiple lines.

\begin{lem}\label{vnew:graphs}
Let $P=[a,b]\times[-d,d]$ with $a<b$ and $d>0$. For each $j$ let
$\Gamma^j_{t'}$ be a smooth curvature flow of embedded regular networks on
a time neighborhood of $[a_j,b_j]$ in fixed frozen coordinates. Suppose that
for every $t'\in[a_j,b_j]$ $P$ contains no $3$--point or end--point and
$\Gamma^j_{t'}\cap P\subseteq\{|z|\leqslant\eps_j\}$ with $\eps_j\to0$.
At times $a_j$ and $b_j$ suppose that the intersection consists of $m$
graphs over $[a,b]$ whose slopes tend uniformly to zero. Then for all
sufficiently large $j$ and every $a_j<t'<b_j$ the intersection consists of
$m$ disjoint ordered graphs $z=w_i^j(x,t')$, smooth in the interior.
On every compact subinterval of $(a,b)$ the heights and slopes tend to zero
uniformly in space and in $t'\in(a_j,b_j)$.
\end{lem}

\begin{proof}
Take $j$ large enough that $\eps_j<d$. For each $x\in[a,b]$ the segment
$\{x\}\times[-d,d]$ has $m$ transverse intersections at both times $a_j,b_j$,
and its end--points stay off the flow. By Lemma~\ref{v14:zero} the count is
constant and all the intervening crossings
are transversal. Ordering the heights on each segment and using the implicit
function theorem gives the graphs and their regularity. Their heights are at
most $\eps_j$ in modulus.

We fix a compact interval $J\subseteq(a,b)$ and let $\ell$ be its distance from
$\{a,b\}$. If a graph at an intermediate time has slope $p$ with
$|p|\geqslant\beta>0$ at $(x_0,z_0)$ with $x_0\in J$, we take the segment of its
tangent line between heights $-d'$ and $d'$, where
$d'=\min\{d/2,\beta\ell/4\}$. For large $j$ we have $\eps_j<d'$ and
the horizontal displacement from $x_0$ is at most $(d'+\eps_j)/\beta<\ell$.
We hold this segment fixed throughout $[a_j,b_j]$. Its end--points stay off
the flow. At each of the times $a_j,b_j$, for each graph $z=w(x)$ the function
$z\mapsto z-w(x_0+(z-z_0)/p)$ changes sign between the end--points and has
positive derivative, since $|w'|<\beta$. Thus the segment has $m$ transverse
crossings at both flanks. Its tangency at the intermediate time contradicts
the strict loss in Lemma~\ref{v14:zero}. Since $\beta>0$ was arbitrary, the
slope bound follows.
\end{proof}

\subsection{Sheets on the rays of a cluster cone}\label{v14:sheets}

Suppose that $\mu_{\mathcal C}\in\mathscr K_M$ is a hexagonal cluster cone
with $n$ $3$--points and that property~\ref{mA:R} holds. We use the rotating frame
of Lemma~\ref{mA:slow}. The limit has $N_a$ copies of the ray in direction
$u_a$, with $\sum_aN_a=n+2$.

\begin{lem}\label{mA:sheets}
Let $0<r_1<r_2$. At every sufficiently late time the network in the rotating
frame meets $\{r_1\leqslant|\xi|\leqslant r_2\}$ in $n+2$ disjoint arcs. Along
direction $u_a$ the $N_a$ arcs are ordered graphs of height and slope tending
uniformly to zero. Each arc meets every intermediate circle transversally
and exactly once. The $n$ $3$--points inside $B_{r_1}$ form a fixed subtree
whose curves are contained in $B_{r_1}$. Each arc lies on a different exterior
curve of this subtree, and its rank in the order of the graphs along $u_a$
selects the same curve at every late time. The subtree has a hexagonal labeling
whose outgoing vector on each such curve is its direction $u_a$.
\end{lem}

\begin{proof}
We take any sequence $\mathfrak s_j\to+\infty$ and work in the frozen pictures of
Subsection~\ref{v2:clearance}, where the annulus in question at $t'=-1$ has
radii $l=\sqrt2\,r_1$ and $L=\sqrt2\,r_2$. By
Lemma~\ref{v2:frozen-clear}(b) the larger annulus
$\{l/4\leqslant |x|\leqslant4L\}$ contains no $3$--point for $t'\in[-3,-1/2]$ for
large $j$, because the limit is locally straight there. At both good slices
there are $n$ $3$--points tending to the origin and the others escape. The
collapsed curves stay near the origin and the $n+2$ outer arms converge in
$C^1$ to the rays on any fixed initial arclength interval. In compact sets
these are all the curves or portions of curves present, by
Proposition~\ref{iso:compact}(h). No $3$--point crosses the circle of radius $l$
in the interval, so there are $n$ $3$--points inside that circle at $t'=-1$.

In the coordinates $(x,z)$ along $u_a$, we use the rectangle
$[l/3,3L]\times[-l/16,l/16]$. The rectangles for distinct $u_a$ are disjoint,
since the angles between the rays are at least $\pi/3$. They lie in the
larger annulus and each meets $\mathcal C$ only in its own ray. At both good
slices the rectangle contains exactly $N_a$ graphs with slopes tending to
zero. At every intermediate time the network in each rectangle lies within
height $o(1)$ of its ray by Lemma~\ref{v2:frozen-clear}(a). The frozen flows
are smooth on a neighborhood of $[a_j,b_j]$, so Lemma~\ref{vnew:graphs}
gives the ordered graphs at $t'=-1$ on $[l/2,2L]$.
Their radius is increasing there, since $(x^2+w^2)'=2x+2ww'>0$. Their radii at
the end--points are below $l$ and above $L$, respectively. Every point of the
network in the annulus belongs to one of these graphs, since on the annulus
Lemma~\ref{v2:frozen-clear}(a) puts the network within $o(1)$ of the rays.
The sequence of central times was arbitrary. This proves the claimed
annular structure and the count of $3$--points in $B_{r_1}$ at all late times.

For any $r\in[r_1,r_2]$ the intersection with $\overline B_r$ is a finite
forest with $n$ $3$--points and $n+2$ vertices of order one on the circle.
The rescaled fixed end--points have escaped. If the forest has $c$ components,
summing the orders gives $n+2=n+2c$, so it is connected. In particular, two
$3$--points in $B_{r_1}$ are joined inside $\overline B_{r_1}$, and their path
cannot meet the vertices of order one on the circle. Following an arc inwards
from its cut on that circle reaches a first $3$--point inside $B_{r_1}$.
Indeed, a chord with no $3$--point would be a separate component of the
forest. If a single curve contained two cuts, its portion outside the
clipped tree between successive cuts would join two points of that tree,
contradicting acyclicity. Thus each exterior curve meets the annulus in
just one arc.

The labels of the $3$--points and of the curves are fixed in the smooth flow. The set of interior
$3$--points cannot change and the cuts vary continuously by transversality.
Along a ray, two graphs cannot exchange order without meeting, so the ranked
cuts select fixed curves. At a late good slice, with the frame converging
along a subsequence, Theorem~\ref{mA:class} identifies these interior
$3$--points and outer curves with the cluster and its hexagonal labeling.
We transport this labeling to the fixed subtree. The assigned vector $u_a$
is the limiting direction of the arc in the rotating frame. Its tangent at
a finite time need not equal $u_a$.
\end{proof}

\subsection{The area of a corridor}\label{v14:corridor}

We now consider two curves of the tree, the path of the tree which joins them,
and a transversal segment, which together bound a region. The area of this
region changes in time only through the curvature of its boundary, and the
theorem of turning tangents computes its time derivative exactly
(Lemma~\ref{prop:area}). In rescaled variables this gives a linear parabolic
equation for the area (Lemma~\ref{rc:corridor}).

Let $\gamma_1$ and $\gamma_2$ be distinct curves of the tree with $3$--point
end--points $Q_1\neq Q_2$, and let the \emph{bridge} be the path of the tree from
$Q_1$ to $Q_2$. The bridge passes through $m\geqslant2$ $3$--points
$Q_1=J_1,J_2,\dots,J_m=Q_2$, and we assume that $\gamma_1$ and $\gamma_2$ are
not curves of the bridge. At each $3$--point $J_l$ exactly one of the three curves
is neither a curve of the bridge nor one of the curves $\gamma_1$, $\gamma_2$,
and we call it the \emph{third curve} at $J_l$. For a unit vector $e$ and
$r\in\R$ we use the coordinates $r'=\langle x-x_0\,\vert\,e\rangle$ and
$z=\langle x-x_0\,\vert\,\mathrm Re\rangle$, and we denote by $H_e(r)$ the line
$\{r'=r\}$.

We say that $(r,t)$ is a \emph{corridor configuration} for the frame $e$ if, at
time $t$, the following conditions hold (see Figure~\ref{fig:corridor}).
\begin{enumerate}[label=(\roman*)]
\item For $i=1,2$, the sub--arc $\gamma_i(r,t)$ of $\gamma_i$ from $Q_i$ to its
first point on $H_e(r)$ ends in the relative interior of $\gamma_i$ and
meets $H_e(r)$ transversally there. These two points are distinct, and in the coordinates $(r',z)$ we write them as $(r,u)$
and $(r,v)$, with $u>v$.
\item The closed curve $Z(r,t)$ formed by $\gamma_1(r,t)$, the bridge,
$\gamma_2(r,t)$ and the segment $S=\{r\}\times[v,u]$ is simple, and
$Z(r,t)\sm S\subseteq\{r'<r\}$.
\item At each $3$--point $J_l$ the third curve points into the exterior of the
domain $D(r,t)$ bounded by $Z(r,t)$.
\end{enumerate}
By the transversality, near the points $(r,u)$ and $(r,v)$ the two curves are
graphs $z=u(r',t)$ and $z=v(r',t)$. Figure~\ref{fig:corridor} shows the
case $m=3$. For the consecutive ends of Lemma~\ref{mA:consec}(a), the
vertices $Q_1,J_2,Q_2$ correspond to $Q',J_*,Q$, respectively.

\begin{lem}\label{prop:area}
The set of the corridor configurations for a fixed frame $e$ is open. On this
set the area $\cA(r,t)=|D(r,t)|$ is of class $C^1$, it is twice continuously
differentiable in $r$, and
\begin{align}
\cA_r&=u-v\,,\label{eq:Ar}\\
\cA_t&=\arctan u_r-\arctan v_r+(m-3)\frac\pi3\,,\label{eq:At}\\
\cA_t&=a\,\cA_{rr}+(m-3)\frac\pi3\,,\qquad
a=\int_0^1\frac{\dd\lambda}{1+\big(v_r+\lambda(u_r-v_r)\big)^2}\,.\label{eq:heatAm}
\end{align}
\end{lem}

\CorridorFigure

\begin{proof}
The conditions defining a corridor configuration are open, because the flow is
smooth up to the $3$--points, the transversality is an open condition, and the
pieces of $Z$ other than the segment stay at positive distance from $H_e(r)$,
except near the two cut points.

Since $Z\sm S\subseteq\{r'<r\}$, the unbounded component of $\R^2\sm Z$ contains
the half--plane $\{r'>r\}$, and near $S$ the domain $D$ coincides with the set
$\{r'<r,\ v(r')<z<u(r')\}$. Moving the cut from $r$ to $r+h$ adds or removes the
strip between the two graphs, hence
\[
\cA(r+h,t)-\cA(r,t)=\int_r^{r+h}(u-v)\,\dd r'\,,
\]
which gives formula~\eqref{eq:Ar} and $\cA_{rr}=u_r-v_r$.

For the time derivative we orient $Z$ counterclockwise, so that $D$ lies on its
left, and we denote by $\tau$ the unit tangent, by $\nu=\mathrm R\tau$
the inner unit normal and by $k$ the signed curvature, so that
$\partial_s\tau=k\nu$. The boundary of $D(r,t)$ moves with the network, except
for the segment $S$, which moves inside the fixed line $H_e(r)$. By the
transport formula, $\cA_t$ is the integral over $Z$ of the normal velocity in
the direction of the outer normal $-\nu$. This normal velocity vanishes on $S$,
and on the rest of $Z$ it is equal to $\langle k\nu\,\vert\,-\nu\rangle=-k$, since the
curves move by curvature. Thus
\[
\cA_t=-\int_{Z\sm S}k\,\dd s\,.
\]
We compute this integral by the theorem of turning tangents. The segment is
traversed upwards, from $(r,v)$ to $(r,u)$, and then the upper curve is followed
towards its $3$--point. Hence the exterior angle of $Z$ at $(r,u)$ is
$\frac\pi2+\arctan u_r$, and the exterior angle at $(r,v)$ is
$\frac\pi2-\arctan v_r$. At each $3$--point $J_l$ the exterior angle is
$\pi/3$: the third curve lies outside $D$, so the interior angle of $D$ at
$J_l$ is the angle $2\pi/3$ between two curves at a $3$--point. Since $Z$ is
a simple, piecewise smooth curve, we get
\[
\int_{Z\sm S}k\,\dd s=2\pi-m\,\frac\pi3-\pi-\arctan u_r+\arctan v_r\,,
\]
and formula~\eqref{eq:At} follows. Finally,
$\arctan u_r-\arctan v_r=a\,(u_r-v_r)$ by the mean value formula, and this
gives equation~\eqref{eq:heatAm}.
\end{proof}

The source term $(m-3)\pi/3$ is nonnegative for $m\geqslant3$, and this is
all that Theorem~\ref{rc:main} uses. The principal eigenvalue gives
strict growth even when this term vanishes.

We now pass to rescaled variables. The following hypothesis describes two curves
which, in a rotating frame, run along the same ray at every late time, with no
other piece of the network between them.

\begin{definizione}[Hypothesis (S)]\label{rc:track}
Let $0<\delta<1<\Lambda$ and $K_0=\{\delta/2\leqslant|\xi|\leqslant\Lambda+1\}$,
and let $\gamma_1$, $\gamma_2$ and the bridge, with $m$ $3$--points, be as above.
We say that hypothesis~(S) holds on $K_0$ if there are $\mathfrak t_1$, a frame angle
$\alpha\in C^1([\mathfrak t_1,+\infty))$ with $\partial_{\mathfrak t}\alpha\to0$ and a function $\eta(\mathfrak t)\to0$
such that, for $\mathfrak t\geqslant\mathfrak t_1$, the following conditions hold in rescaled
variables at time $\mathfrak t$.
\begin{enumerate}[label=(S\arabic*),ref=(S\arabic*)]
\item\label{rc:S1} For $i=1,2$, the set $\gamma_i\cap K_0$ is a single arc
joining the two boundary circles of $K_0$, of the form
$\{x\,\mathbf e(\alpha(\mathfrak t))+w_i(x)\,\mathrm R\mathbf e(\alpha(\mathfrak t))\}$ on an interval of positive $x$, with
$|w_i|+|w_i'|\leqslant\eta(\mathfrak t)$.
\item\label{rc:S2} For $x\in[\delta,\Lambda]$, the open segment of the line
$\{\langle\xi\,\vert\,\mathbf e(\alpha(\mathfrak t))\rangle=x\}$ between its points on the two
arcs of~\ref{rc:S1} contains no point of $\widetilde\SS_{\mathfrak t}$.
\item\label{rc:S3} The bridge lies in $B_{\delta/4}$, and the rescaled end--points lie
outside $B_{2\Lambda+4}$.
\end{enumerate}
\end{definizione}

At time $t<T$ let $\Delta=T-t$ and $\mathfrak t=-\frac12\log\Delta$.
We use the coordinates
\[
r'=\langle x-x_0\,\vert\,\mathbf e(\alpha(\mathfrak t))\rangle\,,\qquad
z=\langle x-x_0\,\vert\,\mathrm R\mathbf e(\alpha(\mathfrak t))\rangle\,,
\]
and we put $y=r/\sqrt{2\Delta}$.

\begin{lem}\label{rc:corridor}
We assume hypothesis~(S) on $K_0$. There is $\mathfrak t_2$ such that for $\mathfrak t\geqslant\mathfrak t_2$
the following properties hold.
\begin{enumerate}[label=(\alph*)]
\item For $i=1,2$, the sub--arc of $\gamma_i$ from $Q_i$ to its first point on
the line $\{r'=\Lambda\sqrt{2\Delta}\}$ is the union of a piece in
$B_{\delta\sqrt{2\Delta}/2}(x_0)$ and of a graph over an interval containing
$[\delta\sqrt{2\Delta},\Lambda\sqrt{2\Delta}]$. These graphs are $z=u(r',t)$ for
$\gamma_1$ and $z=v(r',t)$ for $\gamma_2$, with $u>v$ after exchanging the
labels $1$ and $2$ if necessary; in Theorem~\ref{mA:main}, $\gamma_1$ is already
the upper curve. Moreover the rescaled functions
\[
\widetilde u(y,\mathfrak t)=\frac{u(y\sqrt{2\Delta},t)}{\sqrt{2\Delta}}\,,\qquad
\widetilde v(y,\mathfrak t)=\frac{v(y\sqrt{2\Delta},t)}{\sqrt{2\Delta}}
\]
satisfy $|\widetilde u|+|\widetilde u_y|\leqslant\eta(\mathfrak t)$ and
$|\widetilde v|+|\widetilde v_y|\leqslant\eta(\mathfrak t)$ on $[\delta,\Lambda]$.
\item For $r\in[\delta\sqrt{2\Delta},\Lambda\sqrt{2\Delta}]$, the pair $(r,t)$ is a
corridor configuration for the frame $\mathbf e(\alpha(\mathfrak t))$, and the open
segment between the two cut points contains no point of $\SS_t$.
\item The enclosed area satisfies $0<\cA(r,t)\leqslant2\pi(\Lambda+1)^2\Delta$.
\item The function $\widetilde\cA(y,\mathfrak t)=(2\Delta)^{-1}\cA(y\sqrt{2\Delta},T-\Delta)$ is
continuous on $[\delta,\Lambda]\times[\mathfrak t_2,+\infty)$, of class $C^1$ in $\mathfrak t$ and of
class $C^2$ in $y$, and
\begin{equation}\label{rc:eq}
\widetilde\cA_{\mathfrak t}=a\,\widetilde\cA_{yy}-(y+b)\widetilde\cA_y+2\widetilde\cA+(m-3)\frac\pi3\,,
\qquad b=\partial_{\mathfrak t}\alpha\,\widetilde h\,,\quad\widetilde h=\frac{\widetilde u+\widetilde v}2\,,
\end{equation}
where $a$ is given by equation~\eqref{eq:heatAm}, $1-\eta^2\leqslant a\leqslant1$
and $|b|\leqslant|\partial_{\mathfrak t}\alpha|\,\eta$.
\end{enumerate}
\end{lem}

\begin{proof}
\emph{Proof of (a).} We work in rescaled variables at time $\mathfrak t$. By~\ref{rc:S1},
the parameters of $\gamma_i$ which are mapped into $K_0$ form one interval. The
part of $\gamma_i$ from $Q_i$ to this interval is connected, misses $K_0$ and
contains $Q_i\in B_{\delta/4}$, so it lies in $B_{\delta/2}$. Hence the arc in
$K_0$ starts on the inner circle and ends on the outer one. Along this arc the
coordinate $x$ is strictly monotone, it is at most $\delta/2$ at the inner end
and at least $\Lambda+1-\eta>\Lambda$ at the outer end. So the first point of
$\gamma_i$ on the line $\{x=\Lambda\}$ lies on the arc, and the sub--arc up to
it consists of a piece in $B_{\delta/2}$ and of a graph over an interval
containing $[\delta,\Lambda]$. In physical variables this is the claim, with
$\widetilde u=w_1$ and $\widetilde v=w_2$ on $[\delta,\Lambda]$. Finally, the
difference $\widetilde u(\Lambda,\mathfrak t)-\widetilde v(\Lambda,\mathfrak t)$ depends continuously
on $\mathfrak t$, since $\alpha$ is continuous and the intersections are transversal, and it
never vanishes, since $\gamma_1\cap\gamma_2=\varempty$. So its sign is constant.

\emph{Proof of (b).} We fix $r\in[\delta\sqrt{2\Delta},\Lambda\sqrt{2\Delta}]$ and we work
in physical variables. The sub--arcs $\gamma_i(r,t)$ consist of the pieces in
$B_{\delta\sqrt{2\Delta}/2}(x_0)$ and of the graphs over $r'\leqslant r$, so they meet
the line $\{r'=r\}$ only at their end--points, transversally, and
$Z\sm S\subseteq\{r'<r\}$. The bridge lies in $B_{\delta\sqrt{2\Delta}/4}(x_0)$. All
these pieces belong to an embedded network and meet only at $Q_1$ and $Q_2$,
and the open segment contains no point of $\SS_t$ by~\ref{rc:S2}. Hence $Z$ is a
simple closed curve, and its domain $D$ lies in $B_{(\Lambda+1)\sqrt{2\Delta}}(x_0)$.

It remains to check that the third curves point outside $D$. If the third curve at
$J_l$ pointed into $D$, the closure of the component of the tree minus $J_l$
containing this curve would be a subtree meeting the bridge and the curves
$\gamma_1$, $\gamma_2$ only at $J_l$, since the graph is a tree, and it would
contain an end--point. This end--point lies outside $B_{(2\Lambda+4)\sqrt{2\Delta}}(x_0)$
by~\ref{rc:S3}, hence outside $\overline D$. A path in this subtree from $J_l$
to the end--point would then leave $D$ through the open segment, which is impossible.
So $(r,t)$ is a corridor configuration.

\emph{Proof of (c).} The domain $D$ is a nonempty open subset of
$B_{(\Lambda+1)\sqrt{2\Delta}}(x_0)$.

\emph{Proof of (d).} The frame rotates with time, so we also have to
differentiate the area with respect to the angle of the frame. For $\vartheta'$
close to $\alpha(\mathfrak t)$, let $F(r,t,\vartheta')$ be the area of the domain defined
as in (b) with the frame $\mathbf e(\vartheta')$. By Lemma~\ref{prop:area} and
by the openness of the corridor configurations, the function $F$ is defined near
$(r,t,\alpha(\mathfrak t))$, and $\cA(r,t)=F(r,t,\alpha(\mathfrak t(t)))$. For fixed $\vartheta'$,
Lemma~\ref{prop:area} gives
\[
F_r=u-v\,,\qquad F_{rr}=u_r-v_r\,,\qquad F_t=aF_{rr}+(m-3)\frac\pi3\,.
\]
When $\vartheta'$ varies, the cut line
$\{\langle x-x_0\,\vert\,\mathbf e(\vartheta')\rangle=r\}$ rotates about $x_0$ with unit
angular speed, so its point at height $z$ has normal speed $-z$ in the direction
$\mathbf e(\vartheta')$, which is the outer normal of $D$ along the segment. By
the transport formula,
\[
F_{\vartheta'}=-\int_v^uz\,\dd z=-h\,\cA_r\,,\qquad h=\frac{u+v}2\,.
\]
The corridor conditions are open in $(r,t,\vartheta')$, so $F$ is of class $C^1$
in $(r,t,\vartheta')$. Since $\frac{\dd\mathfrak t}{\dd t}=(2\Delta)^{-1}$, we obtain
\[
\cA_t=a\,\cA_{rr}+(m-3)\frac\pi3-\frac{\partial_{\mathfrak t}\alpha}{2\Delta}\,h\,\cA_r\,.
\]
Finally, from $\cA(r,t)=2\Delta\widetilde\cA(r/\sqrt{2\Delta},\mathfrak t)$ we get
\begin{equation}\label{eq:selfsim}
\cA_t=-2\widetilde\cA+y\widetilde\cA_y+\widetilde\cA_{\mathfrak t}\,,\qquad
\cA_{rr}=\widetilde\cA_{yy}\,,\qquad h\,\cA_r=2\Delta\,\widetilde h\,\widetilde\cA_y\,,
\end{equation}
and equation~\eqref{rc:eq} follows. The regularity of $\widetilde\cA$ follows
from that of $F$. Since $|u_r|=|\widetilde u_y|\leqslant\eta$ and
$|v_r|\leqslant\eta$, we have $a\geqslant(1+\eta^2)^{-1}\geqslant1-\eta^2$, and
$|b|\leqslant|\partial_{\mathfrak t}\alpha|\eta$ because $|\widetilde h|\leqslant\eta$.
\end{proof}

\subsection{A positive Dirichlet mode and the exclusion}\label{v14:exclusion}

For $a=1$ and $b=0$ the operator in equation~\eqref{rc:eq} is
\[
L_0f=f''-yf'+2f=w^{-1}(wf')'+2f\,,\qquad w(y)=e^{-y^2/2}\,.
\]
For $0<\delta<\Lambda$ we denote by $\mu_1(\delta,\Lambda)$ its principal
Dirichlet eigenvalue on the interval $(\delta,\Lambda)$, that is,
\[
\mu_1(\delta,\Lambda)=\sup_{0\neq f\in H^1_0(\delta,\Lambda)}
\frac{\int_\delta^\Lambda(2f^2-f'^2)\,w\,\dd y}{\int_\delta^\Lambda f^2\,w\,\dd y}\,,
\]
and by $\varphi_1$ an eigenfunction, $L_0\varphi_1=\mu_1\varphi_1$. By the
Sturm--Liouville theory, $\varphi_1$ is smooth on $[\delta,\Lambda]$ and it can
be chosen positive on $(\delta,\Lambda)$. For $\delta$ sufficiently small
and $\Lambda$ sufficiently large, $\mu_1>0$, so the principal Dirichlet mode
$e^{\mu_1\mathfrak t}\varphi_1$ grows exponentially in the interior.
Lemma~\ref{rc:profile} modifies its spatial profile near both end--points
to give a growing subsolution for the variable coefficients.

\begin{lem}\label{lem:mu1}
We have $\mu_1(\delta,\Lambda)\leqslant1$, and
$\mu_1(\delta,\Lambda)\to1$ as $\delta\downarrow0$ and
$\Lambda\uparrow+\infty$. In particular $\mu_1(\delta,\Lambda)>0$ for $\delta$
small and $\Lambda$ large.
\end{lem}

\begin{proof}
Let $f\in C^\infty_c((\delta,\Lambda))$ and $g=f/y$. Then $f'=g+yg'$, and an
integration by parts gives
\[
\int2ygg'w\,\dd y=-\int g^2(yw)'\,\dd y=-\int g^2w\,\dd y+\int y^2g^2w\,\dd y\,.
\]
Hence
\[
\int f'^2w\,\dd y=\int y^2g'^2w\,\dd y+\int f^2w\,\dd y\geqslant\int f^2w\,\dd y\,,
\]
and by density $\mu_1\leqslant1$. For the limit, let $\rchi$ be a smooth
function, equal to one on $[0,\frac12]$ and to zero on $[1,+\infty)$, and let
$f(y)=(y-\delta)\rchi(y/\Lambda)$. By dominated convergence, the Rayleigh
quotient of $f$ tends to
\[
\frac{\int_0^{+\infty}(2y^2-1)w\,\dd y}{\int_0^{+\infty} y^2w\,\dd y}
=\frac{2\sqrt{\pi/2}-\sqrt{\pi/2}}{\sqrt{\pi/2}}=1\,.\qedhere
\]
\end{proof}

Since the coefficients $a$ and $b$ in equation~\eqref{rc:eq} are only close to
one and to zero, respectively, we need a profile which vanishes at the end--points
and is a strict subsolution with some margin.

\begin{lem}\label{rc:profile}
Let $\mu_1=\mu_1(\delta,\Lambda)>0$ and $\mu=\mu_1/2$. There are a function
$g\in C^2([\delta,\Lambda])$, positive on $(\delta,\Lambda)$ with
$g(\delta)=g(\Lambda)=0$, and a number $\kappa>0$ such that
\[
(L_0-\mu)g\geqslant\kappa\big(|g'|+|g''|\big)\qquad\text{on }[\delta,\Lambda]\,.
\]
Consequently $a\,g''-(y+b)g'+(2-\mu)g\geqslant0$ on $[\delta,\Lambda]$
whenever $|a-1|\leqslant\kappa$ and $|b|\leqslant\kappa$.
\end{lem}

\begin{proof}
The eigenfunction $\varphi_1$ satisfies $(L_0-\mu)\varphi_1=\frac{\mu_1}2\varphi_1$,
which is positive inside the interval but vanishes at its end--points. We correct
it near the end--points with a nonnegative function $X$. We choose
$\ell\in(0,(\Lambda-\delta)/4)$ with $\Lambda\ell\leqslant\frac14$, and a smooth
function $\rchi$ with $0\leqslant\rchi\leqslant1$, equal to one on
$[\delta,\delta+\ell]$ and to zero on $[\delta+2\ell,\Lambda]$, and we put
\[
X(y)=(y-\delta)^2\rchi(y)+(\Lambda-y)^2\rchi(\delta+\Lambda-y)\,,
\]
where the two terms have disjoint supports. On $[\delta,\delta+\ell]$ we have
\[
(L_0-\mu)(y-\delta)^2=2-2y(y-\delta)+(2-\mu)(y-\delta)^2\geqslant2-2\Lambda\ell\geqslant\frac32\,,
\]
and on $[\Lambda-\ell,\Lambda]$, since $\mu\leqslant\frac12$ by
Lemma~\ref{lem:mu1},
\[
(L_0-\mu)(\Lambda-y)^2=2+2y(\Lambda-y)+(2-\mu)(\Lambda-y)^2\geqslant2\,.
\]
Now let $C_1=\max|(L_0-\mu)X|$, $c_\ell=\min_{[\delta+\ell,\Lambda-\ell]}\varphi_1>0$,
$c_*=\mu_1c_\ell/(4C_1)$ and $g=\varphi_1+c_*X$. We get
\begin{gather*}
(L_0-\mu)g\geqslant\frac32\,c_*\quad\text{on }[\delta,\delta+\ell]\cup[\Lambda-\ell,\Lambda]\,,\\
(L_0-\mu)g\geqslant\frac{\mu_1}2\,c_\ell-c_*C_1=\frac{\mu_1}4\,c_\ell\quad\text{on }[\delta+\ell,\Lambda-\ell]\,.
\end{gather*}
So $(L_0-\mu)g\geqslant m_0=\min\{\frac32c_*,\frac{\mu_1}4c_\ell\}>0$, and we take
$\kappa=m_0/\max_{[\delta,\Lambda]}(|g'|+|g''|)$. The function $g$ is positive on
$(\delta,\Lambda)$ and vanishes at the end--points, since $X\geqslant0$ vanishes at
both of them. Finally,
\[
a\,g''-(y+b)g'+(2-\mu)g=(L_0-\mu)g+(a-1)g''-bg'
\geqslant m_0-\kappa\big(|g''|+|g'|\big)\geqslant0\,.\qedhere
\]
\end{proof}

\begin{Teorema}\label{rc:main}
Let $m\geqslant3$, and let $\gamma_1$ and $\gamma_2$, joined by a bridge with
$m$ $3$--points, satisfy hypothesis~(S) on $K_0$ for some $0<\delta<1<\Lambda$
with $\mu_1(\delta,\Lambda)>0$. This is impossible.
\end{Teorema}

\begin{proof}
Let $g$, $\kappa$ and $\mu=\mu_1/2$ be as in Lemma~\ref{rc:profile}. By
Lemma~\ref{rc:corridor}(d) we can choose $\mathfrak t_3\geqslant\mathfrak t_2$ such that
$\eta^2\leqslant\kappa$ and $|\partial_{\mathfrak t}\alpha|\eta\leqslant\kappa$ for $\mathfrak t\geqslant\mathfrak t_3$,
so that $|a-1|\leqslant\kappa$ and $|b|\leqslant\kappa$ on the set
$[\delta,\Lambda]\times[\mathfrak t_3,+\infty)$. We consider the operator
\[
\mathscr LW=W_{\mathfrak t}-aW_{yy}+(y+b)W_y-2W\,.
\]
By equation~\eqref{rc:eq} we have $\mathscr L\widetilde\cA=(m-3)\pi/3\geqslant0$,
so the rescaled area is a supersolution even for $m=3$, when the source
vanishes.

We compare $\widetilde\cA$ with an exponentially growing subsolution. Let
\[
\eps=\frac{\min_{[\delta,\Lambda]}\widetilde\cA(\cdot,\mathfrak t_3)}{\max g}>0\,,\qquad
\psi(y,\mathfrak t)=\eps e^{\mu(\mathfrak t-\mathfrak t_3)}g(y)\,.
\]
The minimum is positive by Lemma~\ref{rc:corridor}(c),(d) and compactness.
No lower bound uniform in the choice of the initial slice is needed.
By Lemma~\ref{rc:profile},
\[
\mathscr L\psi=-\eps e^{\mu(\mathfrak t-\mathfrak t_3)}\Big[a\,g''-(y+b)g'+(2-\mu)g\Big]\leqslant0\,.
\]
Let $V=e^{-3\mathfrak t}(\widetilde\cA-\psi)$. Then
\[
V_{\mathfrak t}-aV_{yy}+(y+b)V_y+V=e^{-3\mathfrak t}\mathscr L(\widetilde\cA-\psi)\geqslant0
\qquad\text{on }[\delta,\Lambda]\times[\mathfrak t_3,+\infty)\,,
\]
and $V\geqslant0$ at $\mathfrak t=\mathfrak t_3$ and at $y=\delta,\Lambda$, where
$\psi=0<\widetilde\cA$. If $V$ had a negative minimum on
$[\delta,\Lambda]\times[\mathfrak t_3,S]$, this minimum would be attained at a point
$(y_*,\mathfrak t_*)$ with $\delta<y_*<\Lambda$ and $\mathfrak t_3<\mathfrak t_*\leqslant S$, where
$V_{\mathfrak t}\leqslant0$, $V_y=0$ and $V_{yy}\geqslant0$. There the left--hand side would be
at most $V<0$, which is a contradiction. Hence
\[
\widetilde\cA\geqslant\eps e^{\mu(\mathfrak t-\mathfrak t_3)}g\qquad\text{on }[\delta,\Lambda]\times[\mathfrak t_3,+\infty)\,,
\]
and the right--hand side is unbounded as $\mathfrak t\to+\infty$ for every
$y\in(\delta,\Lambda)$, while $\widetilde\cA\leqslant\pi(\Lambda+1)^2$ by
Lemma~\ref{rc:corridor}(c).
\end{proof}

We can now prove the main result of this section.

\begin{Teorema}\label{mA:main}
We assume hypothesis~\ref{hyp:HU} and $x_0\in \Omega$. Let $\mu_{\mathcal C}\in\mathscr K_M$ have
a halfline of multiplicity at least two. Then no rotation of $\mu_{\mathcal C}$
belongs to $\mathscr T$. In particular, no rotation of $\mu_{\mathcal C}$ is a
time slice of a tangent flow at $(x_0,T)$.
\end{Teorema}

\begin{proof}
Suppose, by contradiction, that $\mu_{\mathrm R_\beta\mathcal C}\in\mathscr T$
for some $\beta$. Then property~\ref{mA:R} holds, by Corollary~\ref{mA:T}. Let
$\theta$ be as in Lemma~\ref{mA:slow}. We fix $0<\delta<1<\Lambda$ with
$\mu_1(\delta,\Lambda)>0$ as in Lemma~\ref{lem:mu1}, and apply
Lemma~\ref{mA:sheets} with $r_1=\delta/8$ and $r_2=2\Lambda+4$.
We choose two consecutive graphs along a direction $u_a$ with $N_a\geqslant2$,
and we call the upper and lower curves $\gamma_1$ and $\gamma_2$, respectively.
They are distinct exterior curves of the fixed subtree and both carry the
vector $u_a$ in its hexagonal labeling. By Lemma~\ref{mA:turn}, the bridge
joining their inner end--points has an odd number $m\geqslant3$ of $3$--points.

With $\alpha=\theta+\arg u_a$, we have $\partial_{\mathfrak t}\alpha\to0$. On
$K_0=\{\delta/2\leqslant|\xi|\leqslant\Lambda+1\}$ the two curves have the
single graph arcs required in~\ref{rc:S1} by Lemma~\ref{mA:sheets}. For
$x\in[\delta,\Lambda]$ the segment between them stays in $K_0$ and in a
shrinking neighborhood of their ray. It misses the other directions, and
there is no graph between these two consecutive ones. This is~\ref{rc:S2}.
The bridge lies in $B_{\delta/8}$ and the end--points escape, giving~\ref{rc:S3}.
Theorem~\ref{rc:main} now gives a contradiction.
\end{proof}

With the repeated--ray case excluded, the only possible excess multiplicity
would come from a multiple line.

\begin{corollary}\label{mA:reduction}
We assume hypothesis~\ref{hyp:HU}, and we suppose that a tangent flow at $(x_0,T)$, with
$x_0\in \Omega$, has a point of multiplicity larger than one away from the origin.
Then $\mathscr T\subseteq\mathscr F_N$ for some $N\geqslant2$, and along every
good sequence all the $M$ $3$--points escape to infinity in the rescaled
variables.
\end{corollary}

\begin{proof}
The slice at time $-1/2$ of the tangent flow is an element $\mu$ of
$\mathscr T$, by Corollary~\ref{v14:cones}(b). By Corollary~\ref{mA:T}, either
$\mathscr T\subseteq\mathscr F_N$, or
$\mathscr T\subseteq\mathscr F(\mathcal C)$ with
$\mu_{\mathcal C}\in\mathscr K_M$.

In the second case $\mu=\mu_{\mathrm R_\alpha\mathcal C}$ for some $\alpha$,
and a point of multiplicity larger than one away from the origin lies on a
halfline of multiplicity at least two. This is excluded by
Theorem~\ref{mA:main}.

Hence the first case holds, and $N\geqslant2$, because the elements of
$\mathscr F_0$ and $\mathscr F_1$ have multiplicity at most one. Finally, if
along some good sequence a $3$--point stayed bounded on a subsequence,
Theorem~\ref{mA:class} would give a limit satisfying alternative~(2), which is
not a multiple of a line by Lemma~\ref{mA:finite}. Therefore all the $3$--points
escape.
\end{proof}

\section{Exclusion of static \texorpdfstring{$N$}{N}--fold lines}\label{v14:lines}

Suppose that $\mathscr T\subseteq\mathscr F_N$ with $N\geqslant2$. We use the
frame of Subsection~\ref{v14:frame} for a line of multiplicity $N$. The
clearance argument now excludes $3$--points on every fixed ball in the
rescaled coordinates at all late times. The ordered graphs are therefore
sheets on a full strip across the origin, where we compare their separation.

\subsection{Clearance and sheets across the origin}\label{v14:lframe}

\begin{proposizione}\label{v14:entry}
If $\mathscr T\subseteq\mathscr F_N$ with $N\geqslant2$, then for each $K<+\infty$
the rescaled networks have no $3$--point in $\overline B_K$ at any sufficiently late time.
\end{proposizione}

\begin{proof}
Otherwise, we take a violating sequence of central times and we freeze with the
angles of Lemma~\ref{mA:slow}. The limiting support is a line, so
Lemma~\ref{v2:frozen-clear}(b) applies to $D=\overline B_{\sqrt2 K}$ at
$t'=-1$. Returning to Huisken--rescaled coordinates contradicts the choice
of central times.
\end{proof}

Let $\theta\in C^1([\mathfrak t_1,+\infty))$ be a frame. We use the coordinates
$\xi=\mathrm R_{\theta(\mathfrak t)}(y,z)$ of the rescaled plane. A \emph{sheet} over
$[-Y,Y]$ on a time interval $I$ is a function $w\in C^{2,1}([-Y,Y]\times I)$
such that, for every $\mathfrak t\in I$, the set
$\{\mathrm R_{\theta(\mathfrak t)}(y,w(y,\mathfrak t))\,\,\vert\,\,|y|\leqslant Y\}$ is an arc of
$\widetilde\SS_{\mathfrak t}$ containing no $3$--point and no end--point, and such that these arcs
move with the flow, that is, the map $(y,\mathfrak t)\mapsto\mathrm R_{\theta(\mathfrak t)}(y,w(y,\mathfrak t))$
is a parametrization of a portion of the rescaled flow.

\begin{Teorema}\label{red:sheets}
Suppose that $\mathscr T\subseteq\mathscr F_N$ with $N\geqslant2$ and let $\Lambda\geqslant4$.
In the rotating frame of Lemma~\ref{mA:slow}, for all sufficiently late times
the network on $[-2\Lambda,2\Lambda]\times[-1,1]$ consists of $N$ ordered graphs
$z=u_1>\dots>u_N$ over $[-2\Lambda,2\Lambda]$. For some function
$\eta_S(\mathfrak t)\to0$ we have
\[
 |u_i(y,\mathfrak t)|+|\partial_yu_i(y,\mathfrak t)|\leqslant\eta_S(\mathfrak t)
 \qquad (|y|\leqslant2\Lambda,\ i=1,\dots,N)\,.
\]
Each graph is a sheet over $[-2\Lambda+1,2\Lambda-1]$.
\end{Teorema}

\begin{proof}
We freeze along any sequence $\mathfrak s_j\to+\infty$ with angles
$\theta(\mathfrak s_j)$, taking the limiting line to be horizontal.
Let $P=[-5\Lambda,5\Lambda]\times[-2,2]$. At frozen time
$t'\in[-3,-1/2]$ the map from Huisken--rescaled coordinates to frozen
coordinates is a rotation followed by dilation by
$\lambda=\sqrt{-2t'}\in[1,\sqrt6]$. The inverse images of $P$ stay in
a fixed ball, so for large $j$ the rectangle contains no $3$--point by
Proposition~\ref{v14:entry}, and the fixed end--points have escaped.
The network in $P$ lies in a horizontal strip of width $o(1)$ by
Lemma~\ref{v2:frozen-clear}(a).

We choose the good slices $a_j,b_j$ of Subsection~\ref{v2:clearance}
and pass to subsequences at both times. Fix a dyadic $R$ with
$2R>\sqrt{25\Lambda^2+4}$. At either time the inverse image of $P$ lies
in $B_{2R}$. In Huisken--rescaled coordinates, Theorem~\ref{mA:class}(1)
gives $J=\varempty$, so $A_j=\varempty$ in the notation of
Proposition~\ref{iso:compact}(g),(h). Thus the $N$ disjoint arcs
$\beta_n^{j,R}$ cover the network in $B_{2R}$. By the convergence on the
full arclength intervals in part~(g), whose affine identifications with
$[-4R,4R]$ tend uniformly to the identity, we have
\[
 |\beta_n^{j,R}(s)|\geqslant |s|-o(1)\geqslant 3R-o(1)>2R
 \qquad\text{for } |s|\geqslant3R\,.
\]
Consequently neither tail can return to the inverse image of $P$.

On $[-3R,3R]$ part~(g) gives $C^1$ convergence to $s\mapsto s v_n$.
In frozen coordinates these central portions cross a fixed neighborhood
of the origin inside the horizontal strip of width $o(1)$. Their limiting
directions are therefore horizontal up to reversal.
After orienting each arc to the right, its frozen parametrization therefore
differs from $s\mapsto(\lambda s,0)$ by $o(1)$ in $C^1$. Its horizontal
coordinate is strictly increasing and covers $[-5\Lambda,5\Lambda]$,
since $3\lambda R>5\Lambda$. The height and slope are $o(1)$. This gives
exactly $N$ graphs in $P$ at each of the two times.

The frozen flow is smooth on a neighborhood of $[a_j,b_j]$. We apply
Lemma~\ref{vnew:graphs} in $P$, taking the compact longitudinal interval
$[-2\sqrt2\,\Lambda,2\sqrt2\,\Lambda]$. At $t'=-1$ the rotation is that of
the chosen frame. Returning to Huisken--rescaled coordinates divides
lengths by $\sqrt2$ and preserves slopes. The graphs have height $o(1)$,
so all $N$ lie in the required strip $|z|\leqslant1$, whose portion over
$[-2\Lambda,2\Lambda]$ comes from inside $P$. Since every sequence admits
such a subsequence, the graph count holds at all sufficiently late times
and the maximum of $|u_i|+|\partial_yu_i|$ over all graphs and their common
interval tends to zero. We take this maximum as $\eta_S(\mathfrak t)$.
Transversality and the smoothness of the frame give smooth dependence on
time on the smaller interval by the implicit function theorem. Ordering
the disjoint graphs identifies the sheets on overlapping time intervals.
\end{proof}

\begin{lem}\label{red:curv}
In the situation of Theorem~\ref{red:sheets} there are $C_*$ and $\mathfrak t'_S$ such that
$|\partial_y^2u_n(y,\mathfrak t)|\leqslant C_*$ for $|y|\leqslant\Lambda$, $\mathfrak t\geqslant\mathfrak t'_S$
and $n=1,\dots,N$.
\end{lem}

\begin{proof}
We fix $\mathfrak t$, we put $\Delta=e^{-2\mathfrak t}$ and $t=t(\mathfrak t)$, and we use the fixed physical
coordinates $r=\langle x-x_0\,\vert\,\mathbf e\rangle$ and
$z=\langle x-x_0\,\vert\,\mathrm R\mathbf e\rangle$, with
$\mathbf e=\mathrm R_{\theta(\mathfrak t)}(1,0)$. For $\mathfrak s\in[\mathfrak t-\frac12\log\frac54,\mathfrak t]$, that is,
for the physical times $\sigma\in[t-\frac\Delta4,t]$, the sheet $u_n(\cdot,\mathfrak s)$ is a
graph over $[-2\Lambda+1,2\Lambda-1]$ with slope at most $\eta_S(\mathfrak s)$ in the
frame of $\mathfrak s$, and $|\theta(\mathfrak s)-\theta(\mathfrak t)|\leqslant\vartheta(\mathfrak t)$. Rewritten
in the frame of $\mathfrak t$, it is a graph over $[-2\Lambda+2,2\Lambda-2]$ with slope at
most $2(\eta_S(\mathfrak s)+\vartheta(\mathfrak t))\leqslant1$, for $\mathfrak t$ large. Since
$\sqrt2\,e^{-\mathfrak s}\geqslant\sqrt{2\Delta}$ and $2\Lambda-2\geqslant\Lambda+1$, the
corresponding physical arcs form the graph $z=U(r,\sigma)$ of a smooth solution
of the equation $U_{\sigma}=U_{rr}/(1+U_r^2)$ on
$[-(\Lambda+1)\sqrt{2\Delta},(\Lambda+1)\sqrt{2\Delta}]\times[t-\frac\Delta4,t]$, with
$|U_r|\leqslant1$. Smoothness in $(r,\sigma)$ follows from Theorem~\ref{red:sheets}
and transversality in the fixed frame.

The angle $\phi=\arctan U_r$ solves the uniformly parabolic equation
$\phi_{\sigma}=\cos^2\phi\,\phi_{rr}$, with $|\phi|\leqslant\frac\pi4$. The interior
estimate of Ecker and Huisken~\cite{eckhui2}, or the standard interior
estimates for this equation, applied on the parabolic box of radius
$\varrho=\sqrt\Delta/2$ centered at $(y\sqrt{2\Delta},t)$ with $|y|\leqslant\Lambda$, gives
$|k|\leqslant C/\varrho$ at the top center $(y\sqrt{2\Delta},t)$, with an absolute
constant $C$. Hence
$|U_{rr}|=|k|(1+U_r^2)^{3/2}\leqslant2^{3/2}\cdot2C/\sqrt\Delta$, and the conclusion
follows from the identity $\partial_y^2u_n(y,\mathfrak t)=\sqrt{2\Delta}\,U_{rr}(y\sqrt{2\Delta},t)$.
\end{proof}

\subsection{The two--sheet barrier}\label{v14:lsheets}

\begin{lem}\label{red:grapheq}
A sheet satisfies
\begin{equation}\label{red:wgraph}
w_{\mathfrak t}=\frac{w_{yy}}{1+w_y^2}+(w-yw_y)-\partial_{\mathfrak t}\theta\,(y+ww_y)\,.
\end{equation}
If $u>v$ are two sheets on $I$ and $h=u-v$, then
\begin{equation}\label{red:heq}
h_{\mathfrak t}=a\,h_{yy}+\Big(b-y-\partial_{\mathfrak t}\theta\,u\Big)h_y+\Big(1-\partial_{\mathfrak t}\theta\,v_y\Big)h\,,\qquad
a=\frac1{1+u_y^2}\,,\quad b=-\frac{v_{yy}(u_y+v_y)}{(1+u_y^2)(1+v_y^2)}\,.
\end{equation}
\end{lem}

\begin{proof}
In a fixed frame the rescaled flow moves with normal velocity
$\widetilde k+\langle\xi\,\vert\,\nu\rangle$. In the rotating coordinates
$X=\mathrm R_{-\theta(\mathfrak t)}\xi$, a point which is fixed in the rescaled plane moves
with velocity $-\partial_{\mathfrak t}\theta\,\mathrm RX$, and the rotations preserve the
curvature and the inner products. For the graph $X=(y,w(y))$, with
$\nu=(-w_y,1)/\sqrt{1+w_y^2}$, we have
\[
\widetilde k=\frac{w_{yy}}{(1+w_y^2)^{3/2}}\,,\qquad
\langle X\,\vert\,\nu\rangle=\frac{w-yw_y}{(1+w_y^2)^{1/2}}\,,\qquad
\langle\mathrm RX\,\vert\,\nu\rangle=\frac{y+ww_y}{(1+w_y^2)^{1/2}}\,,
\]
and the vertical velocity of a graph is $\sqrt{1+w_y^2}$ times its normal
velocity. This gives equation~\eqref{red:wgraph}. Subtracting
equation~\eqref{red:wgraph} for $v$ from the same equation for $u$, and using
\begin{gather*}
\frac{u_{yy}}{1+u_y^2}-\frac{v_{yy}}{1+v_y^2}=a\,h_{yy}+v_{yy}\frac{v_y^2-u_y^2}{(1+u_y^2)(1+v_y^2)}=a\,h_{yy}+b\,h_y\,,\\
uu_y-vv_y=u\,h_y+v_y\,h\,,
\end{gather*}
we obtain equation~\eqref{red:heq}.
\end{proof}

For a multiple line the interval crosses the origin and we compare the
separation $h$ directly. The limiting operator is $f''-yf'+f$. On a wide
enough symmetric interval a cosine gives a growing subsolution of
equation~\eqref{red:heq} under the following bounds on the drift and
the zeroth--order term.

\begin{Teorema}\label{red:two}
Let $Y\geqslant4$, $\mathfrak t_1\in\R$ and $\theta\in C^1([\mathfrak t_1,+\infty))$, and let $u>v$ be
two sheets over $[-Y,Y]$ on $[\mathfrak t_1,+\infty)$. We suppose that on
$\Pi=[-Y,Y]\times[\mathfrak t_1,+\infty)$
\begin{equation}\label{red:twohyp}
\sup_\Pi\big(|b|+|\partial_{\mathfrak t}\theta|\,|u|\big)\leqslant\frac14\,,\qquad
\sup_\Pi|\partial_{\mathfrak t}\theta\,v_y|\leqslant\frac1{100}\,,
\end{equation}
with $b$ as in equation~\eqref{red:heq}. Then $h=u-v$ satisfies
\[
h(y,\mathfrak t)\geqslant\Big(\min_{[-Y,Y]}h(\cdot,\mathfrak t_1)\Big)\,e^{(\mathfrak t-\mathfrak t_1)/2}\cos\frac{\pi y}{2Y}
\qquad\text{on }\Pi\,.
\]
In particular $h$ is unbounded on $\Pi$.
\end{Teorema}

\begin{proof}
We put $\kappa=\pi/(2Y)\leqslant\pi/8$, $g(y)=\cos\kappa y$,
$\eps=\min h(\cdot,\mathfrak t_1)>0$ and $\psi=\eps e^{(\mathfrak t-\mathfrak t_1)/2}g$. We write
equation~\eqref{red:heq} as $\mathcal Ph=0$, where
\[
\mathcal Pf=f_{\mathfrak t}-af_{yy}-\beta f_y-cf\,,\qquad
\beta=b-y-\partial_{\mathfrak t}\theta\,u\,,\quad c=1-\partial_{\mathfrak t}\theta\,v_y\,.
\]
We first show that $\psi$ is a subsolution. Since $\psi_{yy}=-\kappa^2\psi$ and
$\psi_y=-\eps e^{(\mathfrak t-\mathfrak t_1)/2}\kappa\sin\kappa y$, we have
\[
\frac{\mathcal P\psi}{\eps e^{(\mathfrak t-\mathfrak t_1)/2}}=\Big(\frac12+a\kappa^2-c\Big)g+(b-\partial_{\mathfrak t}\theta\,u)\,\kappa\sin\kappa y-\kappa\,y\sin\kappa y\,.
\]
We have $0<a\leqslant1$, $\kappa^2\leqslant\pi^2/64<0.155$ and $c\geqslant0.99$,
so the first term is at most $-0.335\,g$. The function $y\sin\kappa y$ is
nonnegative on $[-Y,Y]$, and $|b-\partial_{\mathfrak t}\theta\,u|\leqslant\frac14$. Where
$|y|\geqslant\frac12$, the last two terms add up to at most
$\kappa|\sin\kappa y|(\frac14-|y|)\leqslant0$. Where $|y|<\frac12$, they
are at most $\frac14\kappa^2|y|<0.02$, while $g\geqslant\cos\frac\kappa2>0.98$, so
that the first term is below $-0.328$. Hence $\mathcal P\psi\leqslant0$ on $\Pi$.

Now let $V=h-\psi$ and $W=e^{-2\mathfrak t}V$. Then $\mathcal PV\geqslant0$, and
\[
W_{\mathfrak t}-aW_{yy}-\beta W_y+(2-c)W=e^{-2\mathfrak t}\mathcal PV\geqslant0\,,
\]
with $2-c\geqslant0.99$. Fix $S>\mathfrak t_1$ and put
$\Pi_S=[-Y,Y]\times[\mathfrak t_1,S]$. At $\mathfrak t=\mathfrak t_1$ we have
$\psi\leqslant\eps\leqslant h$, and at $y=\pm Y$ we have $\psi=0<h$.
Thus $W\geqslant0$ on the parabolic boundary. A negative minimum on
$\Pi_S$ would occur at $|y|<Y$ and $\mathfrak t_1<\mathfrak t\leqslant S$.
There $W_y=0$, $W_{yy}\geqslant0$ and $W_{\mathfrak t}\leqslant0$, using the
left derivative if $\mathfrak t=S$. The left--hand side would then be
at most $(2-c)W<0$, a contradiction. Hence $W\geqslant0$ on every $\Pi_S$,
and the lower bound for $h$ tends to infinity at $y=0$.
\end{proof}

\begin{Teorema}\label{mB:noL}
We assume hypothesis~\ref{hyp:HU} and let $x_0\in\Omega$. Then
$\mathscr T\not\subseteq\mathscr F_N$ for every $N\geqslant2$.
\end{Teorema}

\begin{proof}
If $\mathscr T\subseteq\mathscr F_N$ with $N\geqslant2$, we take $\Lambda=8$.
By Theorem~\ref{red:sheets} and Lemma~\ref{red:curv}, the functions $u=u_1$ and
$v=u_2$ are sheets over $[-4,4]$ on $[\mathfrak t_1,+\infty)$ for $\mathfrak t_1$ large, with
$|u|+|u_y|+|v|+|v_y|\leqslant2\eta_S\to0$ and $|v_{yy}|\leqslant C_*$. Thus
$|b|\leqslant2C_*\eta_S$, $|\partial_{\mathfrak t}\theta||u|\to0$ and $|\partial_{\mathfrak t}\theta\,v_y|\to0$, and
inequalities~\eqref{red:twohyp} hold on $[-4,4]\times[\mathfrak t_1,+\infty)$ after
increasing $\mathfrak t_1$. Theorem~\ref{red:two} with $Y=4$ says that $u-v$ is unbounded,
whereas $0<u-v\leqslant2\eta_S$.
\end{proof}

\section{Interior and boundary multiplicity one and the curvature bound}\label{v14:proofs}

\begin{proof}[Proof of Theorem~\ref{v14:thmA}]
Let $(\mu_t)_{t<0}$ be a tangent flow at $(x_0,T)$. By
Corollary~\ref{v14:cones} it is static, with $\mu_t=\mu_{-1/2}=\mu\in\mathscr T$
for all $t<0$. If $\mathscr T\subseteq\mathscr F_N$ as in
Corollary~\ref{mA:T}, Theorem~\ref{mB:noL} gives $N\in\{0,1\}$, so $\mu$
is zero or the length measure of a line. Otherwise, Corollary~\ref{mA:T}
and Theorem~\ref{mA:class}(2) give a single cluster $\mathcal K$ with $n$
$3$--points and
\[
\mu=\sum_{(i,e)\ \text{end of }\mathcal K}\HH^1\llcorner\R_+\tau^{\rm out}_{i,e}\,.
\]
The $n+2$ vectors $\tau^{\rm out}_{i,e}$ are the exterior directions of
a hexagonal labeling of $\mathcal K$ by Lemma~\ref{mA:hex}(b). They are
pairwise distinct by Theorem~\ref{mA:main}. Corollary~\ref{mA:cherry}
therefore gives $n=1$ for the standard triod or $n=2$ for the standard
cross, in both cases with multiplicity one on every ray.
\end{proof}

For the fixed end--points we reflect the flow. In the reflected flow the end--point
becomes an interior point of a curve, and the two halves of the doubled network
meet only there, by the strict convexity of the domain.

The symmetrized networks also appear at the end of~\cite[Section~8.2]{mannovplusch}, and
the even derivatives of the curvature vanish at a fixed end--point
by~\cite[Lemma~4.6]{mannovplusch}.

\begin{lem}\label{mE:disc}
We assume~\textup{(H$_\Omega$)} with $\Omega$ strictly convex, we let $P$ be an end--point
and $e_P$ the curve ending at $P$, and we put $R_P(x)=2P-x$. Let $t_0\in(0,T)$. Then
the networks $\mathcal G_t=\SS_t\cup R_P\SS_t$, $t_0\leqslant t<T$, after suppressing
the vertex $P$ of order two, form a curvature flow satisfying
hypothesis~\textup{(H$_{\Omega'}$)} for a bounded Jordan domain $\Omega'$ containing $P$,
with $2M$ $3$--points and $2M+2$ end--points. We call $e_P\cup R_Pe_P$ the
\emph{joined curve} of $\mathcal G_t$.
\end{lem}

\begin{proof}
\emph{Step 1: the two halves meet only at $P$.} Let $\nu$ be the unit vector
bisecting the tangent cone of $\overline \Omega$ at $P$, a closed sector of opening in
$(0,\pi]$, and let $L=P+\R\,\mathrm R\nu$. Then $L$ is a support line of $\Omega$ at $P$,
and near $P$ the boundary $\partial \Omega$ is the graph
$\big\{P+x\,\mathrm R\nu+f(x)\nu\big\}$ of a convex function $f\geqslant0$ with $f(0)=0$,
defined on a neighborhood of $0$. By the strict convexity, the set
$\overline \Omega\sm\{P\}$ lies in the open half--plane
$\{\langle x-P\,\vert\,\nu\rangle>0\}$, and $R_P\overline \Omega\sm\{P\}$ in the other one. Hence
$\overline \Omega\cap R_P\overline \Omega=\{P\}$ and $\SS_t\cap R_P\SS_t=\{P\}$.

\emph{Step 2: the joined curve is smooth and moves by curvature.} Let
$\gamma(\cdot,t)$ be the arclength parametrization of $e_P$ starting at $P$. By
\cite[Lemma~4.6]{mannovplusch}, we have $\partial_s^{2j}k(P,t)=0$ for all $j\geqslant0$ and
$t>0$, so all the even derivatives of $\gamma-P$ with respect to $s$ vanish at
$s=0$. Hence the curve obtained by gluing $\gamma(s,t)$, $s\geqslant0$, with
$2P-\gamma(-s,t)$, $s<0$, is of class $C^\infty$, and for the same reason the glued
map is of class $C^\infty$ in $(x,t)$ for $t>0$, in the normalized arclength
$x=s/\HH^1(e_P)$. Since $R_P$ is an isometry preserving the orientation, the
joined curve moves by curvature, as in the reflection argument at the end of
\cite[Section~8.2]{mannovplusch}. Away from $P$, the networks $\SS_t$ and $R_P\SS_t$ are
disjoint regular networks moving by curvature. Hence $\mathcal G_t$ is an
embedded regular curvature flow of a tree with $2M$ $3$--points and
$2(M+2)-2$ end--points, all fixed. It is smooth up to its initial time $t_0>0$;
we start at a positive time because no compatibility conditions of higher order
are assumed at time $0$.

\emph{Step 3: the domain.} Let $\delta>0$ be smaller than the distance of $P$ from
the other end--points. Since $f$ is convex with $f(0)=0$, we have
$xf'(x)\geqslant f(x)\geqslant0$ wherever $f$ is differentiable, so that $x^2+f(x)^2$
is strictly increasing in $|x|$ on each side of $0$. Hence, for $\eps\in(0,\delta)$
small, the set $\partial \Omega\cap B_\eps(P)$ is a single arc through $P$, and
$\partial B_\eps(P)\cap\overline \Omega$ is a single arc with end--points on $\partial \Omega$;
the same holds for $R_P\Omega$. Therefore $\Omega'=\Omega\cup R_P\Omega\cup B_\eps(P)$ is a bounded
Jordan domain, whose boundary is formed by the arcs $\partial \Omega\sm B_\eps(P)$ and
$R_P(\partial \Omega\sm B_\eps(P))$ and by the two arcs of $\partial B_\eps(P)$ outside
$\overline \Omega\cup R_P\overline \Omega$. Then
$\mathcal G_t\subseteq\overline \Omega\cup R_P\overline \Omega\subseteq\overline{\Omega'}$. Every point of
$\mathcal G_t\cap\partial \Omega'$ lies on $\partial \Omega\cup R_P\partial \Omega$ outside
$B_\eps(P)$, hence it is an end--point different from $P$. Indeed, the arcs of
$\partial B_\eps(P)$ in $\partial \Omega'$ meet $\overline \Omega\cup R_P\overline \Omega$ only at
their ends, which are points of $\partial \Omega\cup R_P\partial \Omega$ in
$B_\delta(P)\sm\{P\}$, and therefore not on $\mathcal G_t$. Thus
$\mathcal G_t\cap\partial \Omega'$ is the set of the $2M+2$ end--points, and $P\in \Omega'$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{v14:corB}]
\emph{Step 1: a sector containing the flow.} Let $L$ be a support line of $\Omega$ at
$P$. By the strict convexity, the set $\overline \Omega\sm\{P\}$ lies in one of the two
open half--planes bounded by $L$. Hence the directions $(x-P)/|x-P|$ of the points
$x\in\SS_0\sm\{P\}$ lie in an open half--circle, and as $x\to P$ they converge to the
unit tangent at $P$ of the curve ending at $P$. The closure $\Sigma$ of the set of
these directions therefore contains at most one of the two end--points of the
half--circle, so that it is contained in a closed arc of length smaller than
$\pi$. Let $S$ be the closed convex sector with vertex $0$ spanned by this arc.
Then $\SS_0-P\subseteq S$ and $S\cap(-S)=\{0\}$.

The networks $\SS_t$ are contained in the convex hull of $\SS_0$. Indeed, let $v$
be a unit vector. On every curve the function $u=\langle\gamma^e\,\vert\,v\rangle$ satisfies
the equation $\partial_tu=\partial_s^2u+\lambda\,\partial_su$, and it is constant at
the end--points, which are fixed. At a $3$--point the derivatives of $u$ along the
three curves, in the directions pointing into the curves, are the scalar products
of $v$ with three unit vectors with zero sum; they do not all vanish, so that one
of them is positive, and the maximum of $u$ on $\SS_t$ is not attained at a
$3$--point. By the maximum principle, the maximum of $u$ on $\SS_t$ is not larger
than its maximum on $\SS_0$. Since $S$ is closed and convex, it follows that
\[
\SS_t-P\subseteq S\qquad\text{for every $t\in[0,T)$}\,.
\]

\emph{Step 2: the doubled flow.} Let $(\mu_t)_{t<0}$ be a tangent flow at
$(P,T)$, along a sequence $\lambda_k\downarrow0$. We consider the doubled flow
$\mathcal G_t=\SS_t\cup R_P\SS_t$ of Lemma~\ref{mE:disc}, for which $P$ is an
interior point of the domain $\Omega'$. Since $\SS_t$ and $R_P\SS_t$ meet only at $P$,
the length measure of $\lambda_k^{-1}(\mathcal G_t-P)$ is the sum of the length
measure of $\lambda_k^{-1}(\SS_t-P)$ and of its image under the map $x\mapsto-x$.
Hence, along the same sequence, the doubled flow has at $(P,T)$ the tangent flow
\[
\nu_t=\mu_t+(-\mathrm{id})_\#\mu_t\,,\qquad t<0\,.
\]
By Theorem~\ref{v14:thmA}, applied to the doubled flow, either $\nu_t=0$ for every
$t$, or $\nu_t$ does not depend on $t$ and it is the length measure, with
multiplicity one, of a cone $\mathcal C$ formed by halflines from the origin.

\emph{Step 3: conclusion.} By Step~1 the measure $\mu_t$ is supported in $S$ and
the measure $(-\mathrm{id})_\#\mu_t$ in $-S$, and these two sets meet only at the
origin, which has measure zero for $\nu_t$. To justify the restriction in
weak limits, we first work outside $B_\delta(0)$: there smooth cutoff functions
separate $S$ from $-S$, including rays on $\partial S$, since the two sectors
have positive angular separation. Then we let $\delta\downarrow0$; the uniform
length--ratio bound gives mass $O(\delta)$ in that ball. Hence
$\mu_t=\nu_t\llcorner S$ for every $t<0$. Moreover the support of $\nu_t$ is contained in $S\cup(-S)$. A halfline
of $\mathcal C$ without its end--point is connected, and it is contained in the
union of the two disjoint closed subsets $S\sm\{0\}$ and $(-S)\sm\{0\}$ of
$\R^2\sm\{0\}$; hence every halfline of $\mathcal C$ lies either in $S$ or in
$-S$. Therefore $\mu_t$ is the length measure, with multiplicity one, of the cone
formed by the halflines of $\mathcal C$ contained in $S$.

\emph{Step 4: the nonzero boundary classification.}
First, the tangent flow is not zero. Let $\delta>0$ be the distance of $P$ from
the other end--points. For $t<T$ the network $\SS_t$ is connected and it contains $P$
and the other end--points, hence for every $r<\delta$ it contains an arc joining $P$
to $\partial B_r(P)$, and $\HH^1(\SS_t\cap\overline B_r(P))\geqslant r$. After the
rescaling, the measures converging to $\mu_t$ give mass at least one to the closed
unit ball, and so does $\mu_t$.

Next, in the notation above, the measure $\nu_t$ is invariant
under the map $x\mapsto-x$, so that the cone $\mathcal C$ is not a triod. If
$\mathcal C$ is a line, then $\mu_t$ is the length measure of a halfline. Let now
$\mathcal C$ be a standard cross; then two of its halflines lie in $S$ and the
other two in $-S$. Since a standard cross is not a multiple of a line, by Corollary~\ref{mA:T},
applied to the doubled flow with $x_0=P$, the measure $\nu_t$ is the limit along
a good sequence for which
alternative~(2) of Theorem~\ref{mA:class} holds, with a cluster $J$ of two
$3$--points and four ends. The remaining two curve--ends of these $3$--points belong
to a curve which joins them, by Proposition~\ref{iso:compact}(b). The rescaled
doubled networks are invariant under the map $x\mapsto-x$, which fixes no
$3$--point, since the only fixed point of $R_P$ is $P$. Hence it exchanges the two
$3$--points of $J$, one of which, say $Q$, is a $3$--point of $\SS_t$, and the curve
joining them joins $\SS_t$ to $R_P\SS_t$, so that it is the joined curve
$e_P\cup R_Pe_P$. Thus $Q$ is the $3$--point of $e_P$, and the two ends of $J$ at
$Q$ are the other two curves $e$ and $e'$ of $\SS_t$ at $Q$. By
Proposition~\ref{iso:compact}(c) and Lemma~\ref{iso:origin}, their rescalings
converge locally in $C^1$ to the halflines $\R_+\tau^{\rm out}_{Q,e}$ and
$\R_+\tau^{\rm out}_{Q,e'}$, which are contained in $S$ by Step~1; hence these are the two halflines of the cone of $\mu_t$. By
Proposition~\ref{iso:compact}(e) the three vectors $\tau^{\rm out}$ at $Q$ have
zero sum, so that these two halflines make the angle $2\pi/3$.

The same argument applies to the limits of the rescaled networks
$\widetilde\SS_{\mathfrak t}$ with $x_0=P$: whenever the rescaled doubled networks converge
along a sequence $\mathfrak t_k\to+\infty$, the rescaled networks $\widetilde\SS_{\mathfrak t_k}$
converge to the restriction of the limit to $S$.
\end{proof}

\begin{oss}\label{v14:leafcone}
In the two--halfline case of Corollary~\ref{v14:corB} the rescaled length of the curve $e_P$ tends to zero along
the good sequence, by Theorem~\ref{mA:class}(2), so that
$\liminf_{t\to T}\HH^1(e_P)=0$. In particular, if the length of $e_P$ is bounded
from below, every tangent flow at $(P,T)$ is a halfline.
\end{oss}

\begin{proof}[Proof of Corollary~\ref{v18:curvature}]
If the smooth flow extends past $T$, compactness of the parameter and time
intervals gives the curvature bound on $[0,T]$. We may therefore assume that
$T$ is its finite maximal smooth existence time, as required by the cited
curvature theorem.
Theorem~\ref{v14:thmA} establishes that all nonzero tangent flows
at the points of $\Omega$ have multiplicity one, while Corollary~\ref{v14:corB} gives the corresponding
conclusion at the fixed end--points. At the points of $\partial \Omega$ which are not
end--points all the tangent flows are zero. Indeed, by the strict convexity such a
point does not belong to the convex hull of $\SS_0$, which is compact, and the
networks $\SS_t$ are contained in this convex hull, as we saw in the proof of
Corollary~\ref{v14:corB}.

To check the hypothesis M1 of~\cite[Open Problem~10.1]{mannovplusch},
recall that the parabolic limits in~\cite[Proposition~8.17]{mannovplusch}
are limits as Radon measures at every negative time, with the canonical
measures counting multiplicities. Their slices at time $-1/2$ give exactly
the blow--up limit shrinkers from Huisken's rescaling procedure
by~\cite[Remark~8.22]{mannovplusch}. Thus Corollary~\ref{v14:cones} and
Theorem~\ref{v14:thmA} give M1 at interior points. At a fixed end--point
the argument of~\cite{mannovplusch} uses M1 for the doubled flow
(see~\cite[Remark~14.12]{mannovplusch}), to which Theorem~\ref{v14:thmA}
applies by Lemma~\ref{mE:disc}. Hence~\cite[Corollary~10.25]{mannovplusch}
gives the uniform curvature bound (see also~\cite[Theorem~1.1]{mannovplu2}).
This argument uses only fixed centers. We deduce the stronger assertion
SM1 of~\cite[Open Problem~10.2]{mannovplusch} from the curvature bound
in the proof of Corollary~\ref{smone:first}.
\end{proof}

\section{The incoming trace and the strong multiplicity--one conjecture}\label{v15:restart1}

Let $\Omega$ be smooth, bounded and strictly convex. Corollary~\ref{v18:curvature}
bounds the curvature up to the finite terminal time $T$. We first identify the
labeled limit of the incoming flow, including the incidences of the surviving
curves. We then classify spatial rescalings of individual incoming slices.
When no boundary curve collapses, we establish further regularity of the
trace and compute the limiting length derivative of each collapsing curve.
In this section $t$ denotes physical time unless a rescaling is specified.

\subsection{The labeled incoming trace}\label{v2:incoming}

For a standard cross $C$, the \emph{wide pairing} $\mathrm W(C)$ groups the
four halflines into the two consecutive pairs that span angles $2\pi/3$.

\begin{proposizione}\label{v15:sing}
Assume the hypotheses of Corollary~\ref{v18:curvature}. We give each curve a fixed
orientation and its parametrization $\gamma^e(\cdot,t):[0,1]\to\R^2$
proportional to arclength. As $t\uparrow T$, each map converges in
$C^1([0,1])$ either to a regular map with Lipschitz unit tangent or to a
constant map. We call a curve in the second case \emph{collapsing}.
Contracting all collapsing curves gives an embedded tree $\SS_T$ with the
surviving curves and their labels. The sets $\SS_t$ converge to $\SS_T$ in
Hausdorff distance, and their length measures converge weakly to the length
measure of $\SS_T$. The intersection $\SS_T\cap\partial\Omega$ consists of
the original fixed end--points.

At a point $y\in\Omega$ to which a curve collapses, the following properties
hold.
\begin{enumerate}[label=(\alph*)]
\item Exactly one curve collapses at $y$.
\item The trace $\SS_T$ has at $y$ a $4$--point. Its incident arcs
have outward unit tangents at $y$ given by the four halflines of a standard
cross $C_y$ with vertex $0$.
\item The unique tangent flow of $\SS_t$ at $(y,T)$ is the static flow
$\mu_t=\HH^1\llcorner C_y$, $t<0$.
\item At each of the two collapsing $3$--points, the other two incident
curve--ends give the two arms of a pair of $\mathrm W(C_y)$.
\end{enumerate}
The other interior vertices of $\SS_T$ are $3$--points satisfying the
Herring condition. At a fixed end--point $P$, either its curve survives
and $P$ remains an end--point, or
exactly that curve collapses and the trace has two incident arms at $P$ whose
outward unit tangents form an angle $2\pi/3$.
\end{proposizione}

\begin{proof}
For the trace at a maximal smooth existence time, see
\cite[Proposition~10.11 and Corollary~10.13]{mannovplusch}. We give a
direct argument for any finite terminal time, keeping track of the
orientations and the distances of labeled points from their limits.

\emph{Convergence in normalized arclength.}
Let $\kappa$ bound the curvature as in Corollary~\ref{v18:curvature}.
The total length is at most its initial value $L_0$ by~\eqref{qn:local}
with a test function equal to one near $\overline\Omega$.
At a $3$--point moving with velocity $v$, the left unit normals
$\nu^1,\nu^2$ of two curves oriented away from the junction satisfy $\langle v\,\vert\,\nu^i\rangle=k^i$ and make an angle $2\pi/3$.
Thus
\[
 |v|^2=\frac43\big((k^1)^2+(k^2)^2+k^1k^2\big)\leqslant4\kappa^2\,.
\]
The fixed end--points have velocity zero. On each oriented curve of
length $\ell(t)$ write $\gamma=\gamma^e$, let $\sigma=s/\ell(t)$ be
normalized arclength and write $\partial_t\gamma=k\nu+\lambda\tau$ at
fixed $\sigma$. Differentiating $|\partial_\sigma\gamma|=\ell(t)$ gives
\[
 \partial_s\lambda=k^2+\frac{\ell'}{\ell}\,,\qquad
 \lambda(\sigma,t)=\lambda(0,t)+\int_0^{\sigma\ell} k^2\,\dd s+\sigma\ell'\,.
\]
At $\sigma=1$ this gives
$\ell'=\lambda(1,t)-\lambda(0,t)-\int_0^\ell k^2\,\dd s$,
so $|\ell'|\leqslant4\kappa+\kappa^2 L_0$. Thus $\lambda$ and
$\partial_t\gamma$ are uniformly bounded even if $\ell(t)\to0$.
In particular $\ell(t)$ has a limit $\ell(T)$ and $\gamma(\cdot,t)$
has a uniform limit $\gamma(\cdot,T)$ with
\[
 \sup_{\sigma\in[0,1]}|\gamma(\sigma,t)-\gamma(\sigma,T)|\leqslant C(T-t)\,.
\]
Since $|\partial_\sigma^2\gamma|\leqslant\kappa L_0^2$, the maps are
precompact in $C^1([0,1])$. The uniform limit determines every $C^1$
subsequential limit, so convergence holds in $C^1$. The limit has constant
speed $\ell(T)$ and Lipschitz derivative. It is constant if $\ell(T)=0$
and has Lipschitz unit tangent otherwise. This also proves Hausdorff
convergence to the union of the limiting images.

In the rescaling about $y=\gamma(\sigma,T)$ by $(2(T-t))^{-1/2}$ the
point with parameter $\sigma$ tends to the origin. If $0<\sigma<1$ and
the curve survives, its rescaled arclength distances from both ends
tend to infinity.

\emph{Interior vertices and the incoming pairing.}
Let $y\in\Omega$ be the limit of one or more $3$--points. In the rescaling
about $y$ just used, the $3$--points with limit $y$ converge to the origin and
all other $3$--points escape to infinity. Thus the set $J$ from
Proposition~\ref{iso:compact}, along any good sequence, consists exactly of
the labels of the $3$--points with limit $y$. By Theorem~\ref{mA:class}(2), $J$ forms a
single cluster joined by rescaled collapsing curves, and $N=0$.
By Theorem~\ref{v14:thmA} its end directions are distinct. Hence
Corollary~\ref{mA:cherry} gives one $3$--point with three ends or two
$3$--points with four ends. In the latter case the two $3$--points are joined
by a single collapsing curve. Every curve collapsing at $y$ has both ends in
$J$, so this proves (a).

There is no other contribution to the trace at $y$ from an interior
parameter of a surviving curve. Otherwise the point with that parameter
would meet the unit ball along a good sequence. By
Proposition~\ref{iso:compact}(h) with $N=0$, this ball meets only the
collapsing curves of the cluster and the initial portions of its ends at
bounded rescaled arclength from the $3$--points of $J$. This contradicts
the divergence of the rescaled arclength distances just proved.

The unit tangent of each surviving end at its $3$--point converges to the
direction of the corresponding limiting ray, by
Proposition~\ref{iso:compact}(c) and Lemma~\ref{iso:origin}. The $C^1$
convergence of the arclength maps therefore identifies this ray with
the outward tangent of the labeled trace arc at $y$. In the case of one $3$--point the Herring condition persists in the trace. In the case of two $3$--points
the rays form a standard cross by Corollary~\ref{mA:cherry}. The trace
tangents determine this cross independently of the good sequence, which
proves (b). By Corollary~\ref{v14:cones} every tangent flow is static,
and its time slice is the limit along a good sequence by
Lemma~\ref{iso:good}. This gives (c). At each of the two incoming
$3$--points the Herring condition gives an angle $2\pi/3$ between its two
surviving ends. This is the wide pairing in (d).

\emph{Intersections of open arcs in the interior.}
Suppose two distinct interior parameters on surviving curves have the same image $y\in\Omega$.
We choose disjoint closed parameter intervals about those parameters on the
respective curves, each containing exactly one preimage of $y$ and with
end--point images distinct from $y$. Such intervals exist even when the
parameters belong to the same curve, since the maps are immersions. If the
limiting tangents are transverse, the two limit arcs cross a sufficiently
small circle about $y$ in alternating order. By $C^1$ convergence the
approximating arcs have the same alternating order and must intersect
inside the circle, contradicting embeddedness.

If the tangents are parallel, we rescale both arcs about $y$ along a common
good sequence by $(2(T-t))^{-1/2}$. The points at the chosen parameters
converge to the origin after rescaling, with tangent lines converging
to the common tangent line. The available rescaled arclength on either
side of each point tends to infinity and the rescaled curvatures tend
uniformly to zero. Thus in arclength measured from these points both
arcs converge in $C^1$ on every bounded interval to parametrizations of
the same line through the origin. Since the approximating arcs are
disjoint, this line has multiplicity at least two in the limiting
measure. Corollary~\ref{v14:cones}(b) identifies that measure with a time
slice of a tangent flow, contradicting Theorem~\ref{v14:thmA}.

\emph{Fixed end--points.}
The maximum principle for linear functions, used in the proof of
Corollary~\ref{v14:corB}, confines $\SS_t$ to the convex hull of $\SS_0$.
By strict convexity this hull meets $\partial\Omega$ only at the fixed
end--points, so the same holds for $\SS_T$. At each fixed end--point $P$,
the sector $S$ in that proof contains $\SS_T-P$ and satisfies
$S\cap(-S)=\{0\}$. A surviving arc passing through $P$ at an interior
parameter would have two opposite tangent directions in $S$, which is
impossible.

To establish the incidences at $P$, we double the incoming flow about $P$ as
in Lemma~\ref{mE:disc}, with $R_P(x)=2P-x$. The point $P$ is now interior,
and the doubled flow satisfies hypothesis~\ref{hyp:HU} with uniformly bounded
curvature. If
any $3$--point approaches $P$, the argument for the interior vertices gives
a cluster of at most two $3$--points. Reflection in $P$ exchanges the two
halves, so the cluster consists of one $3$--point from each half, and its
collapsing curve is the joined curve $e_P\cup R_Pe_P$. In the original flow
only $e_P$ collapses at $P$ and the remaining two arms make an angle
$2\pi/3$ by the Herring condition. If no $3$--point approaches $P$, only the
surviving curve $e_P$ meets the trace there.

\emph{The contracted tree and its measure.}
The only identifications of trace end--points are now those generated by
the collapsing curves. Each surviving arc is embedded and meets other arcs
only at common ends. Thus the limit is the embedded graph obtained by
contracting the collapsing curves, which preserves the tree property.
For a continuous test function, $C^1$ convergence on each curve in the labeled
parametrizations gives convergence of its length integrals on each
surviving curve. The collapsing curves have vanishing lengths. The sum of
the limit integrals is the integral against $\HH^1\llcorner\SS_T$ since
the surviving arcs are disjoint away from their end--points.
\end{proof}

\subsection{Spatial rescalings before the collapse}\label{smone:sub}

In this subsection we prove Corollary~\ref{smone:first}. We assume the
hypotheses of Corollary~\ref{v18:curvature} and denote by $\kappa$ a bound for
the curvature and by $L_0$ the length of $\SS_0$. By formula~\eqref{qn:local},
applied with a function equal to one in a neighborhood of $\overline\Omega$,
the length of $\SS_t$ is nonincreasing and hence at most $L_0$. For
$t\in[0,T)$ and $p,q\in\SS_t$ we denote the length of their tree path by
$d_t(p,q)$. We use the parametrizations $\gamma^e(\cdot,t)$ and their limits
from Proposition~\ref{v15:sing}. The estimate below uses the embeddedness and
the incidences of $\SS_T$ from that proposition.

Figure~\ref{mofig:snapshot} shows the interior limits for rescalings
centered at a merging $3$--point according to the ratio $\ell_j/r_j$.
The path estimate below also controls independently moving centers.

\begin{lem}\label{smone:chord}
For every $t_*\in[0,T]$ and every $y\in\R^2$ there are $\varrho>0$ and $\delta>0$
such that
\begin{equation}\label{smone:localdist}
d_t(p,q)\leqslant4|p-q|
\end{equation}
for every $t\in[0,T)$ with $|t-t_*|<\delta$ and for all $p,q\in\SS_t\cap B_\varrho(y)$.
Consequently, there is a constant $C$ such that $d_t(p,q)\leqslant C|p-q|$ for every
$t\in[0,T)$ and for all $p,q\in\SS_t$.
\end{lem}

\begin{proof}
\emph{Step 1: a subtree containing the points close to $y$.} If $y\notin\SS_{t_*}$,
then $\SS_t\cap B_\varrho(y)=\varempty$ for $\varrho$ small and $t$ close to $t_*$, by
the uniform convergence of the maps $\gamma^e(\cdot,t)$, and there is nothing to
prove. Let $y\in\SS_{t_*}$, and for every curve $e$ let $\Pi_e$ be the set of
parameters $\sigma\in[0,1]$ with $\gamma^e(\sigma,t_*)=y$. Since the curves of
$\SS_{t_*}$ are embedded arcs which meet only at common end--points, the set $\Pi_e$ is
either empty, or a single point $\sigma_e$, or the whole interval $[0,1]$, and the
last case occurs only if $t_*=T$ and the curve $e$ collapses at $y$. We fix
$\eta\in(0,1)$ such that $2\eta L_0\kappa\leqslant\frac18$ and such that
$[\sigma_e-\eta,\sigma_e+\eta]\subseteq(0,1)$ for every $\sigma_e\in(0,1)$, and for
$t\in[0,T)$ we denote by $\mathcal A_t$ the union of the curves $e$ with $\Pi_e=[0,1]$
and of the arcs $\gamma^e(I_e,t)$, where $I_e=[0,1]\cap[\sigma_e-\eta,\sigma_e+\eta]$,
for the curves $e$ with $\Pi_e=\{\sigma_e\}$. We call these arcs the \emph{arms} of
$\mathcal A_t$.

At an interior point of an arc, $\mathcal A_t$ consists of a single arc.
At a $3$--point it consists of three arms, and at a fixed end--point
where no curve collapses it consists of one arm. At an interior collapse,
$\mathcal A_t$ consists of the collapsing curve joining two $3$--points
and the two arms at each of them. At a boundary collapse it consists of
the collapsing curve between $y$ and a $3$--point and the two arms at
that $3$--point. In all cases $\mathcal A_t$ is connected, hence it contains
the path of $\SS_t$ between any two of its points. The rest of $\SS_t$ is the union of
the arcs $\gamma^e(K_e,t)$, where $K_e$ is the closure of $[0,1]\sm I_e$ if
$\Pi_e=\{\sigma_e\}$, and $K_e=[0,1]$ if $\Pi_e=\varempty$. The compact sets
$\gamma^e(K_e,t_*)$ do not contain $y$, and $\gamma^e(\cdot,t)\to\gamma^e(\cdot,t_*)$
uniformly as $t\to t_*$, hence there are $\varrho>0$ and $\delta>0$ such that
$\SS_t\cap B_\varrho(y)\subseteq\mathcal A_t$ for every $t\in[0,T)$ with
$|t-t_*|<\delta$.

\emph{Step 2: the estimate on $\mathcal A_t$.} The unit tangent of an arc of $\SS_t$
of length $\ell$ varies at most by $\kappa\ell$. Every arm has length at most
$2\eta L_0$, hence along it the unit tangent varies at most by $\frac18$, and,
possibly decreasing $\delta$, the same holds along the collapsing curve of
$\mathcal A_t$, if there is one, since its length tends to zero as $t\to T$. We
recall that, if two unit vectors $v$ and $w$ satisfy $|v-w|\leqslant\frac18$, then
$\langle v\,\vert\,w\rangle=1-\frac12|v-w|^2\geqslant\frac{127}{128}$.

For distinct $p,q\in\mathcal A_t$, let the path $\pi$ of $\mathcal A_t$ from $p$ to $q$ be
parametrized by arclength on $[0,d_t(p,q)]$, and let $\theta$ be its unit tangent.
We show that there is a unit vector $u$ such that $\langle\theta\,\vert\,u\rangle\geqslant\frac14$
along the whole path, so that
\[
|p-q|\geqslant\langle q-p\,\vert\,u\rangle=\int_0^{d_t(p,q)}\langle\theta(s)\,\vert\,u\rangle\,\dd s
\geqslant\frac14\,d_t(p,q)\,,
\]
which is inequality~\eqref{smone:localdist}. The set $\mathcal A_t$ contains at most
two $3$--points, and if they are two, they are the end--points of its collapsing curve.
We count only $3$--points in the interior of $\pi$. If $\pi$ is contained in an arm or in the collapsing curve, we choose $u=\theta(0)$,
and $\langle\theta\,\vert\,u\rangle\geqslant\frac{127}{128}$ along $\pi$. If $\pi$ passes through
exactly one $3$--point $Q$, we let $v$ and $w$ be the unit tangents at $Q$ of the two
curves of $\pi$ at $Q$, pointing away from $Q$, which form the angle $2\pi/3$,
and we choose $u=(w-v)/\sqrt3$. Then $\langle-v\,\vert\,u\rangle=\langle w\,\vert\,u\rangle=\frac{\sqrt3}2$,
and the unit tangent $\theta$ differs at most by $\frac18$ from $-v$ before $Q$ and
from $w$ after $Q$, hence $\langle\theta\,\vert\,u\rangle\geqslant\frac{\sqrt3}2-\frac18>\frac14$.

Finally, let $\pi$ pass through the two end--points $Q_1$ and $Q_2$ of a collapsing
curve $c$ joining two $3$--points, in this order, let $u$ be the unit tangent of $c$ at
$Q_1$, pointing towards $Q_2$, and let $u'$ be its unit tangent at $Q_2$, with the
same orientation, so that $|u-u'|\leqslant\frac18$. By the Herring condition, the other
two curves at $Q_1$ leave $Q_1$ in the directions which form the angle $2\pi/3$
with $u$, hence the arm of $\pi$ at $Q_1$, followed towards $Q_1$, has unit tangent
within $\frac18$ of a vector forming the angle $\pi/3$ with $u$, and
$\langle\theta\,\vert\,u\rangle\geqslant\frac12-\frac18$ along it. In the same way, the other two
curves at $Q_2$ leave $Q_2$ in the directions which form the angle $\pi/3$ with
$u'$, hence the arm of $\pi$ at $Q_2$, followed away from $Q_2$, has unit tangent
within $\frac18$ of a vector $z$ with $\langle z\,\vert\,u'\rangle=\frac12$, and
$\langle\theta\,\vert\,u\rangle\geqslant\langle z\,\vert\,u'\rangle-|u-u'|-\frac18\geqslant\frac14$ along
it. Along $c$ we have $\langle\theta\,\vert\,u\rangle\geqslant\frac{127}{128}$, and the claim
follows.

\emph{Step 3: the global bound.} If the last assertion were false, there would be
times $t_j\in[0,T)$ and points $p_j,q_j\in\SS_{t_j}$ with
$d_{t_j}(p_j,q_j)>j|p_j-q_j|$. Since $d_{t_j}(p_j,q_j)\leqslant L_0$, we have
$|p_j-q_j|\to0$, and after passing to a subsequence $t_j\to t_*\in[0,T]$,
$p_j\to y$ and $q_j\to y$ for some $y\in\overline \Omega$. For $j$ large we then have
$|t_j-t_*|<\delta$ and $p_j,q_j\in B_\varrho(y)$, where $\varrho$ and $\delta$ are
given by the first part of the lemma, and inequality~\eqref{smone:localdist}
contradicts the choice of $p_j$ and $q_j$ for $j>4$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{smone:first}]
By Proposition~\ref{mD:length}, the varifolds $V_{G_j}$ have locally bounded mass,
so they have locally convergent subsequences. Given any such limit $V$, we pass to a further subsequence such that
$V_{G_j}\to V$, $t_j\to t_*\in[0,T]$, $r_j\to r_*\in[0,+\infty]$, and either
$|x_j|\to+\infty$ or $x_j\to x_*\in\R^2$. If $r_*=+\infty$, then $V=0$, since the
length of $G_j$ is at most $L_0/r_j$. If $r_*<+\infty$ and $|x_j|\to+\infty$,
every fixed ball is eventually disjoint from $G_j$ since $\Omega$ is bounded.
If $r_*=0$ and $x_*\notin\SS_{t_*}$, the same conclusion follows from
Hausdorff convergence to $\SS_{t_*}$. In particular, if $x_*$ is outside
$\Omega$ and distinct from all the fixed end--points, its distance from
the compact convex hull of $\SS_0$ is positive by strict convexity.
This hull contains every $\SS_{t_j}$, so for $r_j\to0$ we obtain $V=0$.

\emph{The case $0<r_*<+\infty$ and $x_j\to x_*$.} The maps $r_j^{-1}\big(\gamma^e(\cdot,t_j)-x_j\big)$
converge in $C^1([0,1])$ to the maps $r_*^{-1}\big(\gamma^e(\cdot,t_*)-x_*\big)$. Let
$\Phi$ be a continuous function with compact support on $\R^2\times G(2,1)$, where
$G(2,1)$ is the set of lines through the origin. The integral of $\Phi$ with
respect to $V_{G_j}$ is the sum over the curves of the integrals
\[
\int_0^1\Phi\big(\gamma,\R\,\partial_x\gamma\big)\,|\partial_x\gamma|\,\dd x\,,
\qquad\text{where}\quad\gamma=r_j^{-1}\big(\gamma^e(\cdot,t_j)-x_j\big)\,.
\]
For each curve of positive limiting length at $t_*$, $|\partial_x\gamma|$
is bounded below by a positive constant for large $j$, and its integral
converges by $C^1$ convergence. On a curve of vanishing length the integral
is bounded in absolute value by $\max|\Phi|$ times the rescaled length,
which tends to zero. Hence $V$ is the varifold of the network
$r_*^{-1}(\SS_{t_*}-x_*)$, in which every curve is counted once, and its curves are
embedded arcs of class $C^{1,1}$, meeting only at common end--points.

\emph{The pieces when $r_*=0$ and $x_*\in\SS_{t_*}$.} Let $\varrho$, $\delta$ and
the subtrees $\mathcal A_t$ be given by Lemma~\ref{smone:chord} and by its proof,
with $y=x_*$. For every $R>0$ and $j$ large we have $|t_j-t_*|<\delta$ and
$B_{Rr_j}(x_j)\subseteq B_\varrho(x_*)$, so that $G_j\cap B_R$ is contained in the tree
$\mathcal B_j=r_j^{-1}(\mathcal A_{t_j}-x_j)$, and
\begin{equation}\label{smone:scaled}
d(p,q)\leqslant4|p-q|\qquad\text{for all $p,q\in G_j\cap B_R$}\,,
\end{equation}
where $d(p,q)$ is the length of the path of $G_j$ from $p$ to $q$, since
inequality~\eqref{smone:localdist} is invariant under dilations and translations.
We call \emph{pieces} of $\mathcal B_j$ the images of the arms of $\mathcal A_{t_j}$
and of its collapsing curve, if there is one. They are at most five, they are joined
at their end--points as described in the proof of Lemma~\ref{smone:chord}, and their
curvature is at most $\kappa r_j$, which tends to zero.

Let $\beta_j$ be a piece, parametrized by arclength on an interval $[a_j,b_j]$ in
such a way that $\beta_j(0)$ is a point of $\beta_j$ of minimal distance from the
origin. After passing to a subsequence, either $|\beta_j(0)|\to+\infty$, and then
$\beta_j$ does not meet any fixed ball for $j$ large, or $\beta_j(0)\to z\in\R^2$,
$a_j\to a\in[-\infty,0]$ and $b_j\to b\in[0,+\infty]$. In the second case, if
$\beta_j(s)\in B_R$, inequality~\eqref{smone:scaled} gives
\[
|s|=d\big(\beta_j(0),\beta_j(s)\big)\leqslant4\big|\beta_j(s)-\beta_j(0)\big|\leqslant8R\,,
\]
that is, the part of $\beta_j$ in $B_R$ is parametrized on a subset of $[-8R,8R]$.
We extend $\beta_j$ beyond its end--points by the halflines tangent to it there. On
every bounded interval the unit tangent of the extended curve varies at most by
$\kappa r_j$ times the length of the interval, hence, after passing to a further
subsequence, the extended curves converge in $C^1$ on every bounded interval to a map
$s\mapsto z+sw$, for a unit vector $w$. For test functions supported over
$B_R$, it suffices to integrate on $[-8R,8R]$ with the factor
$\mathbf 1_{[a_j,b_j]}$. Dominated convergence therefore gives zero if
$a=b$ and otherwise the multiplicity--one varifold of
$\{z+sw\,\,\vert\,\,s\in[a,b]\cap\R\}$, a segment, halfline or line.
We make these extractions simultaneously for the finitely many pieces,
taking each vertex sequence to converge or escape to infinity. A finite
limiting end parameter gives the corresponding limiting end--point.
Conversely, an end--point staying bounded has bounded parameter by
\eqref{smone:scaled}.

Two nonzero limits of different pieces can meet only at common
end--points. Indeed, approximate a common point by points $p_j,q_j$ of
the respective pieces $\beta_j,\beta'_j$. By~\eqref{smone:scaled}, the
path from $p_j$ to $q_j$ has length tending to zero. It exits $\beta_j$
through an end--point and enters $\beta'_j$ through an end--point.
Both end--points converge to the common point, proving the claim.
Thus every limiting arc is counted once. More generally, if two pieces
meet $B_R$, the path between points of the two pieces in $B_R$ has
length at most $8R$ for large $j$. Every $3$--point on this path and
any original end--point on it therefore lie in $B_{9R}$.

\emph{Classification when $r_*=0$ and $x_*\in\SS_{t_*}$.}
The artificial ends of the arms of $\mathcal A_t$ stay a positive
distance from $x_*$, so their images in $G_j$ escape to infinity.
If $x_*$ is an interior point of an arc of $\SS_{t_*}$, the tree $\mathcal B_j$
is a single arc, whose end--points leave every compact set, and $V$ is zero or a line.
If $x_*$ is a $3$--point of $\SS_{t_*}$, the three pieces issue from a $3$--point $Q_j$ of
$G_j$. If $Q_j$ stays bounded, $V$ consists of three halflines issuing from the limit
of $Q_j$, in the directions of the limits of the unit tangents at $Q_j$, that is, $V$
is a standard triod. If $|Q_j|\to+\infty$, at most one piece has a nonzero
limit by the path bound above. Both ends of every piece escape, so $V$
is zero or a line. If $x_*$ is a fixed end--point $P$ at which no curve
collapses, $\mathcal B_j$ is an arc ending at $P_j=r_j^{-1}(P-x_j)$.
If $P_j$ stays bounded, $V$ is a halfline. If $|P_j|\to+\infty$, then
$V$ is zero or a line.

If $x_*\in \Omega$ is a point to which a curve $c$ collapses, we denote by $Q_{1,j}$ and
$Q_{2,j}$ the images in $G_j$ of the end--points of $c$. Passing to a
further subsequence, let $u$ be the limit of the unit tangents of the
image of $c$ at $Q_{1,j}$ pointing towards $Q_{2,j}$. If both vertices
stay bounded, the rescaled length is bounded by~\eqref{smone:scaled}
and tends along a subsequence to $\ell\geqslant0$. Since the rescaled
curvature tends uniformly to zero, the image of $c$ converges to a segment
of length $\ell$ and direction $u$, possibly a point. The four arms
converge to four halflines issuing from its end--points, in the directions which
form the angle $2\pi/3$ with $u$ at the first end--point and with $-u$ at the
second one. If $\ell>0$, this is the configuration with a segment and four halflines
of the statement. If $\ell=0$, the four halflines issue from the same point, in the
directions which form the angles $\pm2\pi/3$ and $\pm\pi/3$ with $u$, and
they form a standard cross. If exactly one of $Q_{1,j},Q_{2,j}$ stays
bounded, denote it by $Q_{i,j}$. The image of $c$ converges to a halfline
from the limit of $Q_{i,j}$. The two arms at the escaping vertex leave
every fixed ball, since a path from $Q_{i,j}$ to either arm passes through
that vertex. The halfline and the two arms at the bounded vertex give a
standard triod by the Herring condition. If both vertices escape, at most
one piece has a nonzero limit, again by the path bound. All ends escape,
so $V$ is zero or a line.

If $x_*$ is an end--point $P$ such that the curve $c$ ending at $P$ collapses, we denote
by $Q_j$ the image in $G_j$ of the other end--point of $c$, and by $P_j=r_j^{-1}(P-x_j)$
the image of $P$. If $P_j$ and $Q_j$ stay bounded, the same length and
curvature estimates give a limiting segment of length $\ell\geqslant0$
joining their limits. The two arms at $Q_j$ converge to two halflines
forming the angle $2\pi/3$ with each other and, if $\ell>0$, with the
segment. If $\ell=0$ only these two halflines contribute to $V$. If
only $P_j$ stays bounded, both arms escape by the path bound and $V$ is
a halfline from the limit of $P_j$. If only $Q_j$ stays bounded, the
image of $c$ and the two arms give the three halflines of a standard
triod. If both vertices escape, at most one piece has a nonzero limit
and $V$ is zero or a line.

These cases exhaust $\SS_{t_*}$ by Proposition~\ref{v15:sing} for
$t_*=T$ and by regularity for $t_*<T$. The two collapse cases occur only
for $t_*=T$. This proves the asserted lists in the interior and at the
fixed end--points.
\end{proof}

\subsection{Regularity of the incoming trace}\label{v2:incoming-reg}

\begin{corollary}\label{v2:tracereg}
Assume the hypotheses of Proposition~\ref{v15:sing} and suppose that no
boundary curve collapses. Every surviving arc is of class $C^2$ up to both of
its end--points. Outside the interior collapse points the incoming flow is
locally smooth up to $T$, including at all fixed end--points. In orthonormal
coordinates centered at an end--point $P$, with first axis the tangent line of
$\SS_T$ at $P$, the union of the trace with its central reflection about $P$
is locally the graph of a smooth odd function.
\end{corollary}

\begin{proof}
If the flow extends smoothly past $T$, the smoothness assertions are
immediate. Otherwise M1 holds as in the proof of
Corollary~\ref{v18:curvature}, so~\cite[Theorem~10.26]{mannovplusch}
gives local smoothness up to $T$ at interior points where no curve
collapses.

Let $y$ be an interior collapse point. We detail the localization of
\cite[Lemma~10.24]{mannovplusch} used in the proofs of Proposition~10.21
and Theorem~10.26 there. By Proposition~\ref{v15:sing}, a sufficiently
small closed disk $\overline B\subseteq\Omega$ centered at $y$ meets the trace in four
arms crossing $\partial B$ transversely, each exactly once. Indeed, on
each arm the radial distance has positive derivative near $y$, and the
rest of the trace stays away from $y$. By labeled $C^1$ convergence,
for $t$ close to $T$ the tree in $\overline B$ consists of the collapsing
curve and four arms cut transversely on $\partial B$. The four cut arms
have lengths bounded below and the flow is smooth up to $T$ on a closed
annulus about $\partial B$.

At each moving cut let $n_B$ be the outward unit normal to the circle.
The cut velocity $k\nu+\lambda\tau$ is tangent to the circle, so
\[
 \lambda=-k\,\frac{\langle\nu\,\vert\,n_B\rangle}
                        {\langle\tau\,\vert\,n_B\rangle}\,.
\]
Uniform transversality bounds $\lambda$ there. Parametrize each cut arm
by normalized arclength, with length $\ell(t)$. The velocities of its
ends and $\int_0^\ell k^2\,\dd s$ are bounded, so first variation bounds
$|\ell'|$. As in Proposition~\ref{v15:sing},
$\partial_s\lambda=k^2+\ell'/\ell$ is bounded, and for $m\geqslant2$,
$\partial_s^m\lambda=\partial_s^{m-1}(k^2)$. Smoothness on the annulus
bounds every arclength derivative of $k$ at the cuts. Hence the moving
end--points satisfy~\cite[condition~(4.1)]{mannovplusch}. With $\kappa$ and $L_0$
as in Subsection~\ref{smone:sub}, the entire tree of five curves in
$\overline B$ satisfies
$\int_{\SS_t\cap B} k^2\,\dd s\leqslant\kappa^2 L_0$.
Starting at a sufficiently late fixed time, we may therefore apply
\cite[Lemma~10.24]{mannovplusch} to this tree to bound
$\|\partial_s k\|_{L^2}$ uniformly. In the first derivative energy identity,
the tangential motion of a cut enters through its end--point flux, which
is bounded by the estimates above.

With arclength measured from the incoming $3$--point on each arm,
the Cauchy--Schwarz inequality gives
\[
 |k(s,t)-k(s',t)|\leqslant C|s-s'|^{1/2}
\]
on a fixed short arclength interval up to the moving end--point for $t$ close
to $T$. Together with the curvature bound this gives uniform
precompactness of the curvatures on the closed interval. The unit
tangents there converge uniformly by Proposition~\ref{v15:sing}, since
the lengths of the surviving curves have positive limits. Passing to
the limit in the integral of $\partial_s\tau=k\nu$ identifies every
subsequential curvature limit with the signed curvature of the trace
arc. Thus the arc is $C^2$ up to the collapse point and the curvatures
converge even at the moving $3$--point. See~\cite[Remark~10.27]{mannovplusch}
for the question of higher regularity there.

At a fixed end--point $P$, the incident curve survives. If $T$ is the maximal time of smooth existence,
\cite[Theorem~10.32]{mannovplusch} gives local smoothness up to $T$ near $P$.
Otherwise the flow extends smoothly past $T$.
The even arclength derivatives of signed curvature vanish at $P$
for $t>0$ by~\cite[Lemma~4.6]{mannovplusch}, and hence also at $T$.
We parametrize the terminal arc by arclength measured from $P$. Its signed
curvature extends smoothly as an odd function under reversal of the arclength
coordinate. Integrating gives an even tangent angle, hence an even unit
tangent and an odd position relative to $P$. This extension is the
central reflection of the terminal arc. Its tangent at $P$ is along the
first coordinate axis, so it is locally a graph and the graph function
is odd.
\end{proof}

\begin{corollary}[Incoming length derivative]\label{vnew:speed}
Assume the hypotheses of Corollary~\ref{v2:tracereg} and let
$\ell_{\rm in}(t)$ be the length of an interior collapsing curve. We orient the
curve from its left $3$--point to its right $3$--point in an oriented
orthonormal frame in which its limiting tangent is $e_1=(1,0)$. We
orient the four arms away from the cross and use the left unit normals.
Let $k_i$ be the signed trace curvature at the cross of the arm with
outward angle $i$ in degrees, as in the middle panel of
Figure~\ref{mofig:snapshot}. Then
\[
 k_{60}+k_{120}+k_{240}+k_{300}=0\,,
 \qquad \lim_{t\uparrow T}\ell'_{\rm in}(t)=v_{\rm in}
 =\frac{k_{300}+k_{120}-k_{60}-k_{240}}{\sqrt3}\leqslant0\,,
\]
and $\ell_{\rm in}(t)=-v_{\rm in}(T-t)+o(T-t)$. In particular, if
$v_{\rm in}=0$, then $\ell_{\rm in}(t)=o(T-t)$.
\end{corollary}

\begin{proof}
Let $Q_L(t)$ and $Q_R(t)$ be the left and right $3$--points. By the
proof of Corollary~\ref{v2:tracereg} the signed curvatures of the four
arms at these moving points converge to the corresponding $k_i$.
The limiting outward tangents of the right pair have angles $300^\circ$ and
$60^\circ$, and those of the left pair have angles $120^\circ$ and
$240^\circ$, by Proposition~\ref{v15:sing}(d) and the Herring condition.
The two normal velocity equations on the outer arms at each $3$--point
form an invertible system for its velocity. In the limit we obtain
$Q_R'(t)\to V_R$ and $Q_L'(t)\to V_L$, where
\[
 V_R=\Big(\frac{k_{300}-k_{60}}{\sqrt3},
                 k_{300}+k_{60}\Big)\,,
 \qquad
 V_L=\Big(\frac{k_{240}-k_{120}}{\sqrt3},
                 -k_{240}-k_{120}\Big)\,.
\]
Since $Q_R(T)=Q_L(T)$, integration gives
\[
 Q_R(t)-Q_L(t)=-(T-t)(V_R-V_L)+o(T-t)\,.
\]
The length $\ell_{\rm in}(t)$ is $O(T-t)$ by the first variation bound
in Proposition~\ref{v15:sing}. The left--to--right tangent $\tau$
converges uniformly to $e_1$ by the Herring condition at $Q_L(t)$ and
the uniform curvature bound. Consequently, with $e_2=\mathrm R e_1$,
\[
 \langle Q_R(t)-Q_L(t)\,\vert\,e_2\rangle
 =\int_0^{\ell_{\rm in}(t)}\langle\tau\,\vert\,e_2\rangle\,\dd s=o(T-t)\,.
\]
Thus $\langle V_R-V_L\,\vert\,e_2\rangle=0$, giving the curvature sum.

By first variation,
\[
 \ell'_{\rm in}(t)=\langle Q_R'(t)\,\vert\,\tau_R(t)\rangle
 -\langle Q_L'(t)\,\vert\,\tau_L(t)\rangle
 -\int_0^{\ell_{\rm in}(t)}k^2\,\dd s\,,
\]
where $\tau_R,\tau_L$ are the end values of $\tau$. The integral tends
to zero, so $\ell'_{\rm in}(t)\to\langle V_R-V_L\,\vert\,e_1\rangle=v_{\rm in}$.
Integration up to $T$ gives the expansion, and $\ell_{\rm in}(t)>0$
for $t<T$ implies $v_{\rm in}\leqslant0$.
\end{proof}

\section*{Acknowledgments}
The authors are members of INdAM--GNAMPA. This work was supported in part by a grant of access to OpenAI models through the ChatGPT for Academic Researchers program.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}